\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.10in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={The Arc--Floer Conjecture},
  pdfsubject={Arc contact loci, fusion products and the Floer cohomology of Milnor monodromy}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newtheorem{ex}[thm]{Example}
\newcommand{\C}{\mathbf C}
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\Z}{\mathbf Z}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\AAc}{\mathcal A}
\newcommand{\EE}{\mathcal E}
\newcommand{\CC}{\mathcal C}
\newcommand{\MM}{\mathcal M}
\newcommand{\FF}{\mathcal F}
\newcommand{\Pants}{\mathcal P}
\newcommand{\KK}{\mathcal K}
\newcommand{\id}{\mathrm{id}}
\newcommand{\CZ}{\mathrm{CZ}}
\newcommand{\verti}{\mathrm v}
\newcommand{\hor}{\mathrm h}
\newcommand{\dbar}{\bar\partial}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ov}{\overline}
\newcommand{\eps}{\varepsilon}
\newcommand{\del}{\partial}
\newcommand{\sm}{\setminus}
\newcommand{\ot}{\otimes}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\AH}{AH}
\DeclareMathOperator{\HF}{HF}
\DeclareMathOperator{\CF}{CF}
\DeclareMathOperator{\SH}{SH}
\DeclareMathOperator{\AD}{AD}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\Crit}{Crit}

\DeclareMathOperator{\pp}{pp}
\DeclareMathOperator{\PT}{PT}
\DeclareMathOperator{\pr}{pr}
\title[The Arc--Floer Conjecture]{The Arc--Floer Conjecture}
\date{}
\begin{document}
\begin{abstract}
We prove the multiplicative Arc--Floer conjecture for complex isolated
hypersurface singularities. The comparison identifies the fusion product
on the compactly supported cohomology of restricted arc contact loci
with the pair-of-pants product on the fixed-point Floer cohomology of
the iterates of Milnor monodromy.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Let
\[
 f:(\C^N,0)\longrightarrow(\C,0),\qquad N=d+1\ge2,
\]
be holomorphic with an isolated critical point at \(0\). Fix the source
coordinate, the positive real ray in the base and the ambient volume form.
For \(m>0\) put
\[
 V_m=(z\C[z]/(z^{m+1}))^N,\qquad
 R_m=\{\gamma\in V_m:f(\gamma)=z^m\bmod z^{m+1}\}.
\]
The latter are the so-called restricted contact loci of $f$. The are the subject of the additive Arc-Floer conjecture of \cite{BFLN} by which their cohomology with compact supports is supposed to be isomorphic with the fixed-point Floer cohomology of the $m$-th iterate of the Milnor monodromy. This suggested that there is an algebraic product on the former corresponding to the pair-of-pants product on the latter.  

Constructing the multiplication on the arc side was not obvious and it was only possible after using ideas related to the construction of the fusion product on the formal-loop space cohomology introduced in \cite{LM}; this was done in \cite[Theorem~A and Sec.~2]{Fusion}.
With this product in hand, we posed the multiplicative version of Arc--Floer
conjecture in \cite[Conjecture~1.1]{Fusion}. We prove it in this paper.

Let \(\phi\) be positive Milnor monodromy, exact and equal to the identity
near the boundary of the compact Milnor fiber. Write
\[
 \AH_m^j(f)=H_c^{2md+j}(R_m;\Q),\qquad
 \SH_m^j(f)=\HF^j(\phi^m,+;\Q).
\]
Here \(+\) is a sufficiently small positive Reeb perturbation.
The cochain degree is \(j=d-\mu_{\CZ}\) in the grading of
\(\dd x_1\wedge\cdots\wedge\dd x_N/\dd f\).
Write $$\AH^*(f)=\Q\cdot 1\oplus\bigoplus_{m>0,\ j\in\Z}\AH_m^j(f)$$ and $$\SH^*(f)=\Q\cdot 1\oplus\bigoplus_{m>0,\ j\in\Z}\SH_m^j(f)$$ for the direct sums over
positive orders, each with a scalar unit adjoined in bidegree
\((0,0)\). The second ring keeps each iterate at finite slope.
It involves no direct limit over slopes.

\begin{mainthm}[Multiplicative Arc--Floer conjecture]\label{main}
There is an isomorphism of unital bigraded rational algebras
\[
 \AH^*(f)\xrightarrow{\ \sim\ }\SH^*(f).
\]
The product on the left is the restricted principal-parts fusion of
\cite[Sec.~2]{Fusion}, with the exterior-product sign specified in
Section~\ref{sec:arcs}. The product on the right is the finite pair-of-pants
product defined in Section~\ref{sec:floer}, with the ordered
markers verified in Section~\ref{sec:collision}.
\end{mainthm}

\subsection{The additive question}
McLean constructed a resolution spectral sequence on the Floer side
\cite[Theorem~1.2]{Mc}. Budur, Fern\'andez de Bobadilla, L\^e and
Nguyen obtained the corresponding first page for contact loci
and posed the additive Arc-Floer conjecture \cite[Conjecture~1.5]{BFLN}. McLean announced the additive comparison for polynomials as work
in progress \cite{Talk}.
A correction in the degree on the symplectic side was needed as it noted in \cite[Remark~1.2 and Conjecture~1.3]{BP}.
The additive comparison for plane curves was proved in
\cite[Theorem~1.1]{BP}. For semihomogeneous singularities of
multiplicity \(b\) in \(N\ge3\) variables, see
\cite[Theorem~A]{PH} when \(2\le b<N/2\) or \(b>2N-2\).

\subsection{The map}
It is easier to construct the inverse of the displayed isomorphism.
Complex orientation gives
\[
 \AH_m^j(f)=H_{2m-j}(V_m,V_m\sm R_m;\Q).
\]
The group on the right is represented by finite relative chains.
Consider a plane with a marked center and one positive Floer end.
Near the center the map \(u\) is holomorphic, takes \(0\) to \(0\), and satisfies
\begin{equation}\label{intro:poly}
       f(u(z))=z^m+\sum_{a=1}^m c_a z^a .
\end{equation}
All coefficients \(c_a\), including \(c_m\), are allowed to vary.
Cut them off in a small closed ball about zero. The boundary of this
ball misses the required contact condition. The other boundary
components arise from Floer trajectories. Evaluation at the center
therefore gives a map
\[
 C_m:\CF^j(\phi^m,+)\longrightarrow
       C_{2m-j}(V_m,V_m\sm R_m).
\]
Write \(C_m\) also for the induced map to \(\AH_m^*(f)\). The
inverse of the isomorphism in Theorem~\ref{main} on positive orders is
\[
 \widetilde C_m\big|_{\SH_m^j(f)}=(-1)^{j(j-1)/2}C_m\big|_{\SH_m^j(f)} .
\]
This sign accounts for transporting exterior products through
Alexander duality. We work with \(C_m\) throughout the chain construction.

The index calculation explains the role of the free coefficients.
At a solution with \(c=0\) write
\(\dd f(u)=z^\sigma a(z)\), where the row \(a\) does not vanish at
zero. The scalar equation in the linearization allows
\(m-\sigma\) complex coefficient directions before solving the
vertical equation. The missing \(\sigma\) directions are offset by
the pole of the residue form on a vertical frame. This explains why
the dimension does not jump even when \(\sigma\) does.

\subsection{Invertibility of the cap map}
A resolution separating contacts of order \(m\) assigns a single
exceptional divisor to every restricted arc. The possible centers on
a divisor, with their leading normal coefficients, form a finite
cover of its open stratum. On the arc side use sufficiently long
jets to recover the lifted center and its normal directions.
On the Floer side choose a form on the resolution and use actual
transport on nearby Milnor fibers. The leading actions then order
the generators by the same divisors as the jets.

Two facts are needed beyond agreement of the first pages. First,
the evaluation of \eqref{intro:poly} is transverse to the appropriate
smooth high-jet stratum, although the full restricted contact locus may
be singular. Second, after this intersection the section is confined
to the part of the resolution lying over a compact subset of the
angular cover. A gradient line can travel far in a long time
with little energy. The direction in which the action changes
excludes a return from sufficiently high levels.
The resulting map evaluates an unstable Morse cell once.
We deduce invertibility of the filtered map by induction on the
successive quotients. The filtration is auxiliary. Under the
continuations of Proposition~\ref{prop:unfiltered}, the map on
cohomology agrees with the cap map for the ordinary Milnor tube.

\subsection{Where multiplication enters}
Give the plane two positive ends, at \(0\) and \(L>0\) in the coordinate
\(T\), and place the mark at infinity. The projection of a section
to the completed base is a rational function
\[
             \frac{P(T)}{T^m(T-L)^\ell},\qquad \deg P<m+\ell .
\]
Put \(n=m+\ell\). The marked value forces the degree bound.
The additional condition that the evaluated jet belong to
\(R_n\) says that the projection is \(T^{-n}+O(T^{-n-1})\).
Multiplication by the monic denominator gives \(P=1\),
and conversely.
As \(L\) decreases to zero the vertical equation breaks into the
usual pair of pants and the cap of order \(m+\ell\).
Here the quotient of the projection by the one with \(P=1\)
extends across both poles. Keeping this scalar function on a fixed
disk prevents a spurious matching condition on the long cylinder.

As \(L\) tends to infinity the two cap centers come together over the
singular value. Gluing in a smooth fiber would not apply there.
Instead the equation near the marked point is an ordinary holomorphic
equation in the ambient space. The Cauchy formula separates its two
pieces. To compare the outgoing jet with fusion, one must also
\emph{fix} the separation used for evaluation before taking the limit.
The raw jets at infinity need not have a limit.

The two oriented ends of this family give, for Floer classes
\(Y,Z\) of orders \(m,\ell\) and degrees \(j,k\),
\[
 C_n\mu_{m,\ell}(Y,Z)=
 C_m(Y)\star_{\rm rel} C_\ell(Z)
 =(-1)^{jk}C_m(Y)\star C_\ell(Z).
\]
Here \(\star_{\rm rel}\) uses the ordered exterior product of
relative chains. The degree sign in \(\widetilde C\) absorbs
\((-1)^{jk}\). We prove the identity at a common small slope
per turn and transport it to one fixed comparison in each order.
This last step lets us use the same maps for all pairs at once.

\medskip\noindent\textbf{Organization.}
Sections~\ref{sec:arcs}--\ref{sec:compact} give the two chain models
and construct the relative cap. Sections~\ref{sec:resolution}--\ref{sec:diagonal}
identify its successive quotients. Sections~\ref{sec:family}--\ref{sec:product}
compare the products. Section~\ref{sec:applications} gives the
applications and examples. Appendix~\ref{sec:glue} constructs
the gluing charts, compares the real determinant lines under
simultaneous closing and describes the topology at partial breaks.
Appendix~\ref{sec:thom} constructs coherent fundamental chains
and proves the chain homotopy for intersection with a jet stratum.

\begingroup
\renewcommand{\addcontentsline}[3]{}
\subsection*{AI use}  AI was an essential collaborator in the development of the project on {\it Loops and mirrors}, which was conceived, guided, and curated by N. Budur. This paper is part of this project, however its AI-generated content has not yet been verified.

\subsection*{Acknowledgements} This work was supported by the grant KU Leuven  Methusalem
METH/21/03, FWO  G0B3123N, FWO G021127N. LLMs available with a ChatGPT Pro subscription were used.
\endgroup

\section{Relative cycles for restricted fusion}\label{sec:arcs}

We specify the product before introducing any Floer data. The useful
feature of the relative model is that a boundary need only miss a
locus. No smoothness of that locus is required.

\subsection{High jets and chains}
Unless stated otherwise all coefficients are rational. For \(r\ge m\)
write
\[
 R_m^{[r]}=\{\gamma\in V_r:f(\gamma)=z^m\bmod z^{m+1}\},
 \qquad
 A_m^j(r)=C_{2m-j}(V_r,V_r\sm R_m^{[r]}).
\]
Here and below \(C_*\) denotes finite normalized singular cubical
chains, with the orientation convention specified in
Appendix~\ref{sec:thom}. The boundary is a differential of cochain
degree \(+1\) on \(A_m^*(r)\). Complex orientation and Alexander
duality give
\begin{equation}\label{eq:AD}
 H^j(A_m^*(r))\simeq H_c^{2Nr-2m+j}(R_m^{[r]})
                  \simeq H_c^{2md+j}(R_m).
\end{equation}
Indeed \(R_m^{[r]}\) is algebraic since only finitely many Taylor
coefficients of \(f\) enter. In the oriented sphere \(V_r^+\) put
\(K=R_m^{[r]}\cup\{\infty\}\). The compact sets \(K,\{\infty\}\)
are locally contractible by semialgebraic triangulation. Apply
Alexander duality \cite[Theorem~3.44]{Hat} to each of them.
Restriction \(H^*(K)\to H^*(\{\infty\})\) is split surjective,
with kernel \(H_c^*(R_m^{[r]})\). By naturality and the exact
sequence of the triple \(V_r^+\supset V_r\supset V_r\sm R_m^{[r]}\),
the corresponding kernel on the homology side is the relative
group in \eqref{eq:AD}. The last \(N(r-m)\) coefficients are
free. Projection forgetting them is a homotopy equivalence of
pairs by contraction along the fibers. It corresponds to the
oriented affine trace, as one sees on a fiber disk. We can
therefore use high jets for a filtration and minimal jets for a product.

\subsection{The polar formula}
Fix \(m,\ell>0\), \(n=m+\ell\), \(m_1=m\), \(m_2=\ell\).
Use \(b_1=0,b_2=L>0\) and put
\begin{equation}\label{eq:polar}
 \begin{gathered}
 B_L(T)=T^m(T-L)^\ell,\quad q_L=B_L^{-1},\quad
 t_i=\frac{\epsilon_i}{T-b_i},\\
 \epsilon_1=e^{-\pi\ii\ell/m}L^{-\ell/m},\qquad
 \epsilon_2=L^{-m/\ell}.
 \end{gathered}
\end{equation}
The phase in \(\epsilon_1\) uses the logarithm with argument \(\pi\)
on the negative real ray. We will put a superscript \(L\) on
\(b_i,t_i,\epsilon_i\) when there are two separation parameters.
For the polynomial representatives of jets define
\[
 \Psi_L:V_m\times V_\ell\longrightarrow V_n,\qquad
       (\gamma_1,\gamma_2)\longmapsto
 j^n_{1/T}\big(\gamma_1(t_1)+\gamma_2(t_2)\big).
\]
We use the variable \(1/T\) at infinity. The map is a complex
linear isomorphism: the sum has denominator \(B_L\) and numerator
of degree less than \(n\), and its jet determines the numerator.
The separate summands are the principal parts at the two poles.

In general \(\Psi_L\) is not a map of the relevant pairs.
For instance let \(f=xy\), \(m=\ell=2\). Neither
\((L^2t^2,L^2t^2)\) nor the zero jet belongs to \(R_2\), but
their image is the jet of \((T^{-2},T^{-2})\), in \(R_4\).
The input in this example is unbounded as \(L\) increases.
The point of the next estimate is to work instead with fixed
finite chains and, later, with uniformly bounded holomorphic germs.

\begin{lem}[Support for converging germs]\label{lem:support}
Let \(L\to\infty\), and let \(a_i^L\) be centered \(\C^N\)-valued
holomorphic functions on a common disk \(|t|<r_0\), converging to
\(a_i\) uniformly on compact subsets. Let \(0\le \sigma_L\le1\) and set
\[
 c_i^L=j^{m_i}a_i^L+\sigma_L(a_i^L-j^{m_i}a_i^L),\qquad
 Y_L(T)=\sum_i c_i^L(t_i^L).
\]
If \(j^n_{1/T}Y_L\in R_n\) along the sequence, then
\(j^{m_i}a_i\in R_{m_i}\) for both \(i\).
\end{lem}
\begin{proof}
Pass to a subsequence on which \(\sigma_L\) converges.
Choose \(0<r<r_0\) so small that the sums \(Y_L\) take values
in a common domain of holomorphy of \(f\) where \(|t_i^L|\le r\)
for both \(i\). This is possible by centering and the uniform
Cauchy bounds on a smaller disk.
The domain is the sphere less two disjoint open disks.
By the output condition \(G_L=B_L f(Y_L)\) extends across infinity
with value one. On \(|t_i^L|=r\), the identity
\[
 B_L\left(b_i+\frac{\epsilon_i}{t}\right)
   =t^{-m_i}\left(1+\frac{\epsilon_i}{(b_i-b_j)t}\right)^{m_j},
        \qquad j\ne i ,
\]
gives a uniform bound for \(G_L\).
The Cauchy formula therefore writes
\(G_L=1+\sum_i g_i^L(t_i^L)\), with \(g_i^L(0)=0\) and
\(|g_i^L(t)|\le C|t|\) for \(|t|\le r/2\). Indeed the positive
Laurent coefficients in the rescaled variable are bounded by
\(C_0 r^{-a}\) in degree \(a\), by integration on the corresponding
boundary circle; sum the geometric series.
For fixed \(0<|t|<r/2\) take \(T=b_i+\epsilon_i/t\).
Every other argument tends to zero, and \(B_L(T)\to t^{-m_i}\).
It follows that
\[
       t^{-m_i} f\big(\lim_L c_i^L(t)\big)=1+O(|t|).
\]
The first \(m_i\) Taylor coefficients are independent of the
multiplier of the tail. This is the claimed contact condition.
\end{proof}

Let \(a\in\AH_m^j(f)\), \(b\in\AH_\ell^k(f)\). Use ordinary
Alexander duality \(\AD\) with the front-face cap convention,
so the cochain acts on the first factor of the diagonal.
Represent \(\AD_m(a),\AD_\ell(b)\) in \eqref{eq:AD} at the minimal
jet orders by finite relative cycles \(c,c'\). For sufficiently large
\(L\) define the auxiliary product \(\star_{\rm rel}\) by
\begin{equation}\label{eq:fusion}
       \AD_n(a\star_{\rm rel} b)
             =\big[(\Psi_L)_\#(c\times c')\big].
\end{equation}
Indeed the boundary of the product chain, after cancellation
of its internal faces, has compact support disjoint from
\(R_m\times R_\ell\). Failure for arbitrarily large \(L\)
would contradict Lemma~\ref{lem:support} on a converging
subsequence in that compact set. The same argument applies to
prisms in \(L\), to chains changing the representatives, and to
their boundaries in the complements. Thus \eqref{eq:fusion}
is independent of these choices.

The restricted fusion of \cite[(2.6)]{Fusion} is
\begin{equation}\label{eq:fusion-sign}
              a\star b=(-1)^{jk}a\star_{\rm rel}b .
\end{equation}
Indeed, for the product of the two ambient spaces the front-face cap gives
\[
 \AD_{V_m\times V_\ell}(a\boxtimes b)
      =(-1)^{jk}\AD_m(a)\times\AD_\ell(b).
\]
The second cochain, of degree \(2\ell d+k\), passes the remaining
chain in the first factor, of dimension \(2m-j\). This gives the
displayed sign, also for the relative groups by excision. Iterating
gives the exponent \(\sum_{p<q}j_pj_q\) for inputs of degrees \(j_p\).
Forgetting extra jet coefficients shifts degrees by even integers
and preserves this convention.

\begin{ex}[Two smooth branches]\label{ex:branches}
Take \(f(x,y)=xy\). For \(m>1\) the order pair
\((a,m-a)\), \(1\le a<m\), cuts out an open and closed piece
of \(R_m\). The lower coefficients vanish and
\(x_a y_{m-a}=1\); the remaining \(m\) coefficients are free.
Thus this piece is \(\C^*\times\C^m\) and contributes one
copy of \(\Q\) in each of \(j=1,2\). One has \(R_1=\varnothing\).

In this example every product of positive orders is zero.
Only \(j=k=1\) requires checking. By the Thom isomorphism,
a generator on the indicated piece is represented by a small
normal disk bundle over the circle
\((x,y)=(u z^a,u^{-1}z^{m-a})\), \(|u|=1\). Use a metric
invariant under \(S^1\) acting on the two coordinates with
weights \(1,-1\). The disk bundle has real dimension \(2m-1\),
misses zero, and its boundary misses the entire \(R_m\).
For two such bundles their product maps by \(\Psi_L\) into
\(V_n\sm\{0\}\), equivariantly for the diagonal circle action.
For large \(L\) the boundary misses \(R_n\) by
Lemma~\ref{lem:support}. The action is free on this target
and on the source. On the quotients the source dimension is
\(2n-3\), whereas every piece of \(R_n/S^1\) has codimension
\(2n-2\). By transversality the quotient map can be deformed,
fixed near the boundary, to miss those pieces. Lift this
homotopy to the original map by a connection on the target
circle bundle. It is a homotopy of relative cycles to a cycle
in the complement, proving the assertion. This also shows why
knowing just the two nonzero degrees need not settle the product.
\end{ex}

\section{Finite-slope Floer data}\label{sec:floer}

This section fixes the directions of the maps. In particular the
Floer puncture on a cap will be a positive end, hence an input.
We keep all slope comparisons inside the first interval of
admissible positive slopes.

\subsection{Ends and grading}
Let \((M,\lambda_M)\) be a compact exact Milnor fiber, with
\(\omega=\dd\lambda_M\), completed by a product end of primitive
\(R\alpha\), where \(\alpha\) is the contact form of the link.
The letter \(R\) here denotes the radial coordinate, not a contact
locus. A product neighborhood of the link in the whole Milnor
tube will be constructed in Section~\ref{sec:tube}.
Use the mapping torus with
\((t+1,x)\sim(t,\phi x)\); on the \(m\)-fold pullback an orbit in
flat coordinates satisfies
\[
 \dot x=X_{H_t}(x),\qquad \phi^m x(t+1)=x(t),\qquad
       \iota_{X_H}\omega=-\dd H.
\]
The Hamiltonian is \(aR\) up to a constant on the collar.
Since \(\iota_{R_\alpha}\dd(R\alpha)=-\dd R\), this means
\emph{positive} Reeb time \(a\), as in \cite[Definition~4.1]{Mc}.
Here \(0<a<a_0\), where \(a_0\) is a lower bound for the periods
of all closed Reeb orbits. Such a positive bound exists by
compactness and the local flow boxes of the nonvanishing Reeb field.
There is no orbit in the linear collar: a trajectory meeting
it stays on its radial level, and the slope is below the Reeb
periods. On the compact part make the return map transverse to
the diagonal by local Hamiltonian variations. Indeed the variation
of its value at a fixed initial point is the integral of the
varying Hamiltonian vector field transported by the remaining
flow and monodromy. These transports are invertible. A bump
on a short time interval therefore gives all endpoint directions.
Compactness and transversality give finitely many nondegenerate
orbits. Freeze this Hamiltonian before varying \(J_t\).
The time here and in the cylinder tests below is the time of
the actual \(m\)-fold pullback; these data need not descend
to one turn.

Write \(s+\ii t\) for local conformal coordinates with period
one in \(t\) on a cylinder. The equation is
\begin{equation}\label{eq:floer}
            u_s+J_t(u)(u_t-X_{H_t})=0 .
\end{equation}
If the bundle carries a connection, take vertical derivatives.
We use \(J\) compatible with the vertical form and cylindrical
on the product end, with \(J\del_{\log R}=R_\alpha\).
On a regular Milnor fiber the residue is the nonvanishing
vertical form specified by
\(\dd f\wedge\Omega_f=\dd x_1\wedge\cdots\wedge\dd x_N\).
Use its determinant trivialization and continue it for deformed
compatible structures. We count a positive full rotation of a
complex line as \(+2\) in the Maslov contribution. Thus
\(|x|=d-\mu_{\CZ}(x)\). Choose a unitary frame \(e(t)\) of the
vertical bundle along the section of the mapping torus over
the circle, with determinant of positive residue phase.
Such a frame exists since \(\mathrm{SU}(d)\) is connected.
Periodicity in flat coordinates means \(D\phi^m e(1)=e(0)\).
For the Hamiltonian
flow \(\psi_H^t\) the path for the index is
\[
  e(t)^{-1}D\psi_H^t e(0),\qquad
  e(1)^{-1}D\psi_H^1 e(0)=e(0)^{-1}D(\phi^m\circ\psi_H^1)e(0).
\]
Two such frames differ by a loop of determinant winding zero
and hence are homotopic. If the determinant of another frame
has residue winding \(w\), one adds \(2w\) to the index computed
in that frame to obtain the index in \(e\).
At a stationary point of a sufficiently small autonomous Morse
Hamiltonian in a constant frame, the initial crossing form is
the Hessian and there is no later crossing. The index is half the
signature, so the degree is the Morse index. A \(t\)-independent
solution of \eqref{eq:floer} is a negative gradient line of \(H\).

A primitive \(\lambda\) on the mapping torus determines the
unperturbed connection by \(\dd\lambda\)-orthogonality to the
fibers. In this convention the action on sections is
\[
 \AAc(x)=\int_{S^1}\big(x^*\lambda-H_t(x)\,\dd t\big).
\]
The action increases from the negative end to the positive end
along \eqref{eq:floer}.
\begin{equation}\label{eq:action}
          \frac{\dd}{\dd s}\AAc(u(s,\cdot))
                 =\int_{S^1}|u_s|^2\,\dd t.
\end{equation}
The formula follows by differentiation, using
\(\omega(u_s,X_H)=\dd H(u_s)\). It is global; there is no choice
of a disk bounding \(x\).

\subsection{Trajectories and pair of pants}
For an incoming orbit \(y\) and outgoing orbit \(x\), let
\(\FF_{xy}\) be the compactified space of nonconstant cylinders
modulo translation from \(y\) at \(+\infty\) to \(x\) at
\(-\infty\). Its dimension is \(|x|-|y|-1\).
The differential counts rigid members of \(\FF_{xy}\).
For the product use a sphere with two positive punctures of orders
\(m,\ell\) and one negative puncture of order \(n=m+\ell\).
Pull the mapping torus back by a circle-valued angular map \(\theta\)
which on the end coordinates is respectively \(mt,\ell t,nt\).
The markers specify the lifts along the two paths from the outgoing
ray to the incoming rays; they have zero increment, as in the slit
description in \cite[Sec.~3.2]{Kr}. We verify the particular paths in
Section~\ref{sec:collision}.
A compactly supported Hamiltonian one-form can be added on the
interior, with the prescribed data at the ends. On the collar
use \(R\eps\,\dd\theta\), where \(n\eps<a_0\). This realizes
slopes \(m\eps,\ell\eps,n\eps\). Denote the compactified space by
\(\Pants_{x;yz}\), with negative orbit \(x\) and ordered positive
orbits \(y,z\). Its dimension is \(|x|-|y|-|z|\);
its rigid members define \(\mu_{m,\ell}\).
We use a fixed parametrized surface; no quotient by interchange
or rotation of punctures is taken.

Here and below the equation for a vertical Hamiltonian one-form
\(\KK=K_s\dd s+K_t\dd t\) says
\[
   b=Ja,\qquad
   a=u_s^{\verti}-X_{K_s},\qquad b=u_t^{\verti}-X_{K_t}.
\]
Writing \(\partial^{\hor}\) for differentiation using the
unperturbed connection, direct expansion gives
\begin{equation}\label{eq:energy}
 \begin{split}
 |a|^2+F_{\hor}
  ={}&\dd(u^*\lambda-\KK(u))(\del_s,\del_t)\\
    &+\del_s^{\hor}K_t-\del_t^{\hor}K_s
                   +\omega(X_{K_s},X_{K_t}).
 \end{split}
\end{equation}
Here \(F_{\hor}\) is \(\dd\lambda\) evaluated on the two horizontal
derivatives. We use the same formula for bundles over a surface
mapped to a base disk. In the mapping-torus case \(F_{\hor}=0\).
On the product collar, if \(\KK=R\beta\), the equation implies
\begin{equation}\label{eq:radial}
   \Delta\log R=|\pr_{\ker\alpha}u_s|^2_{\dd\alpha,J}
                      -\dd\beta(\del_s,\del_t).
\end{equation}
Indeed, writing \(\rho=\log R\), one has
\(u^*\alpha=-\dd\rho\circ j_{\rm dom}+\beta\), where \(j_{\rm dom}\)
is the domain complex structure, and the contact-plane components
satisfy the ordinary Cauchy--Riemann equation.
The maximum principle thus applies for \(\dd\beta\le0\), in
particular for the closed angular form above.

\medskip\noindent\emph{Comparison of conventions.}
With \(\iota_{X_H}\omega=\dd H\) as in
\cite[Sec.~4.1.2]{BP} and \cite[Sec.~1.1]{U}, the same vector
field is generated by \(-H\). Thus the plus theory of
\cite[Secs.~5.1 and~6.2.3]{FP} uses a small negative slope.
The differential in \cite[Sec.~4.1.2]{BP} takes the negative
end to the positive end. Our cochains reverse this arrow.
The orientation convention for the dual lines is given below.

For clarity, the radial coordinate can also be changed. In a
logarithmic coordinate \(r=\log R\) the Hamiltonian \(-br\),
\(b>0\), in the opposite convention gives Reeb speed \(b/R\).
Keep the same data through an inner collar level, then interpolate
the radial speeds between \(a\) and \(b/R\), with both positive
and below the Reeb periods there and farther out. Integrating
the speed in \(R\) gives a Hamiltonian \(h(R)\) in our convention.
One may also use \(J\del_R=F'(R)R_\alpha\) with \(F'>0\),
preserving \(\ker\alpha\). For a cylinder the same calculation
as in \eqref{eq:radial} gives
\[
  \Delta F(R)+h''(R)\del_s R
       =|\pr_{\ker\alpha}u_s|^2_{\dd\alpha,J}.
\]
Indeed \(u^*\alpha=-\dd F(R)\circ j_{\rm dom}+h'(R)\dd t\).
Every excursion would attain an interior maximum since the
asymptotes lie below the collar. The strong maximum principle
with drift excludes it. The two extensions therefore give
the same generators and cylinders. This argument applies on
each boundary component. The product will use the linear
Hamiltonians and the ordered markers fixed above.

\subsection{Analytic inputs and orientations}\label{sec:analyticinputs}
We spell out the ordinary analytic results used here, so as to
distinguish them from the estimates needed for the marked caps.

\begin{itemize}
\item We use elliptic regularity and unique continuation for
Cauchy--Riemann type operators and the Sard--Smale theorem.
The short-circle Stokes argument below excludes rescaling
planes in the exact tame regions. At the separating limit
in Proposition~\ref{prop:binaryenergy} the two punctures extend
in bounded holomorphic coordinates about the origin.
On an ordinary cylinder with nondegenerate ends we use
exponential convergence, compactness by breaking for bounded
energy in the absence of bubbles, and the density of injective
points for a nonstationary trajectory. For the fixed-point
convention compare \cite[Sec.~2]{U}. For injectivity and the
localized transversality argument see
\cite[Theorems~4.3 and~5.1, Remarks~5.2 and~5.4]{FHS}.
\item We use the Fredholm and index theorem for asymptotically
nondegenerate real Cauchy--Riemann operators
\cite[Theorem~3, Remark~4 and Secs.~4--5]{Cant}.
The full-cylinder inverse at an invertible asymptotic operator
is proved in Appendix~\ref{sec:glue}. In our signs, for
complex rank \(k\) on a punctured surface \(\Sigma\), the real index
is
\begin{equation}\label{eq:RR}
 k\chi(\Sigma)+2c_1^{\rm rel}
          +\sum_{\rm positive}\mu_{\CZ}
          -\sum_{\rm negative}\mu_{\CZ}.
\end{equation}
All punctures are interior, so the zero count for the square
of the determinant is \(2c_1^{\rm rel}\) in the chosen end frames.
The residue trivializes the vertical determinant on the mapping
torus. We verify the end index convention below. We use
\(W^{1,p}\to L^p\) with \(p>2\) and unweighted norms on ends
with invertible asymptotic operator.
\item We use the orientation-line method of
\cite[Lemmas~1.4.5, 2.3.14 and Sec.~1.7]{Ab}.
For kernel gluing compare \cite[Lemma~26 and Remark~5]{Cant}.
We give the determinant comparison for our matched operators
in Section~\ref{sec:simultaneous-determinants}. It treats all
cuts and closing operators together, before passing to the
oriented boundary of a family.
\end{itemize}

\medskip\noindent\emph{The end index in \eqref{eq:RR}.}
In the frame \(e(t)\) above, write the limiting operator as
\(\del_s+A_x\), with \(A_x=J_0\del_t+B_t\) and \(B_t\) real
symmetric, as in Appendix~\ref{sec:glue}. Thus \(A=-A_x\) in
the notation \(\del_s-A\) of \cite{Cant}. By
\cite[Theorem~3(iii) and Sec.~5.1]{Cant}, the end contribution
at a positive puncture is the index of
\[
 \del_s+A(s),\qquad A(s)=J_0\del_t+B_{s,t},
\]
where \(B_{s,t}\) interpolates from complex conjugation
\(C\) to \(B_t\) and is constant in \(s\) on the tails.
We may compute this index at \(p=2\). On each tail the
eigenmode expansion for the invertible limiting operator
admits only decaying modes for an \(L^q\) solution,
\(1<q<\infty\).
Interior elliptic estimates then give exponential decay of
the kernel and adjoint kernel in every derivative, so their
dimensions are independent of \(1<p<\infty\).

Interpolate along the two segments from \(C\) to \(\lambda I\)
and from \(\lambda I\) to \(B_t\), where
\(\lambda>\max(1,\sup_t\norm{B_t})\) and \(\lambda\notin2\pi\Z\).
Use a smooth parameter increasing with positive derivative
inside each segment and flat at its endpoints. At the join
\(J_0\del_t+\lambda I\) is invertible. Every crossing is regular
since \(\del_s B_{s,t}\) is definite in the interior of each
segment. The self-adjoint operators \(-A(s)\) have common
domain \(W^{1,2}(S^1)\) compactly embedded in \(L^2(S^1)\),
equivalent graph norms and invertible limits. Applying
\cite[Theorem~4.21]{RS95} to \(-A(s)\) gives the sum of the
signatures of the forms
\[
       \xi\longmapsto
       \int_0^1\langle(\del_s B_{s,t})\xi(t),\xi(t)\rangle\,\dd t
       \qquad\text{on }\ker A(s).
\]
Indeed the minus sign in the index formula there cancels
the sign of the crossing form of \(-A(s)\).

Let \(\del_t\Psi_s=J_0 B_{s,t}\Psi_s\), \(\Psi_s(0)=I\).
On the positive tail this is the linearized flow in \(e(t)\).
Write \(\xi(t)=\Psi_s(t)v\) for an element of \(\ker A(s)\),
so \(\Psi_s(1)v=v\). For the standard symplectic form
\(\omega_0\), differentiating
\(\omega_0(\Psi_s(t)v,\del_s\Psi_s(t)v)\) in \(t\)
and integrating gives
\[
 \omega_0(\Psi_s(1)v,\del_s\Psi_s(1)v)
  =\int_0^1\langle(\del_s B_{s,t})\xi(t),\xi(t)\rangle\,\dd t .
\]
This is the crossing form of the graph of \(\Psi_s(1)\)
relative to the diagonal for the form \((-\omega_0)\oplus\omega_0\).
By homotopy and catenation around the \((s,t)\)-rectangle
\cite[Theorem~2.3 and Remark~5.4]{RS93}, the sum is the
path index at the positive end minus the reference path index.
The edge \(t=0\) is constant. The reference path
\(\exp(tJ_0C)\) has only the initial crossing since
\((J_0C)^2=I\), and its initial form \(C\) has signature zero.
Thus the end integer is precisely \(\mu_{\CZ}(x)\).

\medskip\noindent\emph{Compactness on the ordinary pieces.}
The energy of ordinary cylinders is an action difference. On ordinary pants
\eqref{eq:energy} adds a bounded integral on a fixed compact set.
Equation~\eqref{eq:radial} confines the images.
Rescaling at a gradient blowup would give a nonconstant
holomorphic plane \(v\) of finite energy and relatively compact
image in an exact fiber. This is impossible by Stokes alone.
Indeed, for the image length \(l(r)\) of the circle of radius \(r\),
Cauchy--Schwarz and finite energy give
\(\int_1^\infty l(r)^2\,\dd r/r<\infty\).
Choose \(r_i\to\infty\) with \(l(r_i)\to0\). For a primitive
\(\lambda\) of the taming form, bounded on the image closure,
\[
  0\le\int_{|z|\le r_i}v^*\dd\lambda
     =\int_{|z|=r_i}v^*\lambda\le C l(r_i).
\]
Thus the whole plane has zero area. Elliptic compactness on compact
subsets then applies. For the ends, translates have the same bounds,
and finite energy makes any limit on intervals going to infinity
a stationary orbit. There are finitely many isolated orbits, so
continuity excludes switching between their disjoint neighborhoods
arbitrarily far out. In an orbit chart the linearization is
\(\del_s+A\) for a self-adjoint invertible asymptotic operator \(A\),
up to a perturbation tending to zero. The full-line inverse
estimate applied to a cutoff of the difference from the orbit
bounds its norm on a tail by a constant times its norm on the
first unit strip. To see this without assuming integrability on
the tail, cut off at a distant second strip as well, absorb the
small coefficient error, and let that strip tend to infinity.
The bound, iterated on successively shorter tails, gives exponential
decay, and elliptic estimates give decay of derivatives.
In a sequence a departure from the orbit neighborhoods yields a
translated nonconstant level. Strict action increase and the finite
action list bound the number of such levels. The same inverse estimate
excludes additional energy on intervening cylinders, as detailed in
Appendix~\ref{sec:glue}. This argument is for \emph{fixed} ends.

We give the localized injective-point argument, since in
Section~\ref{sec:energy} some open subsets of the target will
have prescribed \(J_t\). In a time chart for a nonstationary
cylinder set \(F(s,t)=(t,u(s,t))\). Where \(u_s\ne0\)
this is an immersion, and that set is open dense by unique
continuation. On a small embedding patch of it, the inverse
images of the critical image and of the two asymptotic graphs
are meagre. Indeed project to two coordinates giving a local
diffeomorphism on the patch and apply Sard to compact exhaustions
of the rank-deficient set and to those graphs. If the patch
contained no regular injective point off these images, take
a smaller patch with closure in it. Its remaining points would
be covered by inverse images of countably many compact embedding
patches of the other regular preimages, outside the original
patch. Baire gives an open overlap. Locally it is of the form
\(u(s,t)=u(\sigma(s,t),t)\). Substitution into the cylinder
equation gives
\[
       (\sigma_s-1)u_s(\sigma,t)
                   +\sigma_t J_t u_s(\sigma,t)=0 .
\]
Thus \(\sigma=s+c\) for a nonzero constant \(c\). Unique
continuation would make the solution periodic in \(s\),
contrary to nonzero finite energy. At an injective point off
both asymptotic graphs one can shrink to an open patch of
such points, using convergence on the ends and local
embeddedness.

On a cylinder one can now vary \(J_t\) in any allowed open
patch containing a regular injective point. At a nonzero vector, infinitesimal
compatible variations of \(J\) span the tangent space: in unitary
coordinates they are given by complex symmetric matrices acting on
the conjugate vector. A cokernel element would therefore vanish
on an open patch by testing these variations, and globally by
adjoint unique continuation. On an ordinary nonstationary
cylinder an allowed patch exists near either asymptote, in
the interior before the linear collar. When additional regions
are protected we will exhibit the patch separately. A stationary
cylinder has the invertible operator of Appendix~\ref{sec:glue}.

On a surface with a fixed source, instead vary the compact
Hamiltonian one-form by \(B(s,t,y)\,\dd t\) on an open strip,
where \(y\) denotes a fiber point. The equation variation is
\(-J X_B\). A source bump times a fiber function with prescribed
differential gives all vertical directions there, even at a
constant solution or a multiple cover. The variation is a
one-form on the source, not necessarily a multiple of the
differential of an angular projection. For ordinary pants
and continuation pieces the radial bound allows these tests:
first keep the data linear above an inner collar level, then
allow arbitrarily small changes below a slightly larger one.
At fixed positive slopes compactness, including the stationary
levels, keeps all images below an intermediate level as the
changes tend to zero. The argument for marked surfaces is in
Sections~\ref{sec:compact} and~\ref{sec:family}.

\medskip\noindent\emph{Smooth choices.}
Here is a common parameter space for these regularity
arguments. Fix allowed patches of compact closure (in time
and target for stationary variations). Take a countable list
\(B_j\) of smooth tests compactly supported there, dense among
such tests in the \(C^1\) norm after extension by zero.
For a compatible structure use tangent
sections \(Y\) in a chart at \(J_*\), for instance
\[
          Y\longmapsto
          e^{J_*Y/2}\,J_*\, e^{-J_*Y/2}.
\]
Indeed \(Y\) is symmetric for the compatible metric and
anticommutes with \(J_*\), so the exponential is symplectic
and the chart differential at zero is the identity. It stays
pointwise invertible in a small ball. For either kind of
test take parameters \(a\in\ell^2\) and use
\[
          B(a)=\sum_{j\ge1}
          \frac{2^{-j}a_j B_j}{1+\sum_{s=0}^j\norm{B_j}_{C^s}} .
\]
This is continuous linear into every fixed \(C^r\) space:
only finitely many summands have \(j<r\). The sum extends
smoothly by zero across the edges of the allowed patches.
Each listed direction occurs with a nonzero multiplier.
Consequently the tests still detect each cokernel by density,
also at a nearby \(J\) by the chart differential. A small
parameter ball controls any prescribed finite list of norms.
On stationary ends a variation of \(J_t\) multiplies
\(u_t-X_{H_t}\), which belongs to \(L^p\) in the fixed
asymptote chart.

Use fixed Sobolev charts, pulling back the operators first
in a family with moving domains. The \(C^r\) bounds for every
\(r\), the \(W^{1,p}\) algebra property for \(p>2\), and the
fixed end charts give smooth universal equations into \(L^p\).
Write \(D\) for the map
derivative, including any finite family parameters, and
\(E\) for the test derivative. When the preceding adjoint
test applies, \([D,E]\) is onto with a bounded right inverse:
add finitely many test directions spanning the cokernel of
the Fredholm operator \(D\) to a complement of its kernel.
The universal zero set is smooth, and the derivative of its
projection to the parameter ball fits into
\[
  0\longrightarrow\ker D\longrightarrow\ker[D,E]
   \longrightarrow\ell^2\xrightarrow{[E]}
            \operatorname{coker}D\longrightarrow0 .
\]
Thus this projection is Fredholm, and a regular value gives
surjectivity of \(D\). The spaces are separable and the
projection is smooth, so \cite[Theorem~1.3]{Smale} applies on
each index stratum. A countable intersection gives simultaneous
regular choices in arbitrarily small balls, relative to the
data kept fixed. For the cap with critical preimages it is the
full ambient equation to which we apply this argument; the
fixed-solution test is proved in Section~\ref{sec:fredholm}.

For a real Fredholm operator \(D\) we use the orientation line of
\(\det D=\det\ker D\ot(\det\operatorname{coker}D)^\vee\).
It is the rational line generated by the two orientations with
opposite generators summing to zero, of parity \(\ind D\bmod 2\).
We write the determinant identities also for these lines.

For each orbit \(x\) choose a closing operator on a plane with
one negative cylindrical end, equal there to the limiting
operator at \(x\). In the residue trivialization take relative
first Chern number zero. One can take a trivial complex bundle
in an end frame of this determinant class and extend the
zeroth-order term by a cutoff. Its orientation line \(o_x\)
has parity \(|x|\) by \eqref{eq:RR}. The cochain line is
\(o_x^\vee\). On parametrized cylinders and pants our order
of closing the positive ends is
\begin{equation}\label{eq:lines}
 \det D_{x;y}\ot o_y\simeq o_x,\qquad
 \det D_{x;yz}\ot o_z\ot o_y\simeq o_x.
\end{equation}
For a cap with positive end \(x\) we close with \(o_x\)
and use the complex orientation after closure. Choose an
orientation generator at each orbit and the dual generator
on the cochain side. A change of sign changes both generators
together, so the resulting maps of lines are independent of
these choices. On a nonconstant
cylinder remove the translation vector \(\del_s u\) first, and
multiply the resulting unparametrized orientation by
\((-1)^{|x|+1}\). With this convention the positive-input
cap has the ordinary chain boundary sign. We verify all the corner
signs in Section~\ref{sec:product}. In particular the product is
the Floer cochain product, without passing to its transpose.

For comparison, keep the same bases of the orientation lines.
Let \(d_0,\mu_0\) count the same rigid solutions, removing
\(\del_s u\) first with no extra sign and closing the positive
ends in input order \(o_y,o_z\). For inputs of degrees \(j,k\)
our differential and product are
\[
      d|_j=(-1)^j d_0|_j,\qquad
      \mu|_{j,k}=(-1)^{jk}\mu_0|_{j,k}.
\]
Indeed the rigid cylinder has \(|x|=j+1\), and interchanging
the two closing lines gives the Koszul sign. Multiplication by
\((-1)^{\binom j2}\) in degree \(j\) intertwines the two
conventions, since
\[
 \binom{j+1}{2}-\binom j2=j,\qquad
 \binom{j+k}{2}-\binom j2-\binom k2=jk .
\]
We use \(d,\mu\) throughout. The separated caps give the ordered
product of relative chains in \eqref{eq:fusion}. We apply
\eqref{eq:fusion-sign} only when passing from the resulting
cohomology identity for \(C_m\) to the one for \(\widetilde C_m\).

\subsection{Independence within the positive interval}\label{sec:slopes}
\begin{lem}\label{lem:slopes}
Continuation from \(a\) to \(b\), for \(0<a\le b<a_0\), is an
isomorphism. It is compatible with composition and with the
products at slopes \(m\eps,\ell\eps,n\eps\) when the per-turn
slope \(\eps\) increases within \(0<n\eps<a_0\).
\end{lem}
\begin{proof}
Put \(b\) at the negative end and \(a\) at the positive end.
Choose the slope nonincreasing in \(s\).
Equations~\eqref{eq:energy} and~\eqref{eq:radial} apply, with
bounded curvature on the compact part. On a continuation
cylinder the transition has a fixed position, so the index
from \(y\) to \(x\) is \(|x|-|y|\). With the closing order
\eqref{eq:lines}, its rigid count is a cochain map. Indeed,
in dimension one the negative and positive breaks have signs
\((-1)^{|x|+1}\) and \((-1)^{|x|}\), respectively. At the negative
end translation is outward. At the positive end minus translation
is outward and passes the rigid continuation factor, with cylinder
normalization \((-1)^{|x|+1}\) there as well.

Homotopy with fixed ends gives independence of the transition,
and stretching a stationary cylinder between two transitions gives
composition. These are the one-input cases of the interval
argument below. For identical data a stationary solution has the
invertible full-cylinder operator of Appendix~\ref{sec:glue} and
induces the identity of its orbit line. A nonconstant solution
carries a translation, so cannot contribute in index zero. At
equal slopes the reverse change of compact data is admissible,
giving the inverse on cohomology.

For different slopes normalize the additive constant on the
common linear collar to zero. Represent the second complex by
the same compact data and replace \(aR\) outside a linear collar level
\(R_0\) by \(aR+(b-a)h(R)\), where \(h=0\) near and below \(R_0\),
\(0\le h'\le1\), and \(h'=1\) at infinity. No orbit is added.
For continuation replace \(b-a\) by \(\chi(s)(b-a)\) with
\(\chi'\le0\). There is no excursion beyond \(R_0\):
take the inverse image \(D\) of a superlevel at a nearby regular
value where \(h=0\). It is compact and
\[
 0\le E_D=\int_{\del D}(u^*\lambda_M-H_s\dd t)
                 +\int_D\del_sH_s\,\dd s\,\dd t\le0 .
\]
Indeed on the boundary \(RH_s'=H_s\) (the prime denotes the
radial derivative). Evaluating the first integrand on the
positive tangent \(j_{\rm dom}n_{\rm out}\) gives
\(\dd R(\dd u(n_{\rm out}))\le0\), since \(\lambda_M J=\dd R\).
The bulk derivative is nonpositive. A regular crossing would give
strict inequality. This applies also to the stationary equations,
so the two complexes and this continuation agree with the
unchanged interior calculation. Fixed-slope invariance now proves
the assertion for any representatives.

For the product take \(0<\eps\le\eps'\) with
\(n\eps'<a_0\). Write \(\Phi_j\) for the continuation cochain
map from \(j\eps\) to \(j\eps'\) at order \(j\). We compare
\[
 F_0=\Phi_n\mu^\eps_{m,\ell},\qquad
 F_1=\mu^{\eps'}_{m,\ell}(\Phi_m\ot\Phi_\ell).
\]
Choose regular pants and continuation data. At the initial
end of an interval stretch the output neck in \(F_0\). At the
final end stretch both input necks in \(F_1\) with the \emph{same}
length \(T\). On these tails keep the data on the constituent
surfaces fixed, inserting only stationary cylinders.

Glue by matching \(t\), extending the prescribed paths along
\(t=0\) on the cylinders. The lifted angular increments remain
zero. At finite truncations of the two stretches identify the
marked surfaces by matching the collars and ordered paths and
extending over the cut disks. The difference of the angular
maps lifts to a real function since the boundary circles
generate first homology. The lift vanishing on the output
collar vanishes on the input collars by the path condition.
It gives an interpolation relative to the ends, along which we
pull back the mapping torus. Interpolate the domain structures
and compact data relative to the same ends. On the link collar
the two forms \(\beta\) agree on the cylindrical ends and
satisfy \(\dd\beta\le0\), so use their convex interpolation.
Equations~\eqref{eq:radial} and~\eqref{eq:energy} now give
confinement and a uniform energy bound. The stationary
stretches add no curvature.

We detail the compactification at the simultaneous stretch.
Write \(I=|x|-|y|-|z|\) for the fixed-domain index. The
homotopy counts solutions for \(I=-1\), and its boundary
calculation uses \(I=0\). Consider all \(I\le0\) so as to
include possible broken limits. As \(T\to\infty\) the
distinguished pieces are the pants and two continuation
cylinders. Extract all further nonconstant solutions of the
stationary equations on the inserted cylinders and external
arms by Section~\ref{sec:analyticinputs}.
Writing \(i_v\) for the fixed-domain index at each distinguished
piece, cancellation of the intermediate degrees gives
\[
 I=\sum_v i_v+
     \sum_{\text{extra trajectories from } b\text{ to }a}
                 (\dim\FF_{ab}+1).
\]
Each \(i_v\ge0\) by regularity. Every extra trajectory costs at
least one before removing translation. Thus no such limit exists
for \(I<0\), and for \(I=0\) the limit is an ordered rigid
triple with no extra levels. A stationary continuation solution
still belongs to its distinguished cylinder with fixed origin.

At each triple the three component operators are invertible.
Apply the fixed-length construction of Appendix~\ref{sec:glue}
first with two independent lengths and restrict to
\(T_1=T_2=T\). The left and right inverse errors are
\(O(T^{-1}+e^{-cT})\), the equation error is \(O(e^{-cT})\),
and the unique small correction depends smoothly on finite \(T\).
The estimate on the two end strips of each neck puts every
nearby solution in the uniqueness ball. This gives one
half-interval per triple, with a single parameter line, also
when the two labeled inputs agree. In particular we need no
independence of the two total lengths on a stratum with further
breaks. The output stretch has the same proof with one neck.
The rigid tuples form finite sets by the same index argument
on their factors. Compactness and exhaustion therefore give
regular tails in these indices, which we keep fixed while
regularizing the parameterized equation on the compact middle
as in Section~\ref{sec:analyticinputs}.

Orient by the increasing parameter first. The endpoint counts
are \(F_1-F_0\), since the rigid continuation factors have
index zero and the closing lines contract in the prescribed
order. In the middle only a single rigid external trajectory
can break in dimension one. Let \(B(x;y,z)\) count the
zero-dimensional parameterized spaces. For a break at the
output, first input and second input, respectively, the
boundary signs are
\[
 -(-1)^{|x|+1},\qquad -(-1)^{|x|},\qquad
 -(-1)^{|x|+|y|}.
\]
Indeed the parameter precedes the translation, reversing the
fixed-domain signs of \eqref{eq:signs} for a rigid trajectory.
Equivalently the first input translation passes the line
\(o_z^\vee\) and both positive translations point inward.
With \(d_\ot(y\ot z)=dy\ot z+(-1)^{|y|}y\ot dz\), the
oriented boundary identity reads
\[
 F_1-F_0=dH+H d_\ot,\qquad
 H(x;y,z)=(-1)^{|x|}B(x;y,z).
\]
For the one-input homotopies above omit the second input and
use \(I=|x|-|y|\). In the composition limit there are two
distinguished cylinders and one stretch. The same index and
sign calculations apply. This proves compatibility throughout
the indicated finite interval of slopes.
\end{proof}

\section{The Milnor tube and its completed projection}\label{sec:tube}

We distinguish two projections. The projection to the completed
base remains holomorphic. The projection to the base of the
physical Milnor tube becomes radial transport around a fixed
circle. We use this prescription for \emph{all} coefficients
in \eqref{intro:poly}, not just at zero.

\subsection{A common collar}
We need transversality to \emph{every} sufficiently small sphere
on the punctured zero fiber. We give the analytic argument,
cf.\ \cite[Corollary~2.9]{Milnor} for the algebraic case.
Choose an embedded resolution \(p\) beginning with the blowup
of zero, as in Section~\ref{sec:resolution}. Only embedded
resolution is used here. On the smooth strict transform the
maximal ideal pulls back to an invertible ideal. In coordinates
adapted to its divisor one has
\[
  |p|^2=U\prod_{j=1}^s|z_j|^{2a'_j},
       \qquad U>0,\quad a'_j>0.
\]
Indeed, after division by the common monomial the coordinate
functions have no common zero. Off the divisor, for
\(r_j=|z_j|\) the outward logarithmic derivative is
\[
 r_j\del_{r_j}\log |p|^2=2a'_j+O(r_j)>0
\]
when \(r_j\) is sufficiently small. A finite cover of the compact
exceptional locus on the strict transform and properness give the
assertion downstairs, since \(p\) is an isomorphism off that locus.

Fix a small closed Milnor ball inside this range, with a slightly
larger one on which the data extend. On a closed shell about its
boundary, \((f,|x|^2)\) has full real rank at the zero fiber.
Compactness gives the same rank for all sufficiently small base
values. Start with the usual primitive \(\lambda_{\rm st}\) of
the standard K\"ahler form. We now construct an exact product
on a smaller shell.

\begin{lem}\label{lem:collar}
After shrinking the base disk, a collar of the boundary can be
trivialized over the \emph{whole} disk, including its center, so
that a primitive there is \(R\alpha\) plus the pullback of a base
primitive. There is a smooth exact form \(\dd\lambda_0\) on the
tube and an almost complex structure \(J_0\) tamed by that form
such that \(f\) is holomorphic, the outer collar is split and
cylindrical, and in the interior away from the modifying shell
\[
        J_0=J_{\rm st},\qquad
        \dd\lambda_0=\omega_{\rm st}+C f^*\omega_{\C}.
\]
The collar can be kept unchanged for modifications of the
K\"ahler form supported farther in.
\end{lem}
\begin{proof}
Transport radially in the base with the symplectic connection
orthogonal to the fibers. On a smaller shell the transport exists
by compactness. Write \(w=re^{\ii\vartheta}\) for the base coordinate,
with \(\vartheta\) in radians. Subtract from the primitive the
differential of its integral along radial segments. The resulting
radial component vanishes. Its vertical part is independent of
\(r\), since the radial field is horizontal. The remaining part is
\(Q\,\dd\vartheta\), where
\[
 Q(y,r,\vartheta)=
      \int_0^r a\,\omega_{\rm st}
      ((\del_{\Re w})^{\hor},(\del_{\Im w})^{\hor})(y,a,\vartheta)\,\dd a .
\]
In fact differentiation in radius gives this integrand and the
constant is zero at the center. The transported angular vector
can be replaced by its horizontal part when paired with the
radial field. The form is smooth at \(w=0\): \(Q\)
is \(r^2\) times a smooth function of \(w\), by rescaling the integral
to the unit interval.

Extend the exact change by a cutoff and subtract a spatial cutoff
times \(Q\,\dd\vartheta\) in the shell. This leaves the vertical
two-forms unchanged. A common large \(C f^*\omega_\C\) ensures
positive horizontal area on the transition; the pullback is
smooth and nonnegative on complex lines in the unmodified region.
Use the horizontal lift of the complex structure of the base
together with compatible vertical structures interpolating to
a cylindrical one. In the unmodified region the standard
complex structure already has the required splitting at regular
points. It extends over the origin. On the punctured central
fiber the Liouville field for the standard primitive is a
positive multiple of the tangential gradient of \(|x|^2\),
hence is outward along the link by transversality. Its flow
gives the vertical coordinate \(R\) on the collar.
Shrink to a product radial level in the shell.
This is the usual change of Milnor boundary within a transverse
collar, since the levels on small nearby fibers are \(C^1\)-close
in the transport coordinates to the central ones.
\end{proof}

In particular this boundary convention inserts no twist. Two
product identifications so obtained, identified at the center,
differ by a family extending over the disk; the loop on a regular
circle contracts by restricting to smaller circles. An exact change
of the primitives and a cutoff of the horizontal coupling on a
common collar give a homotopy of exact regular bundles. This is the
positive monodromy with extendible boundary trivialization.
We do not change the monodromy by a prescribed nonextendible
boundary loop.

For a direct comparison with the cutoff convention of
\cite[Sec.~4c, Lemmas~4.9--4.12]{Seidel}, take a smooth function
\(\psi\) equal to one on the core and zero near the outer
boundary. Interpolate through
\[
       f(x)=\delta e^{2\pi\ii t}\big(1-u+u\psi(x)\big),
                            \qquad 0\le u\le1 .
\]
Here \(t\) is the external circle coordinate. We retain it in
the family of triples \((u,t,x)\) even at \(u=1\) where
\(\psi(x)=0\) on the outer collar. Only the outer shell changes.
In radial transport coordinates the equation there is a graph
over the central shell, since the derivative of the right side
in the two base directions is \(O(\delta)\). The graphs and
their vertical primitives are uniformly \(C^1\)-close to the
central ones. On a smaller collar interpolate
the primitives by a fixed spatial cutoff to the central primitive.
The vertical forms remain symplectic by this closeness, and the
connection is product on the collar. At \(u=0\) this agrees with
the preceding prescription there up to an exact term and a base
term. Interpolation joins the compact transition choices.
At \(u=1\) the cutoff fibers and their connection are already
product there. The residue grading extends by projection of the
vertical tangent spaces to the nearby complex kernels of \(\dd f\),
followed by compatible deformation. The resulting smooth family
of bundles over the external circle has the common collar required
by Lemma~\ref{lem:moser}. This comparison uses only shell
transversality.

\subsection{Regular bundles and exact transport}\label{sec:moser}
We will also use a primitive differing from \(\lambda_0\) near
the origin on the \emph{regular} tube. The following calculation
uses only the bundle over the circle, so it applies to the shell
interpolation above and to primitives defined only off the origin.

\begin{lem}\label{lem:moser}
Consider a smooth path of bundles of compact fibers over the
circle, with primitives varying smoothly over the path, symplectic
vertical forms and a common product collar up to the same base
form on every link component. The path may in particular vary the
positive radius of a regular Milnor circle. There are exact
identifications of the bundles over the angular coordinate,
equal to the product identification on the collar. In these
identifications the change of angular connection
is a Hamiltonian change, compactly supported after subtraction of
a base function. The same identifications pull back to all powers
and to the pants of Section~\ref{sec:floer}.
\end{lem}
\begin{proof}
Write \(P\in[0,1]\) for the path variable and \(\theta\in\R/\Z\)
for the circle coordinate. On the regular tube this means
\(f(x)=\delta(P)e^{2\pi\ii\theta}\). On the shell graphs use
\(\theta=t\) throughout, including where \(f(x)=0\).
Extend the slice primitives to a one-form \(\Lambda\) on the
total family, taking its parameter component on the product
collar to be a base function common to all components.
Include \(P\) in the exterior derivative of \(\Lambda\).
Choose \(Y\) projecting
to \(\del_P\) with \(\theta\) fixed and
\(\dd\Lambda(Y,V)=0\) for every vertical \(V\).
Vertical nondegeneracy determines \(Y\). It is the product
lift on the collar, so by compactness its flow \(F_P\) is
defined along the whole path. Cartan's formula on each
regular circle bundle gives
\begin{equation}\label{eq:moser}
 F_P^*\lambda_P=\lambda_0^{\rm ref}+\dd G_P+D_P\,\dd\theta,
 \qquad G_P=\int_0^P F_a^*(\Lambda(Y))\,\dd a ,
\end{equation}
where \(\lambda_0^{\rm ref}\) denotes the initial primitive of this path.
Indeed the integral of \(F_a^*(\iota_Y\dd\Lambda)\) vanishes on
verticals. Its coefficient \(D_P\) is a base function on the
collar, the same on all components. On the \(m\)-fold pullback
the Hamiltonian in the initial coordinates is consequently
\(F_P^*H_{P,m}-mD_P(mt,\cdot)\), in the convention
\(\lambda-H\dd t\). This proves the claim, including relative
exactness at a possibly disconnected link. In the regular tube
and the shell interpolation above, the residue grading extends
over the family and hence continues along this homotopy.
\end{proof}

\medskip\noindent\emph{The paths used for caps.}
The lemma concerns regular circles. To compare caps we also
specify the data toward the critical fiber. Fix the tube,
the modified shell of Lemma~\ref{lem:collar} and its smooth
central data \((\lambda_0,J_0)\). Use regular primitives defined
over the punctured base disk, equal to \(\lambda_0\) on this
shell, whose differentials are K\"ahler for \(J_{\rm st}\) in
the interior off the shell. In particular the unforced total
equation before clamping can always be taken to be the one for
\(J_0\). At the center we use \(\lambda_0\) itself for estimates.
On the split collar take \(Cr^2\dd\vartheta/2\) as primitive
of the base term \(C\omega_\C\) in Lemma~\ref{lem:collar}.

For any finite list of these choices interpolate both the
primitives on the common regular tube and the positive radii
by the same barycentric coordinates. On the resulting simplex
the radii have a positive minimum.
The vertical forms remain symplectic by positivity in the
interior and agreement on the shell. The same \(J_0\) works on
the overlap with the central equation for the entire simplex.

Transport from a reference vertex along straight paths depends
smoothly on the endpoint. For a parameter varying on a domain,
subtract the initial primitive and the full differential of
the function \(G\) in \eqref{eq:moser} from the transported
primitive. The difference vanishes on verticals by
\eqref{eq:moser}, hence is a sum of the angular and parameter
differentials with coefficients depending on the fiber point.
On the collar these coefficients are common base functions.
After subtracting them the resulting Hamiltonian one-form has
compact fiber support. Contracting paths with fixed endpoints
in the simplex gives a homotopy of the identifications, including
these parameter terms. Thus the fixed-end homotopies of
Lemma~\ref{lem:slopes} apply to the continuation and product
identifications made in this simplex.

\subsection{Completing the base}
Choose a small positive fiber value \(\delta\). Fix a smooth
nondecreasing function \(\rho:[0,\infty)\to[0,1]\), equal to
the identity near zero, positive away from zero and identically
one for large arguments. Set
\[
      C_\delta(w)=\delta\,\rho(|w|/\delta)\frac{w}{|w|}
                  \quad (w\ne0),\qquad C_\delta(0)=0 .
\]
Pull the Milnor tube back by \(C_\delta\), and denote the resulting
total space and its projections by
\[
 \EE_\delta=\{(w,x):f(x)=C_\delta(w)\},\qquad
                 \pi(w,x)=w,\qquad \widehat\pi(w,x)=x.
\]
In the product collar the fibers can be extended cylindrically.
The total space is smooth: near \(w=0\) it is the original tube,
and elsewhere the physical fiber is regular. More explicitly,
write \(\operatorname{hor}\) for the physical horizontal lift.
At a regular point put
\[
  \operatorname{Hor}_w b=
  \big(b,\operatorname{hor}_{C_\delta(w)}(\dd C_\delta(w)b)\big),
   \qquad
   J(\operatorname{Hor}_w b+V)=\operatorname{Hor}_w(\ii b)+J^{\verti}V
\]
for a base vector \(b\) and a vertical vector \(V\).
This is smooth even where \(\dd C_\delta\) has rank one.
It gives the holomorphic equation for \(\pi u\) and the vertical
Cauchy--Riemann equation. Where the clamp is the identity we
use the unforced total equation for \(J_0\) instead of writing
its coefficients in a singular horizontal splitting. The two
prescriptions agree on the regular overlap: the interior
K\"ahler choices give the same standard complex structure, and
the forms agree on the link shell. Thus the equation is smooth
across the critical point and integrable near it. Vertical
perturbations vanish there. On the high base, where the
clamp is already constant in radius, the pulled-back primitive
comes from a one-form \(\beta\) on the mapping torus. In flat
coordinates \(\dd\beta\) has vertical symplectic restriction and
kernel the angular and radial horizontal directions.

\subsection{The gauge at a pole}\label{sec:gauge}
Write \(q\) for a fixed model meromorphic projection, \(g=\pi u\)
for a variable one, and \(h=g/q\). Use regions on which \(q,g\)
are both high and \(|h-1|<1/2\). Fix \(H_\theta=R\) on the vertical
collar with a smooth mapping-torus extension over the compact part.
It can be taken zero off a slightly wider shell, in particular
over all the exceptional core regions used below.
The per-turn slope is \(\eps>0\). Consider
\[
                \beta_\eps=\beta-\eps H_\theta\,\dd\theta.
\]
The kernel of \(\dd\beta_\eps\) is generated in unperturbed
flat coordinates by the base radial field and
\(\del_\theta+\eps X_{H_\theta}\). It is a flat connection.
Use the logarithm of \(h\) near \(1\) to transport from \(q\)
to \(g\) along the segment in logarithmic coordinates, with
\emph{this} connection. Denote the transport by \(\Psi\).

\begin{lem}\label{lem:gauge}
Let \(v\) be the corresponding section over \(q\). The transport
\(u=\Psi(v,h)\) preserves the pullback of \(\dd\beta_\eps\) exactly,
even for varying \(h\). On the product collar the one-form
\(\eps q^*\dd\theta\) in the reference equation becomes
\(\eps g^*\dd\theta\) in the physical equation.
\end{lem}
\begin{proof}
Regard the interpolation \(\Psi_\tau\) as a family on the
space of \((v,h)\), with \(\Psi_0\) the projection.
Its velocity lies in the kernel of \(\dd\beta_\eps\); hence
\[
  \Psi_1^*\beta_\eps-\Psi_0^*\beta_\eps
       =\dd\int_0^1\beta_\eps(\del_\tau\Psi_\tau)\,\dd\tau .
\]
This is an identity of forms on the space of both variables.
On the collar the transport is Reeb translation by
\(\eps(\theta_g-\theta_q)\); it preserves \(R,\alpha\).
Differentiating this translation proves the second assertion.
\end{proof}

On these regions we prescribe the scalar holomorphic equation
and a fixed equation in the \(q\)-frame, independent of \(h\).
The latter includes any additional compact perturbations and the
regular end data. Transport the vertical \(J\) with the equation.
Thus in the \(q\)-frame all orbits and their asymptotic operators
are fixed, not merely isotopic. The use of a flat connection that
omitted the slope would leave a term involving \(\dd\arg h\).
For a collar of the cutting circle the equations on both sides
are prescribed in the same coordinates, namely the product
equation in \((h,v)\). Away from it one can interpolate the
compatible structures by the compatible polar construction on
metrics, and the additional vertical Hamiltonian one-forms in
the affine space of perturbations. In the regular part use scalar
coordinate \(w\), not its clamped physical value. In particular
the projection of the full equation is the unperturbed
Cauchy--Riemann equation even before imposing the equations.

\section{Caps with a variable scalar projection}\label{sec:fredholm}

In this section we describe the equations and verify their index
and regularity. They apply both to the unary cap and to the
two-pole surface before and after cutting at high base values.
We require the ordinary integrable ambient equation near
every preimage of the ambient origin, including any such
preimages other than the mark.

\subsection{Domains and equations}
Consider a sphere with a fixed marked point \(z_0\), and with
\(b\) distinct labeled positive punctures, \(b=1\) or \(2\), of
total order \(n\). Let \(D\) be their polar divisor. The
reference meromorphic function \(q\) has precisely these poles
and just one zero, of order \(n\) at \(z_0\).
For one puncture we use \(z_0=0\), the pole at infinity,
and \(q=z^m\), \(n=m\); the coordinate \(z\) is physical,
not rescaled in taking the jet. For two poles we use
\eqref{eq:polar} with mark \(T=\infty\).
A cap has the condition
\[
                   u(z_0)=(0,0)\in\EE_\delta.
\]

Choose high disks about the poles, possibly one disk covering
both in a region where \(q\) is high. On their complement we
take an ambient map \(u\) satisfying the equation of
Section~\ref{sec:tube}. In particular the equation is the ordinary
holomorphic equation near every preimage of the origin. At a
regular value the vertical equation is allowed compact perturbations
and compatible almost complex structures, and its scalar component
is \(\dbar(\pi u)=0\). On each high disk take two unknowns:
\begin{itemize}
\item a scalar \(h\) on the \emph{filled} disk with \(|h-1|<1/2\).
It is an arbitrary \(W^{1,p}\) field in this open set before imposing
the equation \(\dbar h=0\);
\item a section \(v\) over \(q\) on the punctured disk, solving
the chosen vertical equation, with fixed asymptotic orbits.
\end{itemize}
On the common boundary require
\begin{equation}\label{eq:seam}
          h=\frac{\pi u}{q},\qquad
          v=\PT^\eps_{\pi u\to q}(u).
\end{equation}
Here the transport is the inverse of Section~\ref{sec:gauge}.
Use the same equations on both sides of an open collar of
the seam. Moving a seam in such a collar is simply the coordinate
change \eqref{eq:seam}; it changes neither solutions nor the
linearized problem. One can also pass from one filled disk to two
smaller ones when the intervening compact region contains no pole
and is in these gauge coordinates.

On a solution \(g=\pi u\), extended by \(qh\) on the high disks,
is a meromorphic function on the sphere, vanishing at \(z_0\)
and with poles bounded by \(D\). Thus
\begin{equation}\label{eq:scalar}
 \begin{array}{ll}
   g=z^m+\sum_{a=1}^m c_a z^a,& b=1,\\[2mm]
   g=P(T)/B_L(T),\quad \deg P<n,& b=2.
 \end{array}
\end{equation}
We allow all these coefficients and cut off only in small
compact neighborhoods of the reference projection. We choose
the neighborhoods so the gauge inequality is strict with a margin.
For one pole this follows at once from
\(|g/q-1|\le\sum|c_a||z|^{a-m}\) on \(|z|\) bounded below.
We give the uniform two-pole choice in
Section~\ref{sec:family}. Near the mark \(C_\delta(g)=g\).
Consequently the evaluation belongs to the required restricted
locus if and only if \(c=0\) or \(P=1\), respectively:
in the latter case multiply the required expansion at infinity
by \(B_L\). We call this the \emph{exact projection}.
The leading coefficients at the poles are not fixed independently.

For clarity, the vertical data throughout can be arranged as
follows. Fix a cutoff \(\chi(|w|)\) which increases from zero
to one in a compact base annulus strictly after the clamp has
become stationary. In the product collar put
\begin{equation}\label{eq:ramp}
       \KK=R\eps\,g^*(\chi\,\dd\theta).
\end{equation}
Here this formula prescribes the connection over the base;
the pullback denotes its expression on a solution. Elsewhere in
the regular part interpolate extensions of these data in compact
sets. Use precisely the \(q\)-equation in a high region
above the ramp where the gauge inequality has a uniform margin.
Between the ramp and this region use fixed regular collars:
shrink the coefficient windows so that wherever the frame
change is made both projections are already clamped, \(\chi=1\),
and \(h\) stays in the logarithm chart.
The compact vertical changes can be extended from \(h=1\)
there by transport and interpolation, keeping the prescribed
data unchanged at \(h=1\). On the high region compact
perturbations are transported from the \(q\)-frame, not
evaluated at an angular argument shifted by \(h\).

Here are explicit choices on the ramp for the unary problem.
Write \(K(t,\cdot)\) for the prescribed end Hamiltonian in
addition to the natural connection, defined on the \(m\)-fold
pullback by \(q=z^m\); it need not descend to the original
bundle. If its collar value is \(m\eps R+B(t)\) with the same
\(B\) on all components, subtract \(B(t)\) on the entire fiber.
Write \(K\) for the normalized Hamiltonian, equal to \(m\eps R\)
on the collar.
On the radially stationary region use the connection of
\(\dd(\beta-\eps\chi H_\theta\,\dd\theta)\). Thus its lift
and almost complex structure are
\[
 \operatorname{Hor}^{\chi}a=\operatorname{Hor}a+
              \eps\chi\,\dd\theta(a) X_{H_\theta},\qquad
 J^\chi(\operatorname{Hor}^{\chi}a+V)=
                \operatorname{Hor}^{\chi}(\ii a)+J^{\verti}V .
\]
Shrink the coefficient neighborhoods so that on an open
annulus containing the ramp both \(g\) and \(q\) are stationary
in radius after clamping, with \(g/q\) in the logarithm chart
on every retained solution. Use these strict conditions also
as open chart conditions before imposing the equation.
On this annulus add the vertical Hamiltonian one-form
\[
  \chi(|\pi u|)\,
   \big(K(t,\cdot)-m\eps H_{mt}\big)
       \circ\PT^\eps_{\pi u\to q}\,\dd t .
\]
Here \(t=\arg z/(2\pi)\); the transport identifies points
using the \emph{full} slope of \(\beta_\eps\), not an assertion
of flatness for the ramp connection. This extra term is zero
on the collar. At \(g=q\), the connection and this term together
give \(\chi K\,\dd t\) in addition to the natural connection.
Above the ramp they give the prescribed equation in the
\(q\)-frame, where we can also place compact regularizing
terms. Thus the slope has been included exactly once.

Replacing the original Hamiltonian by its
normalization subtracts \(\chi(|g|)B(t)\,\dd t\) on the ramp.
This has zero vertical Hamiltonian field for every \(g\).
On \(g=q\), the action increases by \(\int_0^1B(t)\,\dd t\)
and the integral of the horizontal \(s\)-derivative in
\eqref{eq:energy} decreases by the same amount, since \(\chi\)
runs from zero to one. Thus one may also compute the energy
in the original normalization, using it in both terms.
On the exact unary projection \(\chi(|z|^m)\) increases on a fixed
annulus in \(z/\delta^{1/m}\), taking the cutoff at fixed
multiples of \(\delta\).

\subsection{The full linearization}
The scalar projection is not a submersion at the marked point.
The following calculation removes its zeros from an operator
coefficient, not from an arbitrary Sobolev section.

\begin{prop}\label{prop:index}
The fixed-domain cap problem with all the coefficients of
\eqref{eq:scalar} free is Fredholm of real index
\[
                      2n-\sum_{\alpha=1}^b |y_\alpha|
\]
at a solution with positive inputs \(y_\alpha\). Domain-dependent
Hamiltonian variations on any allowed interior regular patch
of the solution make the universal linearization onto.
\end{prop}
\begin{proof}
Use \(W^{1,p}\) maps, \(p>2\), and \(L^p\) equations.
Before any linearization the low and transition regions
have a single ambient equation
\[
       \mathcal F(u)=(\dd u-X_A)^{0,1}_{J}=0,\qquad
       \dd\pi\,\mathcal F(u)=\dbar(\pi u).
\]
Here \(J\) includes the indicated connection, and \(A\) is
the remaining vertical Hamiltonian one-form, zero on the
low band. The second equality is an identity of sections
before imposing the equation, not an additional equation
at critical preimages. The division used below is made only
in the linearization at an individual solution; we do not
assume a locally constant zero divisor of \(\dd\pi\).
On the seams impose equality of values in \(W^{1-1/p,p}\).
In common coordinates this is exactly the \(W^{1,p}\) matching
condition. It has a bounded right extension from either collar
by the trace theorem. The matching maps are smooth on these
Banach charts since \(W^{1,p}\) in two dimensions and the
indicated trace space in one dimension are algebras. In the
common coordinates the principal symbol is the ordinary
Cauchy--Riemann symbol. Weak solutions are smooth by elliptic
regularity. No equality of derivative traces is imposed.
On the true vertical ends take the fixed limiting orbits as
origins and the nondegenerate cylindrical norms.
The finitely many polynomial coefficients are smooth observables
on solutions; bounded linear observables giving them off
solutions in the scalar seam charts are obtained by Cauchy
integrals on fixed interior circles. Jet evaluation at the mark is likewise only required on
solutions, where it is smooth by the Cauchy formula in an
integrable chart.

The critical preimages are finite since they are among the
zeros of \(g\). At such a point \(a\) choose a local coordinate
\(\zeta=0\) and write
\[
     \dd f(\widehat\pi u(\zeta))=\zeta^{\sigma_a}A_a(\zeta),
                     \qquad A_a(0)\ne0 .
\]
This row is holomorphic there. Differentiating \(g=f(\widehat\pi u)\)
gives \(\sigma_a\le\ord_a(g)-1\). For
\(S=\sum_a\sigma_a[a]\) we have \(\deg S\le n-1\).
Let \(s_S\) be the canonical section with divisor \(S\).
The projection of the linearized unknown to the line
\(M=\OO(D-S)\) on the filled sphere is
\[
                          p_u=\dd\pi/s_S.
\]
In a high disk the scalar component is \(q\,\dot h\), in the
frame \(q\) for \(\OO(D)\); \(s_S\) has no zero there.
Near a critical preimage the projection is just \(A_a\) in
a holomorphic frame. It is a smooth surjective bundle map,
also on the corresponding equation bundles. On the regular
part differentiation of the projection equation at a solution
gives
\[
                  p_u D_u\xi=\dbar_M(p_u\xi).
\]
It extends across the finitely many points by the holomorphic
factorization, first for smooth fields and then by density.
Use a smooth complex splitting of \(p_u\), pure scalar
on the filled disks in the common frame. The operator is
triangular. Its diagonal entries are \(\dbar_M\) on the filled
sphere and a real Cauchy--Riemann type operator on
\(V=\ker p_u\) on the punctured sphere. The off-diagonal term
is of order zero and supported in a compact part, since the
high vertical equation is independent of \(h\). The marked
value forces both fields to be zero there.

The scalar operator with that value prescribed is onto:
\(H^1(M)=0\) and \(H^0(M)\) evaluates onto the fiber at
the mark, since \(\deg M=n-\deg S\ge1\).
The real index is \(2(n-\deg S)\). This argues by solving
the unrestricted equation and adjusting by holomorphic sections;
it does not identify a Sobolev zero-value condition with division
by a coordinate.

For the vertical operator the relative first Chern number is
\(\deg S\). Indeed, on a smooth frame of \(\ker A_a\) completed
by a vector \(b\) with \(A_a b=1\), the residue has order
\(-\sigma_a\). The dual determinant section has a zero of
order \(\sigma_a\). Away from these points it is nonzero;
the end frames are its continuations, using the physical
vertical bundle and the homotopy of the gauge to the identity.
The vertical point restriction subtracts \(2d\) from the
index. Formula~\eqref{eq:RR} gives
\[
  d(2-b)+2\deg S+\sum_\alpha\mu_{\CZ}(y_\alpha)-2d
                       =2\deg S-\sum_\alpha|y_\alpha|.
\]
This proves the total index formula.

After solving the scalar equation it suffices to treat the
vertical operator. An adjoint obstruction annihilating Hamiltonian
variations supported on a regular patch is zero there, since
Hamiltonian vectors can be prescribed arbitrarily at each point
and the perturbations may depend on the domain coordinate.
It solves the adjoint elliptic equation away from the single
marked value, including in the smooth saturated frames at all
other critical preimages. Unique continuation on the connected
punctured domain gives zero away from the mark. An
\(L^{p/(p-1)}\) function cannot be supported at a point.
This proves the assertion.
\end{proof}

\begin{rem}[Jumps of the zero orders]\label{rem:orientation}
The bundles \(V\) used at individual solutions need not form a
bundle as \(S\) jumps. For orientations use the \emph{full}
matched operator. In the common coordinates of \eqref{eq:seam}
the principal symbols agree. Near the end the operator is a
direct sum. Close only the vertical end, leaving the scalar
equation on its entire filled disk in the nonvanishing polar
frame. The closed problem has complex symbol and a complex
point constraint. Deforming it to its complex-linear part gives
the orientation of Section~\ref{sec:simultaneous-determinants}.
This construction varies continuously through jumps of \(S\).
Proposition~\ref{prop:bridge} compares it with the orientation
of the lifted cap.
\end{rem}

\section{Compactness and the unary map}\label{sec:compact}

A cap with only a positive end cannot carry a subclosed one-form
with the required radial period and no other boundary. We therefore
use a small-slope argument on a fixed closed ball. The same
argument works for deformations of the cap; it does not assume
uniform nondegeneracy as slopes approach zero.

\subsection{The retained solutions}
Define the equations beyond a fixed radial level in the product
collar and initially retain solutions in the closed level set
\(R\le R_*\), including the interior of the Milnor ball.
There is no boundary condition on maps meeting \(R=R_*\).
We must prove that none does. Fix a compact family of data with
the common collar, central equation and regular overlap of
Section~\ref{sec:moser}. Assume \(0<\delta_-\le\delta\le\delta_+\)
and uniformly smooth compact perturbations, allowing the collar
slope to tend to zero. All nonstationary changes of the data lie on fixed
compact charts, apart from a bounded number of translates of
fixed-size continuation charts with uniformly bounded integrated
curvature. All intervening stretches are exactly stationary
in the reference frames. Local convergence alone would not
control the total curvature on growing cylinders. On the fixed
charts take convergent data, or pass to convergent subsequences.
Regularizing perturbations may always be taken to tend to zero
in every fixed norm along such a sequence. Put \(z=\delta^{1/m}\zeta\)
to fix the compact pieces up to bounded changes of scale.
Use the unforced \(J_0\)-equation over \(|g|\le a\) for small
fixed \(a>0\). As \(c\to0\), \(g/z^m\to1\) uniformly off any
disk about the mark; all zeros cluster there, possibly with
multiplicity. We keep \(\delta\) bounded away from zero.

\begin{lem}[Ambient estimate]\label{lem:ambient}
All retained unary caps of this family have uniformly bounded
Dirichlet energy on compact core and transition charts and bounded
vertical energy on the positive end. Derivatives are bounded on
compact charts, and there is a common disk about the mark on
which the ambient coordinates are holomorphic.

For the breaking assertion fix nondegenerate stationary data
in the reference frames on each external end and on every
intervening stretch whose length can diverge. Retain the compact
continuation regions as distinguished pieces. After passage to
a subsequence the only additional levels are ordinary Floer
trajectories for the corresponding fixed data.
\end{lem}
\begin{proof}
Use the smooth primitive \(\lambda_0\) at the center.
On a fixed annulus in the \(\zeta\)-coordinate interpolate by a
domain cutoff from \(\lambda_0\) to the regular primitive.
For \(g=z^m\) choose this annulus so that \(|g|/\delta=|\zeta|^m\)
lies in a compact subinterval of the positive identity range of
\(\rho\), before all perturbations. Since \(\delta\ge\delta_->0\),
shrinking the coefficient ball keeps the entire annulus in that
range and away from zero projection, uniformly in the family.
By Section~\ref{sec:moser} both forms there tame \(J_0\) and
give the same unforced equation. The regular primitive need
never be estimated at the origin.

The differential of the resulting primitive evaluated on a
solution dominates \(c_0|\dd u|^2\) on the central piece. On the
interpolation annulus its vertical block is a convex combination
of the two forms. The prescribed projected derivative is bounded,
so that the other terms, including the derivative of the cutoff,
cost at most \(C(1+|\dd u|)\) in the lower bound. The vertical
derivatives are \(v,Jv\) up to bounded terms. Absorbing the linear
error gives a lower bound \(c_1|\dd u|^2-C_1\). On the remaining
finite regular charts the same estimate follows from
\eqref{eq:energy}, using the primitive including the Hamiltonian
terms. On the high end use Lemma~\ref{lem:gauge} and the additional
compact Hamiltonian data in the reference frame, so the end density
is exactly the vertical energy. Here and below a pullback primitive
in the reference frame is corrected by the exact differential
of Lemma~\ref{lem:gauge} if the two expressions are compared on
a seam. Equivalently use the physical one-form on both sides;
the additional compact perturbations are pulled back from the
reference equation. There is no action term on a seam.
Stokes leaves the prescribed end action, which is bounded on the
retained ball because the end velocities and primitives on these
regular fibers are bounded. A fixed continuation ramp contributes
a bounded curvature integral independently of its position, and
a stationary stretch contributes only vertical energy.

At a derivative blowup the usual point selection and rescaling
in a conformal chart give a nonconstant finite-area plane. In the
center it lies in the smooth ambient ball with a tame exact form.
In a regular chart the projected derivative stays bounded before
rescaling, so the limit lies in a single smooth exact fiber.
The same argument applies on translated stationary charts. On
overlaps the equations agree on an open neighborhood of the seam.
In each case the image is relatively compact, so the short-circle
Stokes argument of Section~\ref{sec:analyticinputs} excludes the
plane, using the smooth ambient primitive or the fiber primitive.
The target was extended beyond the cutoff, so this reasoning
requires no boundary regularity. Derivative bounds, elliptic
estimates and the fixed value at the mark now give the common
holomorphic disk.

For the last assertion pass to a subsequence so that each gap
between consecutive continuation charts stays bounded or tends
to infinity. Group charts at bounded relative distance and take
limits on each such group after translation, keeping the cap
anchored at the mark. On each remaining long stretch and on the
external end apply the fixed-operator cylinder argument of
Section~\ref{sec:analyticinputs}. The finite action list bounds
the number of nonconstant levels on each stretch, and the
estimate of Appendix~\ref{sec:glue} excludes residual energy
between them.
\end{proof}

\begin{lem}[Barrier]\label{lem:barrier}
For all sufficiently small positive per-turn slopes, retained
unary caps miss a fixed outer part of the product collar. The
same conclusion holds with a stationary stretch followed by
a nonincreasing drop of slope toward the incoming orbit.
\end{lem}
\begin{proof}
Take a fixed level strictly inside the product collar.
Any maximum at or beyond it can be taken on the bounded part
up to the stationary end: there are no asymptotic orbits in the
collar and \eqref{eq:radial} holds with nonnegative right side
on the stationary tail and on a continuation drop. This remains
true if the length of a stationary stretch tends to infinity.
If slopes tending to zero admitted such maxima, the bound on
the retained ball and Lemma~\ref{lem:ambient} give a convergent
subsequence on each finite patch. The limiting map reaches the
limiting maximum on a finite patch. On the collar it satisfies
\(\Delta\log R\ge0\), since the formerly positive-curvature ramp
in \eqref{eq:ramp} has disappeared. The strong maximum principle
makes the set attaining the maximum both open and closed on the
connected finite part extended over the stationary half-cylinder.
This contradicts the value at the mark. The argument uses no
convergence of asymptotic orbits at slope zero.

For perturbations choose three successive levels strictly
inside the product collar. First prove the barrier for the inner
level with the extra regularizer zero. Now \emph{fix} the small
positive slope and the nondegenerate stationary data on the end
and any intervening long stretch. Allow perturbations on
a compact annular patch, supported below the outer level. For
sufficiently small changes every retained solution stays below
the intermediate level. Otherwise compactness as the changes
tend to zero gives either an unperturbed cap reaching that
level, or a limiting continuation or stationary piece touching
it, excluded by \eqref{eq:radial}. Here the continuation data
before the extra perturbation have the same linear collar and
the indicated nonincreasing drop. Thus variations on the patch
are available at every solution value, while a still larger
collar is unchanged.
\end{proof}

\subsection{The evaluation chain}
Fix a small admissible slope and regular ends. A compact annular
patch of the positive end above the ramp, before the true stationary
part, is available for regularization by Lemma~\ref{lem:barrier}.
Choose the vertical test one-forms there in the \(q\)-frame
before transport, independently of \(h\). They act also when
\(h=1\). On a slightly enlarged open coefficient window
Proposition~\ref{prop:index} and the smooth parameter argument
of Section~\ref{sec:analyticinputs} give regular cap spaces.
For the resolution data, Section~\ref{sec:sphere} also gives
regularity of the lifted problem. Only then choose a small
positive regular value of \(\norm c^2\), common to the inputs
and their broken strata. For this use Sard's theorem on the
uncut smooth strata, \emph{not} regularity of the fiber \(c=0\).
Denote the resulting compactified
cap at input \(y\) by \(\CC_y\). It has dimension \(2m-|y|\).
By Appendix~\ref{sec:glue} it is an oriented topological manifold
with corners. Its faces are the coefficient wall and the
positive-end breaking faces
\[
                        \CC_x\times\FF_{xy}.
\]
Every cap component is parametrized and the evaluation
\(e_y=j^r_0\widehat\pi u\) forgets all trajectory levels.
At a broken configuration the Cauchy formula on the fixed
central disk gives its continuity.

Choose fundamental chains \(c_y\) and \(f_{xy}\) on these
spaces and trajectory spaces with product boundary values,
as in Appendix~\ref{sec:thom}. The second formula of
\eqref{eq:signs} below gives
\[
          \del c_y=\sum_x c_x\times f_{xy}
                \quad\text{modulo coefficient walls}.
\]
On such a product a positive-dimensional trajectory factor
becomes a degenerate cube under evaluation. This would not hold
for an arbitrary chain on the product, which is why the fundamental
chains are prescribed coherently. A rigid factor gives the
coefficient of \(x\) in the differential of \(y\). The coefficient
wall misses \(R_m^{[r]}\) by \eqref{eq:scalar}. It follows that
\begin{equation}\label{eq:chain}
 C_m^r:\CF^j(\phi^m,+)\longrightarrow A_m^j(r),\qquad
                  y\longmapsto (e_y)_\# c_y
\end{equation}
is a chain map. Shrinking a regular coefficient cutoff does
not change it on homology: choose fundamental chains first
on the smaller region and on the region between the regular
levels, with common chains on the shared face and opposite
boundary orientations. Their sum represents the larger region,
and the second summand is evaluated in the complement.
Appendix~\ref{sec:thom} also verifies independence of the chain
choices. Write \(C_m\) on cohomology using \eqref{eq:AD}.
Projection forgetting high coefficients identifies these maps
for every \(r\ge m\).

When actual chains in \(V_r\) are needed, choose an absolute
representative \(\widehat c_y\) of each fundamental chain \(c_y\)
before passing to the quotient by coefficient walls. Write
\[
             \widehat C_m^r(y)=(e_y)_\#\widehat c_y .
\]
This is a lift of \eqref{eq:chain} on generators, extended
linearly. It need not commute with the differential in absolute
chains. For a cocycle its boundary is supported in the relative
complement. The distinction matters in using \(\Psi_L\).

\subsection{Comparison over finite sets of orders}
We record why a calculation with special data for one order will
compute the same map used with ordinary data for a product.

\begin{prop}\label{prop:unfiltered}
Fix \(m\) and use the paths for caps of Section~\ref{sec:moser},
with common shell and central equation, convex interpolation of
the regular K\"ahler forms in the interior, and radii bounded
away from zero on each path. For sufficiently small positive
per-turn slopes the homology maps of \eqref{eq:chain} agree under
\eqref{eq:moser}, fixed-slope continuation and increasing
small-slope continuation. For any finite set of orders and such
comparisons one can use a common sufficiently small per-turn
slope. The assertion concerns the unfiltered maps.
\end{prop}
\begin{proof}
\emph{Varying the regular tube.}
Hold the incoming complex fixed along a path in the indicated
simplex. Prescribe the stationary Hamiltonian by
\[
   F_P^*H_{P,m}=H_{0,m}+mD_P(mt,\cdot)
\]
and transport the compatible structure. By \eqref{eq:moser}
the term \(mD_P(mt,\cdot)\,\dd t\) cancels in the pulled-back
Hamiltonian connection. One may again subtract the common
collar function on the entire fiber. In the initial coordinates
the stationary operator and the asymptotic orbits are fixed.
The transported cappings identify the corresponding orientation
lines. Use the gauge \(\Psi_P\) belonging to the current primitive.
In these fixed end coordinates the change of frame enters the
equations only through the match \(u=\Psi_P(F_P v,h)\) on a
compact collar. The parameter is constant on each domain.

Interpolate to the central equation on regular annuli, using
the common unforced overlap of Lemma~\ref{lem:ambient} and the
compact choices following Lemma~\ref{lem:gauge}. Near the mark
use the same ball, integrable structure and scalar projection
\(g=z^m+\sum c_a z^a\). The rescaling \(\zeta=z/\delta^{1/m}\)
identifies domains for estimates. The jet is always evaluated
in \(z\). A common small coefficient window keeps the annuli
regular, so Lemmas~\ref{lem:ambient} and~\ref{lem:barrier} apply
uniformly. Perturb the parameterized equation relative to its
endpoints by the tests of Proposition~\ref{prop:index}, then
choose a regular coefficient level on all strata, shrinking
the endpoint cutoffs as necessary. With the increasing parameter
first, the two endpoint faces give the final minus the initial
evaluation. The remaining faces are walls or the external
breaks of \eqref{eq:chain} with reversed boundary sign. The
fundamental chains of Appendix~\ref{sec:thom} therefore give a
chain homotopy. The same argument treats auxiliary compact
choices with the end fixed.

\medskip\noindent\emph{Varying the end.}
Insert a continuation cylinder on the positive end. For
per-turn slopes \(0<a\le b\) let the cap-side slope \(c\)
range from \(a\) to \(b\). On each member of this family use
the \emph{constant} \(c\) in the transport of
Lemma~\ref{lem:gauge} throughout the high region. In the fixed
\(q\)-frame insert a nonincreasing profile \(c(s)\) from
\(c\) to \(a\). With
\(\theta_q=\arg q/(2\pi)\), \(\theta_g=\arg g/(2\pi)\), the
physical collar one-form on this portion is
\[
   c\,\dd\theta_g+(c(s)-c)\,\dd\theta_q,\qquad
   \dd\beta_{\rm collar}=m c'(s)\,\dd s\wedge\dd t\le0 .
\]
Indeed the translation adds \(c\,\dd(\theta_g-\theta_q)\)
to \(c(s)\,\dd\theta_q\). Using the varying \(c(s)\) in the
translation itself would also produce a term
\(c'(s)(\theta_g-\theta_q)\,\dd s\).
The incoming data in the reference frame stay fixed,
independently of \(h\). Positive curvature is confined to the
original fixed ramp and tends to zero with the slopes. All
compact perturbations can be interpolated on fixed annuli.
At \(c=b\) fix the nondegenerate stationary data both at the
external end of slope \(a\) per turn and on the intermediate
cylinder of slope \(b\) per turn. Stretch the latter before the
drop. By Lemma~\ref{lem:ambient} the limit is the cap at \(b\)
composed with the continuation from \(a\) to \(b\), allowing
ordinary breaks. The same construction at equal slopes treats a
change of compact data. First use the regular cap and continuation
pieces \emph{without} coefficient walls. Compactness
on a smaller closed window and the inverse of
Appendix~\ref{sec:glue} with no active wall rows give regularity
for all sufficiently long stretches. Otherwise a nonregular
sequence would approach a broken configuration where that
augmented inverse exists. Keep this tail fixed, vary the
remaining compact family on a regular annulus, and only then
choose a small positive coefficient level by Sard's theorem
on the parameterized and limiting strata. There is no need
for this level to be regular on every fixed slice. The cutoff
comparison above allows us to shrink the endpoint levels to
this common one.

We verify the sign and the effect of the additional cuts.
Let \(\Gamma_{x;y}\) be the fundamental chain of the
continuation space, of dimension \(|x|-|y|\), with negative
end \(x\) at slope \(mb\) and positive end \(y\) at slope \(ma\).
Write \(c^a,c^b\) and \(f^a,f^b\) for the cap and trajectory
chains, respectively. Using the closed faces of
Appendix~\ref{sec:glue} and the chain choices of
Appendix~\ref{sec:thom}, we have
\[
 (-1)^{|x|}\del\Gamma_{x;y}
   =-\sum_z f^b_{xz}\times\Gamma_{z;y}
      +\sum_z\Gamma_{x;z}\times f^a_{zy}.
\]
Indeed at the negative end translation is outward with the
normalization \((-1)^{|x|+1}\) of Section~\ref{sec:floer}.
At the positive end one moves minus the translation past
a factor of dimension \(|x|-|z|\) and multiplies by
\((-1)^{|z|+1}\). Hence for \(E_y=\sum_x c_x^b\times\Gamma_{x;y}\)
the interior cuts cancel in pairs and
\(\del E_y=\sum_z E_z\times f^a_{zy}\) modulo coefficient walls.
With the parameter first, increasing from the initial cap to
the stretched end, the family chain \(B_y\) has boundary
\[
             \del B_y= E_y-c_y^a-\sum_z B_z\times f^a_{zy}
                  \quad\text{modulo coefficient walls}.
\]
Evaluation forgets the continuation piece at the stretched end.
Only rigid continuation factors survive on normalized chains.
Thus for the cochain continuation map \(\Phi_m^{a,b}\) and
the evaluation \(H\) of the parameterized chain we obtain
\[
  C_m^r(b)\Phi_m^{a,b}-C_m^r(a)=\del H+Hd.
\]
Writing the induced maps as in \eqref{eq:AD}, we get
\begin{equation}\label{eq:cap-continuation}
                      C_m(b)\Phi_m^{a,b}=C_m(a).
\end{equation}

\medskip\noindent\emph{The reference maps.}
First choose an ordinary tube. For each \(m\) use compact
data bounded in smooth norms with convergent limits on fixed
charts as the per-turn slope decreases to zero. With the extra
compact regularizers set to zero, the barrier applies simultaneously
to all comparisons \(0<a\le b\) in a sufficiently small interval
for this family. Otherwise a sequence with \(b\to0\) would give
the limiting maximum excluded by Lemma~\ref{lem:barrier}.
At each chosen pair of positive slopes fix the nondegenerate
stationary data before stretching. The second part of the proof
of that lemma then allows sufficiently small compact regularizers.

A new comparison may require smaller perturbations than those
used to define either endpoint map. At each endpoint separately,
keep its stationary data fixed and choose an arbitrarily small
regular perturbation in the same admissible ball. Join the old
and new perturbations by a segment in that ball. The annular tests
above, multiplied by a smooth function positive in the interior
of the parameter interval and flat at its ends, make the
parameterized problem regular by an arbitrarily small change
relative to the endpoints. Choose a common smaller regular
coefficient level afterwards. The fixed-end homotopy and the
cutoff comparison following \eqref{eq:chain} preserve the
endpoint map on cohomology. Thus we can extend the new endpoint
perturbations over the comparison within its smaller bound and
regularize relative to them.

Choose \(\eps_m\) in the small positive slope interval
supplied by Lemma~\ref{lem:barrier}.
Equation~\eqref{eq:cap-continuation} identifies the map at
every smaller positive slope with \(C_m(\eps_m)\).

For a finite comparison, first choose the additional geometries
and positive radii, then the paths in the simplex and the
compact interpolation data. Take a common positive slope below
the finitely many reference slopes, the individual and path
barrier thresholds and the Reeb bounds divided by the respective
orders. For the special data of Section~\ref{sec:end} include
also the bounds \(\pi\delta^2\) at the chosen radii. The
strict-transform Hamiltonians stay bounded in smooth norms
on the fixed compact truncation as the slope decreases at
fixed radius. Now choose regularizers as above and finally
regular cutoff levels. Each endpoint
can be compared to its own reference at this smaller slope,
so a new path need never admit an earlier reference slope.
The only minima taken are over finite lists.
\end{proof}

\section{Separating the centers by high jets}\label{sec:resolution}

We now fix an order \(m>0\). The object of this section is to
identify a finite filtration of \(A_m^*(r)\) whose quotients
can be tested by an ordinary Thom class. The full space \(R_m\)
is not supposed smooth. We include the recovery of the lifted
center because the map in \eqref{eq:chain} evaluates actual
holomorphic curves, whereas a contact jet need not have an
extension with the exact projection.

\subsection{A separating resolution}
Take an embedded resolution
\[
 p:Y\longrightarrow B,\qquad F=f\circ p,\qquad
 \operatorname{div}(F)=\sum_i N_i E_i,\qquad
 \operatorname{div}(\det\dd p)=\sum_i(\nu_i-1)E_i
\]
over a small representative of the germ, by smooth blowups over
zero starting with the blowup of zero. Here \(\dd p\) denotes the
derivative of the resolution map, not the Sobolev exponent.
The hypersurface is reduced, since a repeated factor would give
critical points away from zero for \(N\ge2\). Apply
\cite[Theorem~1.6 and the paragraph following it]{BM} on a
relatively compact representative. The first nonempty center
is the isolated singular point. Subsequent centers are in the
singular locus of the strict transform or, after it is smooth,
in its intersection with the exceptional set. Thus all lie
over zero. Separate disconnected centers into their connected
components, which can be blown up successively since they are
disjoint. We further arrange
\begin{equation}\label{eq:separation}
                E_i\cap E_j\ne\varnothing,\quad i\ne j
                    \quad\Longrightarrow\quad N_i+N_j>m .
\end{equation}
After achieving simple normal crossings, process pairs of sum
at most \(m\) in order of increasing sum. Blow up one connected
component of the closed intersection \(E_i\cap E_j\) at a time.
These are smooth compact centers over zero. Other components
of the divisor cut each center in positive codimension. The
blowup preserves simple normal crossings and separates this
pair over the center. Its new multiplicity is \(N_i+N_j\), so
any pair involving the new component has strictly larger sum.
There are finitely many centers at each sum. This proves
termination.

Choose an ideal \(\mathfrak a=(g_0,\ldots,g_b)\) with
\[
       \mathfrak a\OO_Y=\OO_Y(-\textstyle\sum_i b_i E_i),
\]
positive coefficients on the exceptional components, zero on
strict components, and with distinct ratios \(b_i/N_i\) on the
exceptional components. We require \(b_i\ge\nu_i-1\) and that
the generators, after removal of their common local factor,
give a closed immersion \(Y\hookrightarrow B\times\PP^b\)
over \(B\). We construct these generators inductively in the
analytic category.

After the first blowup the coordinate functions give the
required embedding, with common divisor the exceptional divisor.
Suppose \(g_0,\ldots,g_b\) give the embedding at a later stage
with common divisor \(D\). The next connected center \(Z\)
is a closed analytic subspace of
\(\{0\}\times\PP^b\). By \cite[Lemme~8]{Serre}, for every
sufficiently large \(a\) the ideal sheaf of \(Z\) in \(\PP^b\)
twisted by \(\OO(a)\) is generated by finitely many homogeneous
polynomials \(P_\lambda(U)\) of degree \(a\). Together with
\[
              x_j U^\alpha,\qquad 1\le j\le N,\quad |\alpha|=a,
\]
they generate the twisted ideal of the center on the current
space. Indeed its ideal in the product is the sum of the base
maximal ideal and the projective ideal, and one restricts to
the embedded space.

Substitute the \(g_j\) for the \(U_j\) and multiply each resulting
function by each of \(g_0,\ldots,g_b\). These functions on \(B\)
give, after division by their common factor, the Segre embedding
of the old coordinates and the graph of the center generators.
To see that the closed graph is the blowup, work in a local
trivialization. Write \(v\) for the column of generators and
\(z\) for normal coordinates to the center. There are holomorphic
matrices \(A,B_1\) with \(v=Az\) and \(z=B_1v\). Differentiating
along the center gives \(B_1A=1\) there. Thus
\([Z]\mapsto[AZ]\) is defined on the whole exceptional fiber of
the graph of \([z]\), with inverse \([V]\mapsto[B_1V]\) on its
image. This image is the closed graph of \([v]\) by properness
and density. Hence the new coordinates give a closed immersion
over \(B\). For the blowup
\(\pi\) with exceptional divisor \(E'\) their common divisor is
\[
                    D'=(a+1)\pi^*D+E'.
\]
All old ratios are multiplied by \(a+1\). If \(B'\) is the
coefficient of \(E'\) in \(\pi^*D\), coincidence of the new
ratio with the one for \(E_i\) would require
\[
           (a+1)(N_{E'} b_i/N_i-B')=1.
\]
This excludes at most one \(a\) for each old exceptional
component. At the end take all products of a common sufficiently
large degree in the generators. This is a Veronese embedding
and gives \(b_i\ge\nu_i-1\) while preserving distinct ratios.

Let \(I_m\) denote the exceptional components with \(N_i\mid m\).
Put
\[
    k_i=m/N_i,\quad v_i=k_i b_i,\quad
    e_i=k_i(\nu_i-1),\quad a_i=k_i(\nu_i-N_i)
                 \qquad (i\in I_m).
\]
Take \(r\ge m\) with \(r>2\max_{i\in I_m}(v_i+k_i)\) when
\(I_m\) is nonempty. Write \(E_i^\circ=E_i\sm\bigcup_{j\ne i}E_j\).
The angular cover is
\[
 T_i=\{(y,\ell):y\in E_i^\circ,\ \ell\in N_{E_i/Y,y},\
                         F_{N_i,y}(\ell)=1\},
\]
where \(F_{N_i,y}\) is the leading normal term of \(F\).
It is an unramified cover of degree \(N_i\), possibly disconnected.
On a chosen sheet one can write \(F=w^{N_i}\) near \(y\)
with \(\dd w(\ell)=1\).

\begin{prop}\label{prop:high}
The subsets
\[
   S_i=\{\gamma\in R_m^{[r]}:\ord_\gamma\mathfrak a=v_i\},
                        \qquad i\in I_m ,
\]
partition \(R_m^{[r]}\). They are smooth locally closed complex
submanifolds of \(V_r\), of complex codimension
\(c_i=k_i\nu_i-d\). The map \(S_i\to T_i\) recording the
lifted center and its leading normal vector is a succession of
locally trivial affine bundles. In particular it is a homology
equivalence.
\end{prop}
\begin{proof}
Extend a jet by its polynomial representative. It is a centered
analytic arc of contact order \(m\) which avoids the origin on a
small punctured disk. Its lift extends uniquely across zero:
at each blowup divide the center ideal along the disk by its
least power of \(z\). The lift meets an exceptional divisor and
cannot meet two components by \eqref{eq:separation}. Its normal
order is \(k_i\) and the leading coefficient belongs to \(T_i\).
The order of \(\mathfrak a\) is \(v_i\), read on the \(r\)-jet,
so the distinct ratios determine the component from the jet.
In particular if \(I_m\) is empty there are no such jets.

Write \(q_0=r-v_i\). In a chart with nonzero leading coefficient
of \(g_j(\gamma)\) the coordinates of the lift through order \(q_0\)
are recovered from
\[
 \gamma,\qquad
 \frac{z^{-v_i}g_l(\gamma)}{z^{-v_i}g_j(\gamma)}
                       \bmod z^{q_0+1}.
\]
Indeed these are the graph coordinates in the closed immersion.
A local holomorphic chart of \(Y\) extends in the graph ambient
space. The formulas are holomorphic functions of the jet on the
stratum and extend locally to the ambient coefficients by using
the slots starting in degree \(v_i\). In particular they recover
the angular point, since \(q_0\ge k_i\).

In a sheet chart the lifted \(q_0\)-jets are described by
\[
    y(z)=y+\sum_{j=1}^{q_0}y'_j z^j,\qquad
    w(z)=z^{k_i}+\sum_{j=k_i+1}^{q_0}w'_j z^j .
\]
They form an iterated affine bundle over \(T_i\) of total
dimension \(d+Nq_0-k_i\), since coordinate changes are affine
in each newest coefficient. Over each such jet the last \(Nv_i\)
coefficients through order \(r\) map affinely to the downstairs
jet: \(2(q_0+1)>r\) kills the quadratic terms. The linear map
is \(\dd p\) on
\(z^{q_0+1}\OO^N/z^{r+1}\OO^N\) with \(\OO=\C\{z\}\).
Its Smith exponents are nonnegative with sum \(e_i\)
by the Jacobian divisor. Each is at most \(e_i\le v_i\);
multiplication by \(z^a\) on this interval of coefficients has
kernel dimension \(a\) for \(0\le a\le v_i\).
Thus the kernel has constant dimension \(e_i\).

The affine image is locally a translate of a vector subbundle
of rank \(Nv_i-e_i\). Every allowed lifted jet has a holomorphic
extension in local coordinates, so these images give the entire
stratum. Their projections to \(V_r\) are embedded: the inverse
on the lower coefficients was just recovered holomorphically,
and the remaining image coordinates are the higher downstairs
coefficients themselves. This also supplies a local left inverse
to the differential. The dimension is
\(d+Nq_0-k_i+Nv_i-e_i=Nr+d-k_i\nu_i\), as claimed.
\end{proof}

The recovery applies to limits of actual maps as well. If exact
arc germs converge on compact subdisks and keep the same ideal
order in the limit, then \(z^{-v_i}g_j(\gamma)\) converge by
Cauchy's formula. A limiting leading coefficient is nonzero in
one chart. Dividing there proves convergence of the lifts,
including derivatives on a smaller disk.

\subsection{The normal space}
For a holomorphic cap germ with exact projection and center in
\(S_i\), write \(\widetilde u\) for the lift and choose
\(w\circ\widetilde u=z^{k_i}\). Use a splitting by the coordinate
\(w\), and let
\[
  L_i=\dd p\big(\ker\dd w\oplus z^{k_i+1}\OO\,\del_w\big)
                          \ \subset\ z\OO^N
\]
along this curve. The inclusion follows because \(p(E_i)=0\).
Differentiating the lifted jet description and using the
codimension in Proposition~\ref{prop:high} gives
\begin{equation}\label{eq:normal}
             N_{S_i/V_r,\,j^r\widehat\pi u}
                       = z\OO^N/L_i .
\end{equation}
In detail, the colength of \(L_i\) in \(\OO^N\) is
\(e_i+k_i+1\), by the determinant, so its colength in
\(z\OO^N\) is \(e_i+k_i+1-N=c_i\).
The adjugate identity gives
\(z^{e_i+k_i+1}\OO^N\subset L_i\).
Thus the chosen jet retains this whole quotient, and the
tangent image has the correct dimension.

We need representatives of this quotient on an actual disk
which have polynomial scalar variation. Write \(\gamma\) for the
ambient germ of the cap, \(A=\dd f_{\gamma}\), and
\(\mathcal N_i=z\OO^N/L_i\). Thus
\[
           A\gamma'=m z^{m-1},\qquad A(L_i)=z^{m+1}\OO .
\]
The second equality follows from
\(\dd F=N_i w^{N_i-1}\dd w\). By the adjugate bound we may
represent any class by a polynomial \(\eta\) through degree
\(e_i+k_i\). Set
\begin{equation}\label{eq:sourcecorrection}
     q_{\le m}=j^m(A\eta),\qquad
     \xi=\eta-\gamma'\,\frac{A\eta-q_{\le m}}{m z^{m-1}} .
\end{equation}
This is holomorphic on the entire disk of the given germ and
\(A\xi=q_{\le m}\). The correction lies in \(z^2\OO\gamma'\),
hence in \(L_i\): the lift of \(z^2\gamma'\) is
\(z^2\widetilde u'\), with \(w\)-component \(k_i z^{k_i+1}\).
In other words, the correction is an infinitesimal source
change tangent to the identity. It preserves the stratum
and the leading angular vector, not the individual jet.
We have changed a variation at the mark, not reparametrized
a Floer surface.

There is a useful pointwise dimension check. If
\(A=z^\sigma a\), where \(a\) has a unit entry, then
\(A(z\OO^N)=z^{\sigma+1}\OO\) and
\(\ker A\cap L_i=\dd p(\ker\dd w)\). Thus
\begin{equation}\label{eq:normal-scalar}
  0\longrightarrow
     \frac{z\ker a}{\dd p(\ker\dd w)}
   \longrightarrow\mathcal N_i
   \xrightarrow{\ A\ }
      \frac{z^{\sigma+1}\OO}{z^{m+1}\OO}
   \longrightarrow 0 .
\end{equation}
The three complex dimensions are \(c_i-m+\sigma,\ c_i,\ m-\sigma\).
The middle dimension is fixed by the label; the two others
can vary.

\begin{ex}[The normal directions for the cusp]\label{ex:cusp}
For \(f=x^2+y^3\) and \(m=6\), the restricted jet
\((z^3+A z^6,0)\), \(A\ne0\), has no extension satisfying
\(f=z^6\) exactly and preserving its six coefficients: the
coefficient \(2A z^9\) cannot be removed. At the exact germ
\((z^3,0)\) the first blowup chart is \(p(a,b)=(a,ab)\)
with \(w=a(1+ab^3)^{1/2}\). It is unaffected by subsequent
separating blowups away from this open point. Formula~\eqref{eq:normal}
has denominator \(z^4\OO\oplus z^3\OO\).
The allowed scalar variations \(2z^3\xi_x=q_{\le6}\) recover
all three normal \(x\)-coefficients and allow both normal
\(y\)-coefficients. The obstruction in degree six above is
tangent, not normal. Surjectivity of evaluation onto all contact
jets is neither true nor needed.
\end{ex}

\begin{ex}[A jump at order three]\label{ex:rankjump}
Let \(f=xy+z^3\), \(m=3\), and use \(s\) for the arc variable.
After blowing up zero write \((x,y,z)=(ra,rb,r)\), so
\(F=r^2(ab+r)\). Blow up the line \(r=a=0\) in the exceptional
plane. In the chart \(a=rc\),
\[
             p=(r^2c,rb,r),\qquad F=r^3(1+bc).
\]
In the other chart \(r=at\), \(F=a^3t^2(b+t)\).
The remaining intersection of the old exceptional divisor and
the strict transform is the other line, locally \(t=b=0\);
blowing it up gives \(3\)-separation and does not change the
first chart. The divisor \(r=0\) there has
\(N_i=3,\ \nu_i=4,\ c_i=2\). For constant \(b,c\) and
\(r=\lambda s\), \(\lambda^3(1+bc)=1\), one has \(\sigma=1\)
if \(b\ne0\) and \(\sigma=2\) if \(b=0\).

Indeed write \(X_j,Y_j,Z_j\) for the arc coefficients.
Where \(Z_1\ne0\) this stratum is given by the two normal
coordinates \(X_1,\ X_2Y_1+Z_1^3-1\) vanishing. In these
coordinates the derivative of the coefficients of \(s^2,s^3\)
in \(f\) is
\[
                         \begin{pmatrix}Y_1&0\\Y_2&1\end{pmatrix}.
\]
It loses rank although the normal space has constant dimension.
This is a statement about germs, not a claim that one choice of
Floer data realizes them all. For an isolated critical point
order one is empty, and at order two one must have
\(1\le\sigma\le m-1=1\).
\end{ex}

\subsection{The filtration on relative chains}
For a possible weight \(v\) remove the closed set
\(\{\gamma\in R_m^{[r]}:\ord_\gamma\mathfrak a>v\}\)
from \(V_r\) and call the open remainder \(U_v\).
The subcomplexes
\[
              C_*(U_v,V_r\sm R_m^{[r]})
\]
form a finite increasing filtration, starting with zero
below the first weight. Because the weights are distinct,
the quotient at \(v=v_i\) is
\(C_*(U_v,U_v\sm S_i)\). This is literal for the finite
cubical chains: the preceding open set is \(U_v\sm S_i\).
By the complex Thom isomorphism and Proposition~\ref{prop:high}
the homology of that quotient in the chain degree of
\eqref{eq:chain} is
\begin{equation}\label{eq:page}
 H_{2m-j-2c_i}(S_i)
       \simeq H_{2d-j-2a_i}(T_i)
       \simeq H_c^{j+2a_i}(T_i).
\end{equation}
We must identify the actual map to this group.

\section{An end model on the actual Milnor fibers}\label{sec:end}

We choose a regular primitive for which the Floer generators can
be read off from the same angular covers as in \eqref{eq:page}.
The map \(f\) itself will not be changed. In particular the
projection used to evaluate a cap is not replaced by a smooth
model of the divisor.

\subsection{The form on the resolution}
For a function \(u\) write \(\dd^c u=-\dd u\circ J\). Away from the exceptional set,
add to the pullback of the standard primitive the one-form
\[
     \frac{\kappa}{2\pi}\dd^c
       \left(\tfrac12\chi_0\log\Big(\sum_j|g_j\circ p|^2\Big)\right),
\]
where \(\chi_0=1\) near the exceptional set and is supported
on the inner side of, and disjoint from, the shell modified in
Lemma~\ref{lem:collar}.
After dividing the generators by their common local factor the
curvature extends smoothly, and the added form on the kernel of
\(\dd p\) is a positive multiple of the pullback of Fubini--Study
by the projective coordinates. It is positive there by the
closed immersion. For small \(\kappa>0\) this gives a K\"ahler
form on the interior; shrink \(\kappa\) for the compact cutoff
region. Include the common link and base changes of
Lemma~\ref{lem:collar}. Denote the resulting form on the
resolution by \(\Omega\), with primitive \(\lambda\) on
\(Y\sm\operatorname{Exc}(p)\simeq B\sm\{0\}\).
In the product shell this is the common adjusted primitive
of Lemma~\ref{lem:collar}. On a small positively oriented
meridian of \(E_i^\circ\), the integral of \(\lambda\) tends to
\(\kappa b_i\). Subsequent smooth potential changes leave
this number unchanged.

The appropriate local subtraction does not require any
choice of a branch. On \(U^{(i)}=Y\sm\bigcup_{j\ne i}E_j\)
the form
\begin{equation}\label{eq:local-meridian}
        \lambda^{(i)}=\lambda-
             \frac{\kappa b_i}{2\pi N_i}\,\dd\arg F
             \qquad (F\ne0)
\end{equation}
extends smoothly across \(E_i^\circ\). Indeed, near an
exceptional point write \(F=u x_i^{N_i}\) with \(u\) a unit,
and \(g_j\circ p=x_i^{b_i}\widehat g_j\). Then
\[
  \frac12\log\sum_j|g_j\circ p|^2-\frac{b_i}{N_i}\log|F|
    =\frac12\log\sum_j|\widehat g_j|^2-\frac{b_i}{N_i}\log|u|
\]
is smooth, and \(\dd^c\log|F|=\dd\arg F\). For a strict
component \(b_i=0\). On overlaps the two primitives differ
by a closed multiple of \(\dd\arg F\), pulled back from the
punctured base and zero on vertical vectors. We do not use
a primitive extending over all exceptional crossings.

\begin{lem}\label{lem:metric}
At every intersection of components of the total transform,
the pairwise Hermitian products of their unit complex conormals
can be made as small as prescribed by a smooth interior
potential change, with the same periods.
\end{lem}
\begin{proof}
Give the divisor line bundles smooth Hermitian metrics, and
write \(\sigma_j\) for their canonical sections. Choose
\(0\le\chi_1\le1\) equal to one near the exceptional set
and supported in the complex interior, disjoint from the
entire shell modified in Lemma~\ref{lem:collar}. All multiple
intersections lie where \(\chi_1=1\). Add the form
\[
        M_0 b^2\,\dd\dd^c\!
        \left(\chi_1\sum_j\log(b^2+\|\sigma_j\|^2)\right)
\]
with \(M_0\) large and then \(b>0\) small. We give estimates
uniform even when additional components approach a crossing.

Cover the compact crossings by finitely many relatively compact
normal crossing charts in \(\{\chi_1=1\}\). For a component
present in a chart take a frame \(e_j\) with
\[
   \sigma_j=z_j e_j,\quad \nabla'\sigma_j=e_j(\dd z_j+z_j A_j),
   \quad \|\sigma_j\|^2=u_j|z_j|^2,\qquad 0<c\le u_j\le C .
\]
In the Hermitian matrix of the form, up to a common positive
normalization, the complex Hessian of
\(\log(b^2+\|\sigma_j\|^2)\) contributes
\[
       \frac{b^2 u_j}{(b^2+u_j|z_j|^2)^2}
       (\dd z_j+z_j A_j)\ot\ov{(\dd z_j+z_j A_j)}
\]
plus a bounded curvature term, by differentiation. Components
absent from the chart have bounded contributions after taking
the charts smaller. Thus the new Hermitian matrix is
\[
   H=H_0+M_0\operatorname{diag}(u_j q_j)+R,\qquad
   q_j=\frac{b^4}{(b^2+u_j|z_j|^2)^2},
   \qquad \norm R\le C M_0(b+b^2|\log b|),
\]
with zero diagonal additions in the remaining coordinates.
Indeed \(q_j|z_j|\le Cb\), \(q_j|z_j|^2\le Cb^2\).
Outside these charts the principal terms are still nonnegative
and the curvature and cutoff errors satisfy the same bound:
the logarithms and their first derivatives are respectively
\(O(1+|\log b|)\) and \(O(1/b)\). For fixed \(M_0\) choose
\(b\) so small that \(H'=H_0+R\) has upper and positive lower
bounds independent of \(M_0\).

For a pair \(I=\{i,j\}\) the Schur complement in the remaining
coordinates takes the form
\[
          S=M_0\operatorname{diag}_{I}(u_a q_a)+K,\qquad
                       0<K\le H'_{II}.
\]
In fact \(K\) is the corresponding Schur complement of \(H'\)
with the nonnegative additions in the other coordinates only.
Since \((H^{-1})_{II}=S^{-1}\), the absolute Hermitian product
of the normalized conormals is
\[
     \frac{|(S^{-1})_{ij}|}
          {\sqrt{(S^{-1})_{ii}(S^{-1})_{jj}}}
        =\frac{|K_{ij}|}{\sqrt{S_{ii}S_{jj}}}\le\frac{C}{M_0}
\]
whenever \(|z_i|,|z_j|\le b\), in particular at their
intersection. The bound is independent of the other diagonal
additions. Taking \(M_0\) large and then \(b\) small proves the
assertion; the added primitive is smooth.
\end{proof}

\subsection{No orbits near a crossing}
First consider genuine horizontal transport over
\(\delta e^{2\pi\ii mt}\) in the above form.

\begin{lem}\label{lem:crossing}
With the tolerance in Lemma~\ref{lem:metric} sufficiently small
depending on \(m\) and the multiplicities, no sequence of
closed horizontal orbits as \(\delta\to0\) can approach a
multiple intersection.
\end{lem}
\begin{proof}
Near a suspected limit write \(F=C\prod_{j=1}^l z_j^{N_j}\),
\(l\ge2\), absorbing a unit into a coordinate. Rescale the
incident coordinates to normalize their conormal lengths at
the limit. Write \(G\) for the Hermitian matrix and
\(A=\dd\log F\). The horizontal lift has equation
\[
             \dot y=2\pi\ii m\,G^{-1}\ov A/|A|^2.
\]
Small pairwise conormal products and a sufficiently small
chart give the estimate
\[
     |\dot z_j|\le C_m\min_a|z_a|,\qquad C_m=4\pi m.
\]
Indeed the conormal Gram matrix is close to the identity
and \(|A|^2\) is bounded below by a fixed fraction of
\(\sum N_j^2/|z_j|^2\). For \(R_0=\min_a|z_a(0)|\),
the minimum radius stays between \(e^{-C_m}R_0\) and
\(e^{C_m}R_0\) on a turn. The normal displacements are
bounded by \(C_m e^{C_m}R_0\), and the remaining displacements
are \(O(R_0)\) in the fixed chart. These estimates keep the
whole orbit in the chart along the sequence.

Closure gives \(\int G(y(0))\dot y\,\dd t=0\).
Replacing \(G(y(0))\) by \(G(y(t))\) costs \(O(R_0^2)\).
Each incident row therefore yields
\[
                \int_0^1\frac{\dd t}{\ov z_j(t)|A|^2}
                                      =O(R_0^2).
\]
If \(|z_j(0)|>2C_m e^{C_m}R_0\), its phase stays in a
fixed sector of width less than \(\pi\). The absolute value
of this integral is at least \(cR_0^2/|z_j(0)|\), a contradiction
since \(z_j(0)\to0\). All incident radii thus have bounded
ratios throughout, for example by \(3C_m e^{2C_m}\).
The constant in the \(O(R_0^2)\) error need not be uniform in
the metric; it does not enter this ratio bound.

Choose at the outset the conormal tolerance times twice this
ratio bound times \(\sum N_j\) smaller than \(1/2\).
The diagonal contribution to
\(\Re((G^{-1}\ov A)_j/z_j)\) dominates all off-diagonal
terms. Hence every \(\arg z_j\) increases strictly.
Each closed normal coordinate has positive integer winding.
Their multiplicity-weighted sum is \(m\), contradicting
\eqref{eq:separation}.
\end{proof}

\subsection{The angular Hamiltonian}
Near a single \(E_i^\circ\) normalize the fiber product
\(F=w^{N_i}\). If \(F=u x^{N_i}\) with \(u\) a unit, the
branches \(w=\alpha x,\ \alpha^{N_i}=u\) are locally biholomorphic
to the resolution. The central fiber is the angular cover
\(T_i\); over fixed nonzero \(w\) the projection to the
corresponding physical fiber is one-to-one. Over a relatively
compact open subset of \(T_i\) use radial symplectic transport in
the \(w\)-disk.

\begin{lem}\label{lem:angular}
In this radial trivialization, with \(w=re^{\ii\vartheta}\),
\begin{equation}\label{eq:radialprimitive}
 \begin{split}
 \lambda&=\lambda_i+\dd G+
           \frac{\kappa b_i}{2\pi}\dd\vartheta
                                  +Q_i(y,r,\vartheta)\dd\vartheta,\\
 \Omega&=\omega_i+\dd(Q_i\dd\vartheta),\qquad
 \omega_i=\dd\lambda_i,\qquad
 Q_i=\tfrac12 r^2 h_i(y)+O(r^3).
 \end{split}
\end{equation}
Here \(h_i=\Omega((\del_{\Re w})^{\hor},(\del_{\Im w})^{\hor})\)
at \(w=0\); the remainder and all fixed derivatives in
\((y,\vartheta)\) are bounded as stated on compact subsets.
On each exceptional angular cover \(h_i\) is proper, has no
critical points near the deleted components, and may be made
Morse by an interior potential change.
\end{lem}
\begin{proof}
The local primitive \(\lambda^{(i)}\) of
\eqref{eq:local-meridian} pulls back on the normalization
to \(\lambda-\kappa b_i\,\dd\vartheta/(2\pi)\), since
\(\dd\arg F=N_i\,\dd\vartheta\). Its restriction to
\(w=0\) is the primitive \(\lambda_i\).
Integrate its radial part to obtain \(G\) with
value zero at \(r=0\) and subtract \(\dd G\). The radial field
is horizontal; as in Lemma~\ref{lem:collar} the vertical part
is \(\lambda_i\) and the angular coefficient is the integral
from zero to \(r\) of the transported horizontal area density
times radius. This proves \eqref{eq:radialprimitive}.
In particular \(Q_i\dd\vartheta\) is smooth through the center.

At a deleted face the normal derivative of
\(w=F^{1/N_i}\) along \(E_i\) has absolute value a smooth
positive factor times \(\prod_{j\ne i}|z_j|^{N_j/N_i}\).
Its reciprocal squared norm is \(h_i\), up to the fixed
Hermitian convention. Thus \(h_i\) is a smooth positive factor
times \(\prod_{j\ne i}|z_j|^{-2N_j/N_i}\). Exceptional
components are compact, and differentiation in the outward
radial direction of any sufficiently small such coordinate
excludes critical points there. On the compact interior add
small potentials
\[
             |w|^2\psi(y)=|u|^{2/N_i}|x|^2\psi(y)
\]
with cutoffs, using \(F=u x^{N_i}\). At the stratum they
change only the normal-normal entry of the Hermitian matrix.
Thus they vary its horizontal Schur complement \(h_i\) freely
downstairs and leave the induced metric unchanged. The formula
does not depend on a choice of root. Choose a Morse perturbation
on the base stratum and pull back to the unramified cover.
Its support avoids the multiple intersections.
\end{proof}

The horizontal lift of \(\del_\vartheta\) has vertical part
\(X_{-Q_i}\) by \eqref{eq:radialprimitive}. If \(N_i\nmid m\)
the limiting return changes the angular sheet, so there is no
fixed point tending to a compact part of this stratum.
Otherwise put
\[
       s_i=\delta^{1/N_i},\qquad \eta_i=\pi k_i s_i^2.
\]
In the moving frame \(w=s_i e^{2\pi\ii k_i t}\) the natural
Hamiltonian, with its additive constant now fixed, is
\begin{equation}\label{eq:natural}
 H_{i,t}^{\rm nat}=-2\pi k_i Q_i(y,s_i,2\pi k_i t)
                   =-\eta_i h_i(y)+O(s_i^3).
\end{equation}
The formula holds in every fixed smooth norm on compact parts.
Its return map is \(\id+\eta_i X_{-h_i}+O(s_i^3)\)
in local coordinates.

\subsection{The strict transform}
The remaining open pieces of the zero fiber are the strict
transform minus the exceptional set. Their multiplicity is one;
they must not contribute extra orbits. Use the same radial
calculation there on compact regions. We describe explicitly
the required end change.

Near the exceptional set on the strict transform,
\(\rho_*=|p|^2\) has the monomial expression used in
Section~\ref{sec:tube} for transversality. Here \(h_*\) is
a smooth positive unit times \(\prod |z_j|^{-2N_j}\).
In a sufficiently small incident coordinate the outward
logarithmic derivatives of \(\rho_*\) and \(h_*\) have
opposite signs. Thus \(\rho_*\) and \(-h_*\) both increase
along its outward radial field.
Patch such fields by a partition of unity. Continue outward
using transversality to the Euclidean spheres on the smooth
punctured zero fiber and take the outward Liouville field
near the boundary. The latter also increases the radial
function on a sufficiently small shell, so the fields can be
interpolated through increasing ones. Choose a smooth function
\(G_*\) increasing along the field and equal to \(R\) on the
outer collar. More explicitly, on a subcollar where the field
increases both \(\rho_*\) and \(R\), take
\[
              G_*=(1-\psi(R))c\rho_*+\psi(R)R
\]
with \(\psi\) nondecreasing from zero to one and \(c>0\)
small enough that \(R>c\rho_*\) throughout this subcollar.
Extend by \(c\rho_*\) inward and \(R\) outward.
Every term in its directional derivative is nonnegative and
the weighted sum of the two original derivatives is positive.

On the strict piece replace \(-h_*\) by
\[
       (1-\chi_*(\rho_*))(-h_*)+
                    \chi_*(\rho_*)(C_*+\epsilon' G_*),
\]
where \(0<\epsilon'\le1\) and \(C_*=-C\) for the base
primitive of Section~\ref{sec:moser}. Since \(h_*\) tends to
infinity toward the exceptional set, we can take \(\chi_*\)
increasing from zero to one in a fixed band of the Euler-field
region where \(h_*>C+1\). There \(G_*>0\) and the second
function dominates the first uniformly in \(\epsilon'\).
The derivative of the replacement along the field is strictly
positive, including the cutoff term.

Take the \emph{total} moving-frame Hamiltonian to be
\(\pi m\delta^2\) times this replacement on the compact outer
strict region. Interpolate to \(H_{*,t}^{\rm nat}\) farther in
where the derivative of \(-h_*\) along the field stays bounded
away from zero. By \eqref{eq:natural} this interpolation has
error \(O(\delta^3)\) in \(C^1\) relative to the common leading
term there. Write \(K_*\) for the total Hamiltonian minus
\(H_{*,t}^{\rm nat}\), extended by zero near the crossings.
On the fixed compact truncation, including the retained collar,
\(K_*=O(\delta^2)\) in each fixed smooth norm.

The distinction between the total Hamiltonian and \(K_*\)
fixes the collar normalization. In the split radial
trivialization \(Q_*=C\delta^2/2\) exactly on the collar.
Thus
\[
  H_{*,t}^{\rm nat}=-\pi m\delta^2 C,\qquad
  K_*=\pi m\delta^2(C_*+\epsilon' R+C)=m\eps R,
  \qquad \eps=\pi\delta^2\epsilon'.
\]
This construction works for every \(0<\eps\le\pi\delta^2\)
below the per-turn Reeb bound. It realizes \eqref{eq:ramp} without an
additional base term on any component.

There is no fixed point on the interpolation band by the
leading return formula. On the remaining autonomous region
there is no critical point and no nonconstant period-one
orbit of a sufficiently small vector field in \(C^1\).
For the latter assertion the speed bound puts a periodic curve
in one chart. Its derivative \(W\) has mean zero and satisfies
\(\norm{W'}_2\le\|\dd X\|_\infty\norm W_2\), so the periodic
Poincar\'e inequality forces \(W=0\). Use slightly wider
overlapping bands so an orbit entering the interpolation is
covered by the estimate there; its displacement is \(O(\delta^2)\).
The exact replacement near the boundary is necessary because
\(\epsilon'\) can be much smaller than the error in the
asymptotic expansion.

\subsection{Autonomous angular cores}
For each \(i\in I_m\) choose regular values
\[
        \max_{\Crit h_i}h_i+1
           <H_{i,1}<H_{i,2}<H_{i,3}<H_{i,4}.
\]
Use the radial coordinates on a neighborhood of the compact
sublevel through \(H_{i,4}\). The different such regions,
including their buffers, are disjoint for small \(\delta\),
since their central compact sets lie on different open strata.
Choose \(\rho_i=1\) through \(H_{i,3}\), zero before
\(H_{i,4}\), with \(0\le\rho_i\le1\). For \(C_i\) larger than
the error constant in \eqref{eq:natural}, add the vertical
change
\begin{equation}\label{eq:negative}
    K_i=\rho_i(-\eta_i h_i-C_i s_i^3-H_{i,t}^{\rm nat})\le0 .
\end{equation}
Extend by zero outside its chart. This is a time-periodic
Hamiltonian on the actual \(m\)-fold pullback; the moving
angular frame is periodic since \(k_i\) is an integer.

\begin{prop}\label{prop:orbits}
For sufficiently small \(\delta\), after the indicated changes the
only orbits are the critical points of the \(h_i\) on the angular
covers. They are nondegenerate. In the angular frame they are
constant with Hamiltonian \(-\eta_i h_i-C_i s_i^3\). For an
orbit \(x\) on \(T_i\),
\begin{equation}\label{eq:degreeaction}
   |x|=\ind_x(-h_i)-2a_i,\qquad
   \AAc(x)=\kappa v_i+\eta_i h_i(x)+C_i s_i^3 .
\end{equation}
The action uses the primitive normalization of
\eqref{eq:radialprimitive}; a separately added common base
one-form only translates all actions of the same order.
\end{prop}
\begin{proof}
On the cutoff band of \(\rho_i\) the return displacement
divided by \(\eta_i\) converges to the nonzero \(X_{-h_i}\).
This also applies to an orbit crossing the edge of that band
by the buffer and the \(O(\eta_i)\) displacement. On the
autonomous region the preceding periodic inequality applies;
the Morse Hessian is invertible and the norm of the linearized
field is below \(2\pi\), giving nondegeneracy. A remaining
sequence of fixed points would have a limiting point on the
zero divisor by properness. Near a crossing there is no
correction and Lemma~\ref{lem:crossing} applies. Over a
single component the radial expansions and sheet calculation
apply on a fixed compact chart of the limit. The strict region
has just been treated. This exhausts the possibilities.

The vertical residue on a smooth frame in the angular
normalization is a unit times \(w^{\nu_i-N_i}\), by dividing
the pulled-back volume form by \(\dd F\).
The unit has zero winding on the small normal circle. As \(w\)
makes \(k_i\) turns, the power of \(w\) therefore adds
\(2k_i(\nu_i-N_i)\) to the
Conley--Zehnder index relative to the moving Morse frame.
Radial transport is homotopic to its value at the central
point, so causes no additional winding. This gives the
degree in \eqref{eq:degreeaction}. On the constant orbit
the meridian term integrates to \(\kappa k_i b_i\), and
\(-H_{i,t}^{\rm nat}-K_i=\eta_i h_i+C_i s_i^3\).
The strict correction vanishes there. Thus the action has
the stated value in the same normalization as the ramp.
\end{proof}

\section{The filtration and confinement at equal weight}\label{sec:energy}

We show that the evaluation map is filtered for the data of
Section~\ref{sec:end}. The key estimate at equal weight must be
valid even if a section initially visits a different angular
region, where the scale \(\delta^{1/N_j}\) can be much larger.

\subsection{The weighted energy identity}
Use the completed cap of Section~\ref{sec:fredholm}. At the exact
projection \(g=z^m\), place the ramp of \eqref{eq:ramp} after
the physical projection has become stationary in radius.
For this calculation there is no extra vertical forcing before
or during the clamp, or anywhere before the ramp. Use the
actual \(\Omega\)-horizontal splitting there. Before the clamp
the resulting total equation is that of \(J_0\), in particular
the standard holomorphic equation in the unmodified interior;
this is also the equation obtained using the smooth primitive
on the central disk in Lemma~\ref{lem:ambient}. In
cylindrical coordinates write the total vertical change from the
natural connection there as \(K\,\dd t\), with
\[
  K(s,t,y)=\chi(s)\left(K_*+\sum_{i\in I_m} K_i\right)(t,y)
                   +K_{\rm reg}(s,t,y),\qquad \chi'\ge0 .
\]
Here \(\chi\) is the same cutoff expressed in the cylinder
coordinate. The collar value of \(K_*+\sum_i K_i\) is exactly
\(m\eps R\), so this formula includes the slope once by the
calculation following \eqref{eq:ramp}. For the regularizing
term use the \(\dd t\)-variations of
Section~\ref{sec:analyticinputs}, with compact support on a fixed annular
patch above the ramp, before the true stationary end. Take it
arbitrarily small after fixing \(\delta\), so its integrated
horizontal derivative is \(o(\delta^2)\), and its smooth norms
on each buffered angular chart are \(o(\delta^2)\) in the
orders needed below. The superimposed term with the large
negative constant in \eqref{eq:negative} has not been inserted
on any unbounded transition region.

Give an orbit on \(T_i\) weight \(v_i\), and use the increasing
filtration on cochains generated by orbits of weight at most
\(v\). This is a subcomplex for small \(\delta\) by
\eqref{eq:action} and~\eqref{eq:degreeaction}, since the list
of distinct leading weights is finite.

\begin{prop}\label{prop:weighted}
If an exact cap has incoming orbit \(x\) of weight \(v_i\)
and marked jet on \(S_l\), then \(v_l\le v_i\).
With the central portion chosen before the clamp, it satisfies
\begin{equation}\label{eq:weighted}
 \int_{\rm center}\widetilde u^*\Omega+
      E_{\rm vert,outer}\le
        \AAc(x)-\kappa v_l+O(\delta^2).
\end{equation}
Here \(\widetilde u\) denotes the physical lift to the resolution.
If \(v_l=v_i\), both terms on the left are \(O(\eta_i)\).
The same vertical energy bound holds for a cylinder with both
limits of weight \(v_i\). These statements hold for broken
configurations with the energies added.
\end{prop}
\begin{proof}
Near the mark the map is genuinely holomorphic and its lift
extends across the mark as in Proposition~\ref{prop:high}.
Everywhere else \(C_\delta(g)\ne0\), so lifting the physical
map uses just the inverse isomorphism. The unperturbed center
has nonnegative full area for \(\Omega\): in the interior the
lift is holomorphic for the K\"ahler structure, and in the
outer shell the smooth split structures are tamed by the
common form. On the clamp the horizontal contribution is
nonnegative because the radial map has nonnegative Jacobian.
On the ramp \eqref{eq:energy} becomes
\[
   \widetilde u^*\Omega-\dd(K\dd t)
        =\left(|u_s^{\verti}|^2+F_{\hor}
                              -\del_s^{\hor}K\right)\dd s\wedge\dd t .
\]
The physical projection has zero \(s\)-derivative there,
so \(F_{\hor}=0\) and
\(\del_s^{\hor}(\chi K_j)=\chi'K_j\le0\) for \emph{every} \(j\).
There is no angular derivative in this formula. The strict
correction contributes at most \(O(\delta^2)\) to the upper
bound and the regularizer contributes \(o(\delta^2)\).
On the stationary tail the density is the vertical energy.

Excise a small disk about the mark and apply Stokes using
the \emph{unsubtracted} global primitive \(\lambda\) on the
punctured cap, regardless of which angular regions it visits.
There is just one inner boundary, negatively oriented. By
\eqref{eq:local-meridian} the positively oriented integral
tends to \(\kappa k_l b_l\), since \(F\) winds \(m=k_lN_l\)
times and the smooth part has vanishing limit.
This proves \eqref{eq:weighted}. If \(v_l>v_i\), the upper
bound would be negative for small \(\delta\), by
\eqref{eq:degreeaction}. In case of equality the distinct
weights give \(l=i\), and \(\delta^2=O(s_i^2)\).
There is no comparison of \(s_j^3\) with \(s_i^2\) for
different components. For cylinders subtract the actions
and for broken solutions sum the inequalities.
\end{proof}

At nonzero coefficient the jet misses the \emph{entire}
restricted locus. At zero coefficient Proposition~\ref{prop:weighted}
places the evaluation in \(U_{v_i}\), including its broken faces.
Thus \eqref{eq:chain} is a filtered map once the compatible
regular choices below have been made. Compactness of the
thickened problem always means Lemma~\ref{lem:ambient}, not
a compactness theorem for arbitrary maps in the resolution.

\subsection{An oscillation estimate on a fixed band}
We next give the local estimate used to exclude escape from a
single angular region. It is important that it requires no
uniform estimates on the geometry near another stratum.

\begin{lem}\label{lem:oscillation}
Consider a compact band in a fixed smooth symplectic target,
with a slightly larger band of product coordinates. On the
part of a domain mapping into the larger band suppose
\((\dd v-Y)^{0,1}=0\), with uniformly bounded and uniformly
tame almost complex structures, \(\|Y\|_\infty=o(1)\), and
\(\int|\dd v|^2=o(1)\) there on every bounded coordinate disk.
Clamp a smooth level function to its two edge values on the
smaller band. Assume the clamped function extends continuously
over the region met by \(v\), taking only the two edge values
outside the smaller band. Then its oscillation along \(v\)
tends to zero on each smaller disk, uniformly under translations
when the given bounds are uniform.
\end{lem}
\begin{proof}
By coarea choose an intermediate circle on which the integral
of the squared tangential derivative over the larger band is
\(o(1)\). If it enters a strictly inner band the whole circle
stays in the larger band and has diameter \(o(1)\), by
Cauchy--Schwarz up to a hypothetical first exit.
If the smaller disk exhibited a fixed oscillation, some point
of its image would be a fixed positive distance from the band
edges and from the image of this circle, by continuity and the
separation in level values. In a fixed uniform chart about
this point the inverse image of a small target ball, taken
inside the circle, is relatively compact.

For a small fixed number \(\alpha>0\) use the graph
\((\alpha z,v(z))\). Its graph almost complex structure has
diagonal blocks the ordinary domain structure and the indicated
target structure; the off-diagonal term has norm
\(O(\|Y\|_\infty/\alpha)\). This follows by sending a horizontal
vector through \(Y\) and using the equation for \(\dd v-Y\).
The graph is uniformly tamed by the product form once the
sequence index is large, with bounds independent of \(\alpha\).
On a small product ball centered at the selected graph point,
let \(A(r)\) be the symplectic area inside radius \(r\).
For almost every radius the boundary of this part of the
graph has total length \(l(r)\) and
\[
                 A(r)\le C l(r)^2,\qquad
                 A'(r)\ge c\, l(r).
\]
For the first estimate use a primitive in the coordinate
ball and subtract its constant covector at one point of each
boundary loop before integrating. The second is coarea and
uniform comparability of Riemannian and symplectic area on the
graph. The graph cannot reach the boundary circle within
these balls by vertical separation. Since it contains the
chosen point, integration gives \(A(r)\ge c' r^2\) up to a
fixed positive radius. Its total area on the chart is instead
\(O(\alpha^2)+o(1)\). Choosing \(\alpha\) small first is a
contradiction. This proves the assertion without using a
false embedding of \(W^{1,2}\) into continuous functions.
\end{proof}

\subsection{The last traversal}
In \(h_i\le H_{i,3}\) choose a time-independent compatible
\(J_i\) giving a Morse--Smale metric for \(h_i\), arbitrarily
\(C^2\)-close to the central complex structure \(J_*\) of the
angular cover. Indeed compatible variations of \(J_i\) applied to
\(X_{h_i}\ne0\) span by Section~\ref{sec:analyticinputs}.
A nonconstant gradient line never repeats a point, so variations
along a short segment detect any nonzero solution of the adjoint
ordinary equation. Apply universal transversality on the compact
sublevel containing all connecting lines. No deck invariance
is needed in the periodic \(m\)-fold frame. Fix \(p>2\) and this
choice before shrinking \(\delta\). Radial transport gives vertical
structures converging smoothly to \(J_*\) on the compact core.
Interpolate to \(J_i\) by averaging compatible metrics and taking
their polar structures on fixed annuli in \(\zeta=z/\delta^{1/m}\).
Thus all structures on the core stay as close to \(J_*\) as required
in Section~\ref{sec:sphere}.

\begin{prop}\label{prop:confine}
For all sufficiently small \(\delta\), every exact cap of
incoming label \(i\) and marked weight \(v_i\) stays in the
radial angular chart \(h_i<H_{i,2}\), as does every cylinder
between orbits of that weight. This includes the lifted mark
and every level of a broken configuration.
\end{prop}
\begin{proof}
Fix a contrary sequence as \(\delta\to0\).
On the normalized angular family choose
\[
 w=s_i\,\rho(|\zeta|^m)^{1/N_i}e^{\ii k_i\arg\zeta},
                       \qquad \zeta=z/\delta^{1/m}.
\]
Near the mark it is \(s_i\zeta^{k_i}\). Away from the mark
this is a single-valued root of the prescribed projection
wherever the map enters the angular neighborhood. The central
lift chooses its sheet at the mark. There is no independent
sheet choice on different arcs of a loop. In radial coordinates
the vertical equation on compact bands has connection term
of size \(O(\eta_i)\) on each bounded source patch by
\eqref{eq:radialprimitive}, \eqref{eq:natural} and
\eqref{eq:negative}. This includes the ordinary disk coordinate
at zero: \(|\zeta|^{2k_i}\dd\arg\zeta\) extends smoothly.
Proposition~\ref{prop:weighted} bounds the integral of
\(|\dd v|^2\) in these fixed coordinates on each such patch by
\(O(\eta_i)\), including translated unit cylinders.
The connection bound is used on the patch only, not integrated
over an unbounded stationary cylinder.

Clamp \(h_i\) between \(H_{i,1}\) and \(H_{i,2}\) and extend it
by the upper value off the angular chart. This is continuous,
since the chart extends over a larger compact sublevel whose
boundary must be crossed on leaving. Lemma~\ref{lem:oscillation}
gives uniformly vanishing oscillation on unit cylinder patches
and on the finitely many overlapping patches of the central
and transition regions. In particular a point at the upper
level on the bounded part forces nearly that value at the
beginning of the stationary cylinder. The incoming orbit has
value strictly below the lower level. Take two intermediate
levels separated by fixed positive gaps. The last traversal
from the higher to the lower one, measured at one fixed
angular value, has length \(L'\to\infty\) on the stationary
cylinder; bounded intervals cannot account for a fixed
oscillation. More explicitly, take the last hit of the higher
level and the first subsequent hit of the lower one. On this
interval entire loops lie in a buffered compact band strictly
above every critical value. The same reasoning applies if the
upper level is first reached on the stationary part, and to a
cylinder with no central part.

There is a slice of the interval on which
\[
           \int |v_s|^2\,\dd t\le C\eta_i/L'=o(\eta_i),
              \qquad \int|v_t|^2\,\dd t=o(\eta_i).
\]
The second inequality follows from the autonomous equation.
The loop is short and lies in one chart. Subtracting a constant
covector from \(\lambda_i\) there gives
\(\big|\int\lambda_i(v_t)\dd t\big|\le C\int|v_t|^2\dd t=o(\eta_i)\).
Its action is therefore
\[
  \kappa v_i+\eta_i\int h_i(v)\,\dd t+C_i s_i^3+o(\eta_i)
                 >\AAc(x)
\]
by a strict gap in the value of \(h_i\). This contradicts
\eqref{eq:action}, which holds on the whole stationary cylinder,
even if a later part leaves these coordinates.
\end{proof}

The argument required neither a maximum principle on \(T_i\)
nor a uniform Floer spectral gap as \(\delta\to0\).
For regularity of cylinders, keep the Hamiltonian and all
protected structures through \(H_{i,3}\) fixed. A cylinder
between orbits of weight \(v_i\) is confined to
\(h_i<H_{i,2}\), hence is regular by Lemma~\ref{lem:morse}
below. For a cylinder between different labels, extend
\(\min(h_i,H_{i,4})\) by \(H_{i,4}\) outside the chart of
one label \(i\). At any fixed \(t\) the resulting continuous
function is below \(H_{i,1}\) at one end and equal to
\(H_{i,4}\) at the other. The cylinder therefore has an open
patch in the free band
\[
           H_{i,3}+\rho<h_i<H_{i,4}-\rho,
        \qquad 0<2\rho<H_{i,4}-H_{i,3}.
\]
These bands are disjoint from all protected cores and from
the link collar. Apply the localized injective-point tests of
Section~\ref{sec:analyticinputs} there, varying \(J_t\) on
the actual \(m\)-fold pullback. This preserves the stationary
action formula and the autonomous calculation on each core.

The cap perturbations are independent of these variations.
For each fixed \(\delta\) use the compact patch of
Section~\ref{sec:compact} in the \(q\)-frame. Its Hamiltonian
one-forms are free even above the protected orbits. Take their
\(C^3\) norms in the physical and buffered angular charts,
including the derivatives in \eqref{eq:weighted}, below
\(\delta^3\), shrinking the parameter ball further for the
collar bound. The required \(o(\delta^2)\) smallness imposes
no restriction on the infinitesimal test directions.

\section{The diagonal map}\label{sec:diagonal}

We now calculate the map to \eqref{eq:page}. There are two
different moduli spaces in this calculation. The first has a free
scalar polynomial and is evaluated in the ambient jet space.
The second has a prescribed scalar and is evaluated on the angular
cover. We compare their operators before comparing their evaluations.

\subsection{The lifted caps}
Fix an angular component \(i\in I_m\) and a generator \(y\)
of weight \(v_i\). Denote the thickened cap space, including its
breaks and its coefficient wall, by \(\CC_y\), and let
\[
                  M_y=e_y^{-1}(S_i)\subset\CC_y .
\]
By \eqref{eq:scalar} a point of \(M_y\) has \(g=z^m\).
Conversely a cap with that projection and central lift meeting
\(E_i^\circ\) gives a point of \(M_y\).
Proposition~\ref{prop:weighted} implies that every break on
this inverse image has weight \(v_i\). The image of the whole
thickened compactification lies in \(U_{v_i}\): only exact
projections could land in a removed stratum, and those are
excluded by the same estimate. In particular \(M_y\) is closed
and misses the coefficient wall.

By Proposition~\ref{prop:confine}, \(M_y\) is exactly the compactified
space of sections of the normalized angular family on the indicated
core, with a free central point on \(T_i\), the prescribed root
\(w\) of the clamped projection, and positive asymptote \(y\).
Indeed away from zero the lift is unique, and in the central disk it
extends by holomorphic lifting. This assertion is topological as
well as set-theoretic. Along a convergent sequence of exact caps of
that weight, the generator vector
\[
   z^{-v_i}\big(g_0(\widehat\pi u(z)),\ldots,g_b(\widehat\pi u(z))\big)
\]
is holomorphic and converges on a smaller disk by the Cauchy
formula. Its limit is nonzero at zero, since the marked jet remains
on \(S_i\). Taking ratios in the projective embedding of the
resolution gives convergence in a fixed lift chart, including at
zero. Convergence away from the mark is ordinary convergence in a
smooth bundle. This argument applies to a converging cap component
of a broken section as well. The boundary faces of \(M_y\) are
precisely \(M_x\times\FF_{xy}\) at that weight.

The lifted operator has an ordinary free center and one
nondegenerate end. Its index is \(q_y=\ind_y h_i\): the
normalized vertical volume \(w^{N_i-\nu_i}p^*\Omega_f\)
extends without zeros by the residue calculation of
Proposition~\ref{prop:orbits}. In this determinant trivialization
\eqref{eq:RR}
gives \(d+\mu_{\rm ang}=d+\mu_{\CZ}-2a_i=q_y\).
We prove regularity independently in Section~\ref{sec:sphere}.

\subsection{The actual normal operator}

\begin{prop}\label{prop:bridge}
The restriction of \(e_y\) to each smooth stratum is transverse to
\(S_i\). Its normal determinant identifies the orientation of
the inverse image with the orientation of the lifted operator,
using the complex orientation in \eqref{eq:normal}.
\end{prop}
\begin{proof}
Consider first an unbroken solution. Cut out a small closed disk
\(D\) at the mark where the equation is ambient holomorphic. Outside
it, the projection is regular. Write \(\xi\) for the ambient
variation on \(D\), with \(\xi(0)=0\), and
\(\beta=\delta g\) for the scalar variation on its exterior,
using the filled coordinate \(\delta h\) in the high polar frame.
Thus \(\beta\) is a section of \(\OO(m\infty)\) on the exterior.
The matching condition in this coordinate is
\(\beta=\dd f\,\xi\) on \(\del D\).
Split off the following part of the linearized equation:
\[
                       T=(\dbar\xi,\dbar\beta).
\]
It is important that this is a projection of the \emph{filled}
operator of Section~\ref{sec:fredholm}, rather than of an equation
in which a defect in \(f\) is cut off on the cylinder.

We verify that \(T\) is complex split onto without dividing by
a row whose order can change. Let \(\gamma=\widehat\pi u|_D\)
be the fixed holomorphic map and \(A=\dd f_{\gamma}\). For
right sides \(\alpha,B_0\) solve
\(\dbar\xi_0=\alpha\) on \(D\) with \(\xi_0(0)=0\), and solve
a global scalar equation for \(\beta_0\) on \(\OO(m\infty)\)
with right side \(A\alpha\) on \(D\) and \(B_0\) on its
exterior. This is possible since \(H^1(\OO(m\infty))=0\).
The difference \(\beta_0-A\xi_0\) is holomorphic on \(D\).
Subtract its Taylor polynomial through degree \(m-1\) from
\(\beta_0\), which is allowed globally. For the adjusted
\(\beta_0\) put \(R=\beta_0-A\xi_0\), vanishing to order at
least \(m\). Then
\[
           \xi=\xi_0+\gamma'\frac{R}{m z^{m-1}}
                 \quad\text{satisfies}\quad
           \xi(0)=0,\qquad A\xi=\beta_0\ \text{on }D
\]
since \(A\gamma'=m z^{m-1}\). The correction is holomorphic.
Extend the remaining vertical trace over an exterior collar.
The solution operators and trace extension can be taken
bounded and complex linear. Division here is bounded on
holomorphic remainders with this prescribed vanishing:
use Cauchy estimates on a concentric half-disk and ordinary
smooth multiplication on its complement. The derivative
\(\gamma'\) is of the fixed smooth map, not a derivative of
a Sobolev unknown.

On \(\ker T\) the scalar is a global centered polynomial of
degree at most \(m\), since \(\dd f\,\xi\) extends it over \(D\).
The remaining range is the exterior vertical range. This is exactly
the range also obtained by eliminating the inner holomorphic
equation for the lifted operator, now with free vertical center.
The latter elimination is onto by the disk solution operator and
trace extension in local lift coordinates. Denote the reduced
domains by \(\mathcal X_{\rm lift}\) and \(\mathcal X_{\rm full}\),
the operators by \(D_{\rm lift}\) and \(D_{\rm full}\), and their
common exterior range space by \(\mathcal Y\). The operators
agree on the lifted domain, and there is a complex exact sequence
\begin{equation}\label{eq:reduced-domains}
    0\longrightarrow\mathcal X_{\rm lift}
     \longrightarrow\mathcal X_{\rm full}
     \xrightarrow{\ \nu\ }\mathcal N_i\longrightarrow0 .
\end{equation}
Here \(\nu\) takes the normal class of the holomorphic germ
in~\eqref{eq:normal}. It is bounded by the Cauchy formula;
there is no jet operation on arbitrary Sobolev fields.
Indeed \eqref{eq:sourcecorrection} gives a representative of
each class on the whole disk with a global polynomial scalar
part. Its vertical trace extends over the exterior with compact
support in the regular collar. Conversely, for a class zero in
\(\mathcal N_i\) the scalar polynomial belongs to
\(z^{m+1}\OO\), hence is zero. Its germ therefore lifts
vertically by \(\ker A\cap L_i=\dd p(\ker\dd w)\).
Away from the center the lift is unique by the regular fiber
isomorphism. It agrees with the germ lift on their common
punctured disk, giving an element of \(\mathcal X_{\rm lift}\).

Using the identity on \(\mathcal Y\) we obtain the real
exact sequence
\[
  0\to\ker D_{\rm lift}
    \to\ker D_{\rm full}
    \xrightarrow{\ \nu\ }\mathcal N_i
    \to\operatorname{coker}D_{\rm lift}
    \to\operatorname{coker}D_{\rm full}
    \to0 .
\]
The connecting arrow takes a representative to its exterior
equation modulo the lifted image. On \(\ker D_{\rm full}\), \(\nu\)
is the normal derivative of \(e_y\). Since the lifted operator
is regular, this derivative is onto with kernel the lifted
kernel. Thus the required transversality concerns the full
normal space. By \eqref{eq:normal-scalar} the scalar coefficient
derivative alone has real rank \(2(m-\sigma)\); its image is the
space of polynomials in degrees \(\sigma+1,\ldots,m\).
Example~\ref{ex:rankjump} explains why we do not use that rank
as a constant.

We verify the sign of the kernel sequence by closing the
\emph{same physical end} on both sides. The angular
trivialization was used to compute the lifted index. It does
not change our closing operator at \(y\). Use the stabilization
and compact rows of Section~\ref{sec:simultaneous-determinants}
on this closing operator. Choose rows on \(\ker D_{\rm lift}\)
by pairings with compactly supported exterior fields. They
separate that kernel since zero exterior gives zero disk trace,
hence zero holomorphic filling. Use the same rows on the larger
domain and append the real coordinates of \(\nu\) in a complex
basis of \(\mathcal N_i\). The exact kernel sequence shows that
these are coordinates on \(\ker D_{\rm full}\).

On the closing neck we cut only vertical fields, so the inner
germ, its normal class and all the compact rows stay on their
own pieces. In the joined stabilized kernels the inclusion is
therefore given in these coordinates by inserting zeros in
the normal slots. Thus the determinant comparison obtained
by closing the kernel sequence is the one obtained from
\eqref{eq:reduced-domains} after closing. The normal space has
even real dimension \(2c_i\), so moving its determinant past
the closing factors contributes sign \(+1\).

On the closed domains both operators still agree on the
complex subspace in \eqref{eq:reduced-domains}. Deform them
simultaneously to their complex-linear parts. The discarded
terms are compact, being of order zero on the compact exterior
or factoring through the finite-dimensional scalar space.
To see the determinant comparison along this homotopy, take
common target columns making the smaller operator onto after
stabilization, locally in the parameter. They suffice for the
larger one as well. The stabilized kernels then form a short
exact sequence with quotient \(\mathcal N_i\) throughout.
At the complex endpoint take complex columns. The quotient
has precisely its complex orientation.

Finally the eliminated blocks were split by complex right
inverses supported away from the cuts in the vertical ends.
In each triangular system the diagonal isomorphism block
has its canonical orientation. Scaling the off-diagonal
entry to zero commutes with taking complex-linear parts and
preserves Fredholmness. This recovers the full orientation
of Remark~\ref{rem:orientation}. On broken strata all further
trajectory factors are common to both sides and commute with
the even normal determinant.
\end{proof}

By Appendix~\ref{sec:thom}, applied to \((U_{v_i},S_i)\),
the quotient of \(C_m^r\) followed by the Thom map and
\(S_i\to T_i\) is chain homotopic to evaluation of the
lifted center on \(M_y\). We use the extension of the small-chain
Thom map in Section~\ref{sec:thom-map}. A common subdivision
suffices for the finitely many generator chains. The lifted
evaluation records the central point with its root, since the
angular leading coefficient of the lift in this chart is one.
Coherence is needed here even for a cocycle, since an individual
\(c_y\) can have nonzero trajectory faces.

\subsection{The autonomous equation}
Write \(T=T_i,\ h=h_i,\ \eta=\eta_i\) and
\(H=-\eta h-C_i s_i^3\). Compare two equations on \(h\le H_{i,2}\)
with a buffer, in the radial chart of \eqref{eq:radialprimitive}.
The actual lifted cap has Hamiltonian one-form
\[
 -Q_i\,\dd\arg w+
   \big(\chi(H-H_{i,t}^{\rm nat})+K_{\rm reg}\big)\,\dd t .
\]
Indeed \(g=q\), the high transport is the identity and the ramp
starts only at stationary radius. Here \(K_*=0\), \(\rho_i=1\)
and \(K_i=H-H_{i,t}^{\rm nat}\) in the global normalization.
The other cap uses \(J_i\) and
\(\beta(s)H\,\dd t\), with \(\beta\) nondecreasing from zero near
the mark to one. In \(\zeta=e^{2\pi(s+\ii t)}\) fix the clamp,
ramp, transition and regularizer supports so that both equations
are \emph{identical} with data \(H,J_i\) for \(s\ge S_0\),
independently of \(\delta\). They are common to all inputs of
this label. The structures are uniformly bounded in \(C^2\)
and the forcing fields are \(O(\eta)\) in \(C^2\) on the disk
and unit end charts, even at zero by
\(|w|^2\dd\arg w=\Im(\bar w\,\dd w)\).

Let \(v\) be either cap or a confined cylinder. Its energy is
\(O(\eta)\) by Proposition~\ref{prop:weighted} or, for the
autonomous cap, Stokes with \(\lambda_i-\beta H\,\dd t\).
Hence \(\sup|\dd v|\le e_\eta\to0\) in cylindrical coordinates
and on the filled disk for caps: on each fixed or translated patch the derivative
has squared integral \(O(\eta)\). At a derivative blowup, point
selection and rescaling would give a nonconstant holomorphic
disk of zero energy; with bounded derivatives, every local limit
is constant. All images stay below a fixed
\(H'_2\in(H_{i,1},H_{i,2})\), by the last-traversal argument
at this level with the same stationary actions up to a constant.

For a fixed \(J_*\)-Hermitian connection transport a unitary frame
along \(s\mapsto v(s,0)\), then by short geodesics to \(v(s,t)\).
On a cap only, smoothly cut the starting radius on the ray down
to zero near the mark. The frame \(E\) is periodic and smooth
at the mark. Its covariant derivatives are \(O(e_\eta)\) in
the same charts: short transport has bounded derivatives in
both endpoints, and transport on the ray is unitary and parallel,
whatever its length.

\begin{lem}\label{lem:morse}
The autonomous caps and confined cylinders are regular and
independent of \(t\). Center evaluation identifies the unbroken
autonomous cap space at \(y\) diffeomorphically with the unstable
manifold of \(y\) for \(-\nabla h\).
\end{lem}
\begin{proof}
Differentiate \(v_s+J_i v_t+\beta\nabla H=0\) in \(t\),
using \(\beta=1\) for a cylinder. In our frame \(W=v_t\) solves
\[
  (\del_s+J\del_t+B)W=0,\quad
      J=E^{-1}J_i E,\qquad |B|\le C(e_\eta+\eta).
\]
Indeed terms of order zero involve derivatives of the frame,
of \(v\), or of the forcing. Each loop lies in one chart where
its coordinate derivative has mean zero. Wirtinger's inequality
and the \(O(e_\eta)\) derivative of the frame change give
\(\norm W_2\le C\norm{\del_t W}_2\) by absorption. For constant
multiplication \(J_{\C}\) by \(\ii\), integration by parts gives
\(\norm{(\del_s+J_{\C}\del_t)W}_2=\norm{\dd W}_2\)
by smoothness at the mark and exponential decay at true ends.
Since \(J\) is close to \(J_{\C}\), absorption gives \(W=0\).

Now the frame and coefficients are independent of \(t\).
The mean-zero part of any kernel field vanishes by the same
estimate with cutoffs on \([-R,R]\). The error on the unit
transition strips tends to zero by \(W^{1,p}\) at true ends
and smoothness after mean subtraction at a mark. The mean is
the linearization of \(v_s=\eta\beta\nabla h\). The cylinder
kernel has dimension \(q_y-q_x\) by Morse--Smale transversality;
the cap kernel has dimension \(q_y\) by the stable manifold
theorem with free initial value. These are the indices, so
both operators are onto. The time change by \(\eta\beta\)
gives the claimed evaluation.
\end{proof}

\subsection{A correction on the sphere}\label{sec:sphere}
We change either cap to the other without moving any broken
trajectory. Only their \emph{difference} will have a fixed
fast decay rate. Write the sphere as the unit disks in \(\zeta\)
and \(u=1/\zeta\). Put \(r=1\) on the former and \(r=|u|\)
on the latter. In these disk coordinates the derivative bounds
for \(v,E\) are \(Ce_\eta/r\), and the forcing fields with their
first two target derivatives are bounded by \(C\eta/r\).

Take corrections \(\xi\in X=\{\xi\in W^{1,p}(\PP^1,\C^d):
\xi(\infty)=0\}\), free at the mark. On the outer disk
\[
           \norm{\xi/r}_p\le \frac{p}{p-2}\norm{\del_r\xi}_p .
\]
Indeed average \(\del_r\xi(ar,\theta)\) over \(0<a<1\)
and use Minkowski with the area factor \(a^{-2/p}\), first
on smooth fields vanishing at \(u=0\) and then by density.

At \(\exp_v(E\xi)\) take either equation and transport back
to \(v\) in \(E\). Record its first real-coordinate component
in each disk. Fields have a common trace but the range \(Y\)
is the direct sum of the two \(L^p\) spaces, since the equator
is null. A zero solves the equation weakly on the plane, hence
smoothly. The derivative at \(\xi=0\) is
\[
   D=\del_x+J\del_y+B,\qquad
   |B|\le C(e_\eta+\eta)/r ,
\]
where \(x,y\) are the local real coordinates and \(J\) is
the chosen structure in \(E\). The same differentiation as
above applies; differentiating range transport adds only a
bounded multiple of the residual. With \(J=J_{\C}, B=0\)
this is the ordinary sphere operator, invertible \(X\to Y\)
since \(H^1(\OO)=0\) and the one value removes the constants.
Choose the uniform distance from \(J_{\C}\) small for this
inverse, then \(\delta\) small. Hardy's inequality and a
Neumann series give a uniform inverse for \(D\).

For the equation solved by \(v\) this gives ordinary regularity:
each compactly supported forcing is solved, since \(E\xi\)
is an ordinary variation. Indeed on the outer disk
\[
 \int_{s\ge0} e^{2\pi(p-2)s}(|\xi|^p+|\dd_{\rm cyl}\xi|^p)\,\dd s\,\dd t
       \le C\big(\norm{\xi/r}_p^p+\norm{\dd_u\xi}_p^p\big) .
\]
Thus the ordinary Fredholm range is dense and closed.
Only the ordinary operator supplies the index and orientation.

For the other equation the residual is \(O(e_\eta+\eta)\)
in \(Y\) since it vanishes on the common tail. For the nonlinear
remainder the pointwise difference at \(\xi,\xi'\), writing
\(b=\xi-\xi'\), is bounded by
\[
 C\big((|\xi|+|\xi'|)(|\dd b|+|b|/r)
                   +(|\dd\xi|+|\dd\xi'|)|b|\big).
\]
This follows by Taylor expansion: coefficients of first
derivatives have bounded field derivatives, and terms without
a field derivative cost at most \(C/r\) with two variations.
By Hardy and Sobolev embedding the Lipschitz bound on a small
\(X\)-ball is proportional to its radius. Contraction gives
a unique small correction of norm \(O(e_\eta+\eta)\);
changing the initial frame merely rotates coordinates by a
constant unitary. The corrected cap stays below \(H_{i,2}\) by the
strict margin, and has finite energy by the weighted estimate
and H\"older. The reverse logarithm in the new frame has
size \(O(|\xi|)\) and derivative bounded by
\(C(|\dd\xi|+|\xi|/r)\), since it vanishes at zero displacement
for all base points and frames. It extends with zero value
at infinity and is small in \(X\) by Hardy. Thus the corrections
are inverse by uniqueness.

On the positive end Morrey's inequality bounds the distance
by \(C(e_\eta+\eta)e^{-2\pi(1-2/p)s}\). At a broken limit
the logarithm on the core retains its small \(X\)-bound by
compact convergence and exhaustion, choosing initial frames
convergently. Its limit vanishes at infinity by the same bound,
so the core is corrected by uniqueness. On every translate
escaping to infinity the two limits coincide. Hence no
trajectory can be lost or added. Ordinary compactness at
fixed \(\delta\) now gives inverse homeomorphisms of the
compactifications, the identity on trajectory factors.

Push the lifted fundamental chains forward. This preserves
the product boundaries literally and the fundamental class
of each descending cell up to sign. Join corresponding centers
by short geodesics. On each face
the homotopy forgets the trajectory and agrees with the lower
one. The interval-first prism has boundary final minus initial
minus the prisms on product faces. With the same signed trajectory
chains, positive-dimensional factors vanish on evaluation and
rigid ones give the differential. Thus the two center evaluations
are chain homotopic.

\begin{thm}\label{thm:unary}
For every \(m>0\), the map
\(C_m:\SH_m^j(f)\longrightarrow\AH_m^j(f)\) is an isomorphism.
\end{thm}
\begin{proof}
For the fixed order choose the resolution, the ideal and the
jet length first. Fix the metric tolerance in the Morse argument
and the buffered angular sublevels before taking \(\delta\)
small. At this fixed positive radius choose the slope as in
Proposition~\ref{prop:unfiltered}, then the regularizers and
the coefficient cutoff. In particular the gluing estimates
are applied to fixed nondegenerate ends.

On the weight \(v_i\) quotient we have identified the Thom
transform up to chain homotopy with the descending cells on
\(T_i\), of dimensions
\[
 q_y=\ind_y h_i=2d-|y|-2a_i=2m-|y|-2c_i
\]
by \eqref{eq:degreeaction} and \eqref{eq:normal}.
Around each distinct critical value \(c\) fix disjoint intervals
\([c-\rho,c+\rho]\) with regular endpoints before shrinking
\(\delta\). Filter the autonomous evaluation by these sublevels.
For \(h_i(y)=c\) the image has \(h_i\le c\), and every broken
face lies below \(c-\rho\). Only the constant cap meets the
Morse cocore of \(y\), transversely by Lemma~\ref{lem:morse};
the punctured cocore lies above \(c\). Other cocores at this
level are missed. Thus the relative handle matrix is diagonal
with entries \(\pm1\), according to orientations. The angular
sheet is part of the point. Handle induction, followed by
retraction above the last critical value by normalized
downward gradient flow, proves the isomorphism on \eqref{eq:page}.

The weight filtration is finite on both sides. Induction with
the long exact sequences of successive quotients proves the
isomorphism for the entire map \(C_m^r\). If there are no
components in \(I_m\), both complexes compute zero by the same
argument. Forgetting the auxiliary coefficients gives the
original jet evaluation.

To compare with the ordinary tube, identify the complement of
the exceptional set with the punctured ball by \(p\). The
logarithmic potential of Section~\ref{sec:end}, the metric
changes of Lemma~\ref{lem:metric} and the Morse perturbations of
Lemma~\ref{lem:angular} are supported away from the modified
shell. Their final form is K\"ahler in the regular interior.
Hence \((1-P)\lambda_0+P\lambda\), \(0\le P\le1\), on the
regular tube and the straight path between the two positive
radii meet precisely the hypotheses of
Proposition~\ref{prop:unfiltered}. After fixing the special
radius we can do the calculation above at a slope small enough
for this path. Transport and \eqref{eq:cap-continuation} thus
give the very same map \(C_m(\eps_m)\) on the ordinary
reference group. For each product Section~\ref{sec:product}.3
uses a common smaller slope for \(m,\ell,n=m+\ell\).
No filtered continuation is needed.
\end{proof}

\section{The family with two poles}\label{sec:family}

For the rest of the proof take \(m,\ell>0\), \(n=m+\ell\).
By Proposition~\ref{prop:unfiltered} we may work on the ordinary
completed tube, with a common \(\delta>0\) and sufficiently small
positive per-turn slope \(\eps\). We will use only three orders
at a time. No choice involving a separating resolution occurs in
the following argument.

\subsection{The parameter and the coefficients}
Use the coordinate \(T\), the poles \(0,L\), and the mark at
infinity of \eqref{eq:polar}. In these sections \(b_i\)
again denotes a pole, not an ideal multiplicity. At each pole
choose the exact \(m_i\)-th root of \(q_L\) with leading term
\(t_i\) from \eqref{eq:polar}. This choice varies continuously
for all \(L>0\) and fixes the external markers throughout.
The real number \(L>0\) is a
parameter of the equations and the marked coordinate; we do not
divide by reparametrizations. Use the cap equations of
Section~\ref{sec:fredholm}, with the same completed projection
on every member. The incoming generators \(y,z\) have orders
\(m,\ell\), respectively. In this part of the proof \(z\) as a
generator is distinguished by context from a local complex
coordinate. Write \(\MM_{yz}\) for the parameterized solution
space. Its expected dimension is
\[
                         2n-|y|-|z|+1 .
\]
For finite \(L\) evaluate at the marked point by
\begin{equation}\label{eq:familieval}
                e_L(u)=j^n_{1/T}\widehat\pi u\in V_n .
\end{equation}
We will modify this evaluation for large \(L\), not the equation.

There are convenient coefficient coordinates at both ends.
For \(g=P/B_L\), put
\[
 Q_0=\norm{P-1}^2,\qquad
 Q_i=\norm{\pp_{b_i}(g-q_L)}^2\quad (i=1,2),
\]
where each principal part lists the coefficients of the strictly
positive powers of \(t_i\) in \eqref{eq:polar}. The norms are
Euclidean on the ordered complex coefficient spaces. Choose
nonnegative smooth functions \(A,B\) of \(L\) which are \(1,0\)
respectively for small \(L\), \(0,1\) for large \(L\), and satisfy
\(\max(A,B)\ge1/2\) everywhere. Retain the coefficients satisfying
\begin{equation}\label{eq:windows}
                  A Q_0\le r_0,\qquad B Q_i\le r_i\quad (i=1,2),
\end{equation}
for small positive levels to be chosen in
Section~\ref{sec:windoworder}. In the compact overlap the
two descriptions of the defect are related by a smoothly varying
invertible linear map: the principal parts determine the rational
function vanishing at infinity. Work locally in fixed charts
of the filled disks. At the small end \(h=P\) on a fixed
disk in \(T\), so the coefficient tests are fixed Cauchy
integrals.

At the large end the local coordinate in the equation is an
exact root, while the coefficients use \(t_i\). Put
\[
  \Delta_L=\frac{|\epsilon_1|+|\epsilon_2|}{L},\qquad
  \tau=L^{-1/q_0},\quad q_0\text{ a positive integer divisible by }m,\ell .
\]
Near pole \(i\) use the filled coordinate
\(\xi=1/q_L^{1/m_i}\) with the root chosen above. Writing
\(u=1/t_i\), we have
\[
   \xi=u\left(1+\frac{\epsilon_i}{b_i-b_j}u\right)^{m_j/m_i},
    \qquad t_i=\xi^{-1}U_i(\xi,\tau),\qquad j\ne i.
\]
On a fixed small disk the inverse exists, \(U_i\) is holomorphic
in \(\xi\), smooth through \(\tau=0\), and
\(U_i=1+O(\Delta_L)\) with every fixed number of derivatives
in \(\xi\). This follows by the implicit function theorem,
since \(\epsilon_i/(b_i-b_j)\) is a constant times a positive
integral power of \(\tau\). For \(1\le r\le m_i\) the coefficient
of \(t_i^r\) in \(g-q_L\) is
\begin{equation}\label{eq:fixed-circle}
  \frac{1}{2\pi\ii}
   \int_{|\xi|=\rho}
    \xi^{r-1-m_i}(h-1)\,U_i^{-r-1}
            (U_i-\xi\del_\xi U_i)\,\dd\xi ,
\end{equation}
on a fixed positively oriented circle. Indeed change variables
in the integral of \((g-q_L)u^{r-1}\dd u\), using
\(g-q_L=\xi^{-m_i}(h-1)\). Off solutions use the same expression
as a bounded affine observable on \(W^{1,p}\). Only its smooth
weight varies. The differential therefore converges in operator
norm to the unary coefficient test, with error \(O(\Delta_L)\).
This argument neither differentiates a moving Sobolev trace
nor evaluates a high derivative at a pole. The same fixed-circle
procedure works locally on compact parameter intervals, using
the bounded changes of coefficient coordinates there.

\begin{lem}\label{lem:windows}
For any fixed \(a>0\) the cutoffs can be chosen so that
\(\max(|q_L|,|g|)\ge a\) implies \(|g/q_L-1|<1/3\).
Thus the gauge of Lemma~\ref{lem:gauge} is available uniformly
on the high region. At the small end the limiting coefficient cutoff is the
order \(n\) cutoff. At the large end the limiting cutoffs are
the two independent unary cutoffs. Each finite coefficient wall
misses \(R_n\) under \eqref{eq:familieval}.
\end{lem}
\begin{proof}
For bounded \(L\), the hypothesis confines \(T\) to a bounded
region: the numerator has degree less than \(n\) and bounded
coefficients. The cutoffs make \(\norm{P-1}\) uniformly small,
so \(g/q_L=P\) gives the bound. When \(L\to0\),
in the coordinate \(x=1/T\),
\[
           g=\frac{x^n P(1/x)}{(1-Lx)^\ell}.
\]
Thus the numerator cutoff is the unary coefficient cutoff up to
reversing the coefficient list.

For large \(L\), partial fractions give
\(g=p_1(t_1)+p_2(t_2)\), where \(p_i\) is centered of degree
at most \(m_i\). The analogous polynomials for \(q_L\) converge
to \(t_i^{m_i}\): this follows by expanding the identity
\[
 q_L\left(b_i+\frac{\epsilon_i}{t}\right)
       =t^{m_i}\left(1+\frac{\epsilon_i}{(b_i-b_j)t}\right)^{-m_j}
                       \qquad (j\ne i)
\]
at \(t=\infty\). Hence the cutoffs limit to the separate unary
ones. Choose a nearest pole \(b_i\); the other argument has
\(|t_j|\le2|\epsilon_j|/L\). Since the polynomials are centered
with bounded coefficients, the hypothesis forces \(|t_i|\ge c_a>0\).
The displayed identity and the two principal-part bounds give
\[
     |q_L|\ge c|t_i|^{m_i},\qquad
     |g-q_L|\le C_a\max_j\sqrt{r_j}\,|t_i|^{m_i}.
\]
Shrink the levels. We need no ratio bound near the mark. The compact overlap
is covered by the bounded coefficient changes. Finally,
\eqref{eq:scalar} identifies membership in \(R_n\) with \(P=1\),
which lies on no wall.
\end{proof}

Choose the high cuts with room on both sides of the gauge region.
In the compact middle use smaller separate cuts at the two poles.
All references to a high disk below include its filled scalar
variable. As cuts are moved or combined we use \eqref{eq:seam}
on an open overlap, so this is one family of problems.

\subsection{Choices near the ends}
For small \(L\) prescribe the ordinary order \(n\) cap data on
the bounded \(x\)-part, varying smoothly there from \(L=0\).
In the common high disk prescribe a stationary cylinder and
a fixed vertical pair of pants, with the external stationary
ends of orders \(m,\ell\). The precise cylinder and pants
coordinates are given in Section~\ref{sec:collision}. The neck
length goes to infinity. For large \(L\) use the two unary
problems in the \(t_i\)-coordinates off small central disks,
with an unforced central equation in the ambient smooth tube.
See Section~\ref{sec:split} for the adjustment of their
coordinates and matching. In both cases the collars on which
the equation changes from one chart description to another
are fixed compact annuli, except for the exactly stationary
cylinder. On the compact middle extend the prescribed end
data in disjoint end charts, cutting off the compact part of
the end Hamiltonian one-forms before leaving those charts.
Interpolate the one-forms by convexity and take the compatible
polar construction on averaged metrics. On high pieces do
this in the \(q_L\)-frame, with partitions depending only on
the source and \(L\), not on \(h\). This preserves the prescribed
independence of \(h\). Over a fixed small disk \(|g|\le a\)
before clamping use the unforced \(J_0\)-equation on the
\emph{whole} retained tube, not just near the origin. At a
zero of \(g\) the image can be a regular point of the central
fiber. Keep the same linear collar form \eqref{eq:ramp}
and the same stationary external data throughout.
In particular no perturbation is spread over a growing neck.

Choose one set of nondegenerate end data and regular stationary
cylinders for each distinct order, as in
Section~\ref{sec:analyticinputs}. As \(\eps\to0\) the choices on
fixed charts can be made convergent in every fixed smooth norm:
take the generic changes small through an increasing finite
order. We first prove the estimates below before regularizing
the compact pieces. Use enlarged open coefficient windows with
strict gauge margins and, inside them, smaller closed windows
for compactness. No regularity of the boundaries of these
preliminary windows is assumed.

\subsection{Uniform energy}
On the retained ball keep \(\delta>0\) fixed, allowing
\(\eps\to0\). For breaking we fix nondegenerate stationary data
also on the order \(n\) cylinder at collision.
With \(\lambda_0\) the pulled-back ordinary tube primitive,
extend \(H_\theta\) over the ramp and use
\begin{equation}\label{eq:globalprimitive}
 \widehat\Lambda=\lambda_0+\pi^*\eta
               -\eps\chi(|w|)H_\theta\,\dd\theta ,
                 \qquad \theta=\arg w/(2\pi).
\end{equation}
The last term is zero near the critical fiber.
Choose \(\dd\eta\) nonnegative and large enough on the compact
base transition, tapering to zero where the connection is already
flat. This is possible on the retained ball because the vertical
form is symplectic, the regular region is bounded and the
ambient structure at the critical point is already tamed.
Choose \(\eta\) a constant multiple of \(\dd\theta\) on the
high base. Thus the horizontal term on the regular part is
nonnegative and \(\dd\widehat\Lambda=\dd\beta_\eps\) on the high
base. No positivity of a horizontal form on the unbounded
vertical completion is needed.

\begin{prop}\label{prop:binaryenergy}
The vertical energy and the full energy over bounded base
regions are uniformly bounded for the retained solutions.
There are uniform derivative bounds on their fixed finite charts.
As \(L\to\infty\) the limiting central component is constant at
the marked value, and the two adjacent components extend across
their centers with that same value.
\end{prop}
\begin{proof}
Use \eqref{eq:energy} for the extra vertical perturbations, with
\eqref{eq:globalprimitive} as the background form. On the high
part use Lemma~\ref{lem:gauge}; the additional perturbations are
pullbacks of those on the reference pieces. In those coordinates
the curvature of the stationary ends and of the entire stationary
neck is zero. The remaining contributions have bounded integrals:
they are bounded on fixed compact charts of the caps and pants,
or come from fixed bounded two-forms in compact base annuli.
The latter integrals are bounded by \(n\) times their base mass,
since \(g\) is a rational function of degree \(n\) with its
specified poles. This remains true at a branched value.
At the critical point use the full ambient area, with no division
by \(\dd f\). Stokes leaves only the two asymptotic actions
and bounded base constants. Indeed the change of primitive
in the gauge is exact even in the scalar variable and the
additional constant angular form changes by an exact logarithmic
increment. The two actions are bounded on the fixed compact
fibers, with bounded end velocities. This bounds the covariant
vertical energy and the full energy on the unforced central
region, where the exact form tames the equation uniformly.

To pass to ordinary derivatives on \(\{|g|\le B_*\}\), we also
bound the square integral of the forcing one-form there.
On the high part Lemma~\ref{lem:windows} gives
\(|q_L|\le 3B_*/2\). At collision use the coordinates of
\eqref{eq:roots} below. Since \(q_L=\xi^n\), the portion of the
stationary cylinder starting at \(|\xi|=c_0\) in this region
has length at most
\[
  \frac{1}{2\pi}\max\left\{0,\log\frac{(3B_*/2)^{1/n}}{c_0}\right\}.
\]
On the pants beyond the second circle \(|Q|\) is bounded
below by a positive constant, so \(|q_L|=L^{-n}|Q|\) excludes
that piece for small \(L\). At separation and on compact
\(L\)-intervals the same length bound, with \(m_i\) in place
of \(n\), applies on each incoming end in the exact coordinate
\(q_L^{1/m_i}\) starting at a fixed positive radius.

Thus the forcing in the reference charts is bounded on pieces
of uniformly bounded area. On the high part \(|q_L|\) is bounded
below and \(\dd q_L/q_L\) is bounded in these charts. Differentiating
\(h=g/q_L\) therefore bounds the extra gauge terms by
\(C(1+|\dd g|)\). Terms from the connection on compact regular
base annuli are likewise controlled by \(|\dd g|\). In conformal
coordinates, with the Euclidean metric on the base,
\[
          \int_{\{|g|\le B_*\}}|\dd g|^2
             =2\int_{\{|g|\le B_*\}}g^*\omega_{\C}
             =2n\pi B_*^2 .
\]
This controls the horizontal derivative on the regular part
as well. Adding the forcing back to the covariant derivative
and using \(|v+X|^2\le2|v|^2+2|X|^2\) gives the full bound.

For a finite-chart derivative blowup use point selection and
rescaling as in Lemma~\ref{lem:ambient}. On fixed charts the
rational projections have bounded derivatives in the appropriate
frames by Lemma~\ref{lem:windows}. A bubble on an ordinary
piece is an ambient sphere or a sphere in an exact smooth fiber;
on a translated high chart it is a vertical sphere by the
product gauge. All have zero area. The unforced region at
large \(L\) can also be covered by translated annuli, where
the equation is an ordinary ambient holomorphic equation for
a fixed tame structure. The same exclusion applies. This proves
local smooth compactness, without an assertion about the spectral
gap at zero slope.

For \(L\to\infty\) put \(D_L(s)=\{\max_i|t_i|\le s\}\).
On \(D_L(s_*)\) for small fixed \(s_*>0\) we have
\(|g|\le C(|t_1|+|t_2|)<a\) by centering. Here \(u\) identifies
with \(Y=\widehat\pi u\) in the unforced smooth tube.
For \(\Delta_L<s\le s_*\) the disks of radii \(|\epsilon_i|/s\)
about the poles are disjoint. Their complement contains the mark.
Writing \(\ell_i(s)\) for the two image boundary lengths, we have
\[
   \mathcal A(s):=\int_{D_L(s)}u^*\dd\lambda_0
       \le C\sum_i\ell_i(s)^2\le C' s\,\mathcal A'(s).
\]
Use Stokes, subtracting a constant coordinate covector on short
loops and using boundedness on longer ones. In \(t_i=\rho e^{\ii\vartheta}\),
\(s\mathcal A'(s)=\sum_i\int\dd\lambda_0(u_\vartheta,J_0u_\vartheta)
\,\dd\vartheta\), so use taming and Cauchy--Schwarz.
Thus \(s^{-\alpha}\mathcal A(s)\) is nondecreasing for
\(\alpha=1/C'\), giving \(\mathcal A(s)\le C s^\alpha\).

For \(\Delta_L<r<s_*/2\), integration with \(\dd s/s\) gives
some \(s\in[r,2r]\) with \(\sum_i\ell_i(s)\le C r^{\alpha/2}\).
If \(Y(D_L(s))\) reaches distance \(b>8\sum_i\ell_i(s)\) from zero,
it realizes all of \([0,b]\), hence a distance at least \(b/16\)
from both intervals of boundary distances. A target ball of radius
\(c b\) there, for uniformly small \(c>0\), misses both boundary
images and costs at least \(c' b^2\) in area. Indeed on concentric
subballs the area \(V\) and image level length \(l\) with multiplicity
satisfy \(V\le C l^2\) and \(V'\ge c l\) at regular radii by Stokes,
coarea and taming. A path to the boundary crosses each ball,
so \(V>0\); integrate as in Lemma~\ref{lem:oscillation}.
In either case \(\sup_{D_L(r)}\operatorname{dist}(Y,0)\le C r^{\alpha/2}\).
Thus \(Y\to0\) on compact sets in \(T/L\) off \(0,1\).
On \(0<|t_i|<s_*/2\) each subsequential limit satisfies
\(f(Y)=\lim p_i(t_i)\) and tends to zero at its center.
On a smaller disk its components are bounded holomorphic
functions in the ambient coordinates. The one-variable
removable singularity theorem extends each of them across
zero, with value zero.
\end{proof}

Choose a ball about zero inside the integrable chart. Take \(r>0\)
so small that all retained maps for sufficiently large \(L\)
send \(D_L(2r)\) into the concentric ball of one quarter the
radius. Independently, apply Lemma~\ref{lem:ambient} to the two
unary problems on their preliminary closed windows. Decrease
\(r\) so that \(2r\) lies below both unary radii and every unary
cap sends \(|t_i|\le2r\) into the same smaller ball. This follows
from the uniform derivative bounds and the fixed marked value.
The choice applies to every pair of unary caps before gluing.

Shrink the windows before choosing final levels so that every
zero of \(g\) lies in an integrable chart. Indeed,
for large \(L\), \(|t_i|\ge r\) gives \(|q_L|\ge c r^{m_i}\) by
the pole formula, so use Lemma~\ref{lem:windows}. For bounded
\(L\), \(P\) is close to one off the common marked \(x\)-disk
given by the derivative bound, since \(T\) is bounded there.

\subsection{No new radial boundary}
\begin{lem}\label{lem:binarybarrier}
For all sufficiently small positive \(\eps\), uniformly in
\(L>0\), no retained solution meets the outer cutoff.
\end{lem}
\begin{proof}
A maximum in the outer collar may be taken over the compact
base band supporting \(\dd\chi\). Else
\eqref{eq:radial} and the strong maximum principle propagate
it to that band: the mark and the asymptotic orbits are below
the collar. A collar component on which the maximum persists
cannot terminate at its lower radial boundary with that value.
The slope bound on the external ends excludes collar orbits.

Suppose such maxima occur for \(\eps\to0\).
For \(L\) in a compact subinterval, the band is on fixed
finite charts away from the poles. For \(L\to0\), \(P\) is
close to \(1\) near both poles and \(B_L\) is small there;
the band remains on the bounded part of the \(x\)-cap.
For \(L\to\infty\), the partial-fraction estimates confine
the band to two fixed annuli in the coordinates \(t_i\):
both arguments small make \(g\) small, and a large argument
makes it large. In every case Proposition~\ref{prop:binaryenergy}
gives a finite-chart limiting map attaining the maximum,
on a connected component containing the marked value zero,
possibly after the just-proved removable extension.
At slope zero it satisfies \(\Delta\log R\ge0\) throughout
the collar. Its maximum set there is open and closed in that
component, a contradiction. No convergence to a nondegenerate
orbit at zero slope is used. At each fixed small slope any
stationary Floer levels and the vertical pants also obey
\eqref{eq:radial} with nonnegative right hand side. They
cannot introduce a radial boundary. The nested-level argument
for small regularizers is the one in Lemma~\ref{lem:barrier}.
\end{proof}

These estimates concern solutions on the retained ball.
With positive slope and fixed nondegenerate stationary data,
the only escapes along the cylindrical ends are ordinary Floer
breaks. The other limits of the parameter are \(L=0,\infty\).

\subsection{Regularity before taking coefficient walls}\label{sec:windoworder}
We give the order of the choices. In particular we need neither
regularity of the scalar defect map at zero nor regularity
of every fixed \(L\)-slice.

\medskip\noindent\emph{The compact perturbations.}
Choose successive radial levels
\(R_a<R_b<R_c<R_d<R_*\) in the product shell, with all departures
from the prescribed radial data confined below \(R_a\).
On the preliminary closed windows, with the additional compact
regularizers zero, the maximum arguments of Lemmas~\ref{lem:barrier}
and~\ref{lem:binarybarrier} exclude a maximum at or above \(R_b\)
even for solutions retained up to \(R_*\). Now fix a sufficiently
small positive slope and its end data. Allow the additional regularizers below \(R_d\).
Sufficiently small ones keep the solutions below \(R_c\).

Indeed otherwise let them tend to zero at this fixed slope.
An excursion on a converging compact piece gives one for the
unperturbed problem. At collision the limits on such pieces
are a unary cap and the vertical pants, and at separation
they are two unary caps: Proposition~\ref{prop:binaryenergy}
also excludes excursions in the shrinking unforced region.
An excursion escaping those pieces along a stationary end or
neck gives a full cylinder by translation. The unperturbed
pants, cylinders and stationary orbits are excluded there by
\eqref{eq:radial} and the positive slope. This last assertion
must not be inferred for a detached vertical component at slope
zero. Use an intermediate margin between \(R_b\) and \(R_c\)
first for changes to the endpoint data and their extensions;
after fixing them repeat the argument for the later changes
on a compact \(L\)-interval.

On the unary caps vary a compact strip above the ramp in the
reference frame; on the vertical pants vary a compact interior
patch. These patches admit arbitrary local Hamiltonian tests
at every solution value by the margin just proved.
Section~\ref{sec:analyticinputs} and Proposition~\ref{prop:index}
give regularity with the coefficients free. Use the same
unary data whenever an order repeats. Even for identical
solutions the two map variables on a product are independent,
and matching a parametrized orbit is over a discrete set.

\medskip\noindent\emph{The two ends of the parameter interval.}
Use the estimates of Sections~\ref{sec:collision}
and~\ref{sec:split} and Appendix~\ref{sec:glue} first with
\emph{no} active coefficient rows. Those arguments require
regularity only of the limiting constituents. On a smaller
closed window there are \(0<L_-<L_+<\infty\) such that the
uncut fixed-\(L\) problems are regular for \(L\le L_-\) and
\(L\ge L_+\). Otherwise a sequence of nonregular solutions
would converge to a configuration of regular constituents,
possibly with further stationary breaks. The augmented
inverse and the converse convergence estimates there give
surjectivity at the nearby joined solutions. At separation
this applies to the reduced trace problem; the eliminated
interior equation is split onto at each finite \(L\).
The same reasoning applies to the factors on broken strata.
Freeze these two parameter regions.

\medskip\noindent\emph{The compact middle.}
On \([L_-,L_+]\) take two disjoint small end disks in the
coordinates \(1/q_L^{1/m_i}\), possible uniformly since
the poles are distinct and the coordinates have simple zeros.
A common high disk can be recut in the product coordinates
of \eqref{eq:seam}. Extend the velocities of the moving collars
at fixed end coordinate to a source vector field supported
in slightly larger disjoint patches and zero near the mark.
Its flow in \(L\) identifies the sources, exactly on the
smaller collars. Pull back the operators and bundle charts
first. Their coefficients are smooth on fixed Sobolev spaces;
we do not differentiate precomposition of arbitrary Sobolev
fields by a moving diffeomorphism.

Reserve one fixed compact strip on the first labeled high
end before the true stationary tail, farther out than all
previous compact changes on this interval. In the reference
frame multiply the Hamiltonian tests there by a smooth function
of \(L\) positive on \((L_-,L_+)\) and flat zero outside it.
This preserves the frozen data exactly. The test detects the
vertical cokernel at every interior parameter, regardless of
the size of this positive multiplier. Include \(L\) in the domain
of the derivative in Section~\ref{sec:analyticinputs}; the
resulting regular choice concerns the parameterized problem.

\medskip\noindent\emph{The walls.}
Finally consider \(W=(A Q_0,B Q_1,B Q_2)\) on the uncut
smooth strata in a smaller open window, including all broken
and limiting products. The tests are smooth by the fixed
Cauchy formulas. Inactive coordinates vanish on entire end
neighborhoods. On the limiting strata the remaining ones
are precisely the unary tests on the corresponding factors.
For each nonempty sublist
\(I\subset\{0,1,2\}\) remove from the positive level box the
inverse image under coordinate projection of the critical
values of \(W_I\) on each stratum. Include also each unary
space and its broken strata for the corresponding single
level, even when a product containing it is empty.
Each removed set has measure zero by Sard's theorem and
the product measure formula.
There are only countably many charts and orbit strings.
Choose \((r_0,r_1,r_2)\) outside this union with the final
closed cut strictly inside our windows.

The two input levels can and should be chosen independently
even if \(m=\ell\). For instance, if \(m=\ell=1\) and
\(\operatorname{mult}_0 f=2\), centering at infinity forces
\(g=O(T^{-2})\), hence \(P\) is constant. Since \(q_L=t_1+t_2\),
\(Q_1=Q_2=|P-1|^2\). The two input rows would be identical
wherever equal levels were simultaneously active. Distinct
cutoffs still compute the same unary map on cohomology by
Section~\ref{sec:compact}.

At an active list \(I\) the derivative of \(W_I\) on the
uncut kernel is onto. Use these independent rows among the
compact test coordinates in Appendix~\ref{sec:glue}. They
give one half-coordinate for each wall in addition to the
ordinary breaking coordinates. At a limiting product they
are on its cap factors; \eqref{eq:fixed-circle} gives the
required convergence on fixed charts. There is no assumed
differentiability across an infinite neck.

\section{When the poles coalesce}\label{sec:collision}

The main point at \(L=0\) is that a scalar function does not
have to be glued on an increasingly long cylinder. All its modes,
including the constant mode, are on a fixed filled disk. Only a
vertical Floer cylinder becomes long.

\subsection{The fixed disk}
Choose \(a>0\) so small that
\(D=\{|T|\le a\}\) and a slightly larger disk are in the high
region for all sufficiently small \(L\). Indeed both \(T\)
and \(T-L\) are small there and the numerator is close to one.
Use an ambient field on \(\PP^1\sm\operatorname{int}D\),
a scalar field \(h\) on the whole of \(D\), and a vertical
section on \(D\sm\{0,L\}\), matched by \eqref{eq:seam}. This
same description at \(L=0\) is exactly the unary cap of order
\(n\) with \(x=1/T\), except for the additional vertical piece
that will separate off. In particular the condition \(u(\infty)=0\)
is on the cap. On solutions \(h=P(T)\) on the disk; the Cauchy
observables of the first \(n\) coefficients give its entire
cutoff. Neither prescribing two independent limiting values
of \(h\) nor removing its variations is justified.

Use
\begin{equation}\label{eq:roots}
  x=1/T,\quad \xi=x(1-Lx)^{-\ell/n},\qquad
  Z=T/L,\quad w=1/Z=Lx,\quad L\xi=w(1-w)^{-\ell/n}.
\end{equation}
Use the branch at \(1\) in the powers. For small \(|Lx|\) the
derivative of \(\xi\) differs from one by \(O(|Lx|)\);
on a sufficiently small disk in \(Lx\) this gives an injective
holomorphic coordinate. In the respective charts
\[
     q_L=\xi^n=L^{-n}Q(Z),\qquad Q(Z)=\frac{1}{Z^m(Z-1)^\ell}.
\]
Take a large fixed circle \(|\xi|=c_0\) beyond the cap
transition and a small fixed circle \(|L\xi|=c_1\) on the
outgoing end of the \(Z\)-pants. Between them the vertical
equation is exactly the stationary equation of order \(n\).
Its cylindrical length, with period one, is
\begin{equation}\label{eq:length}
                    R_L=(2\pi)^{-1}\log(c_1/(c_0 L)).
\end{equation}
There is no twist because \(L>0\). Beyond the second circle
use the fixed vertical pants equation of the next subsection.
The factor \(L^{-n}\) in the scalar reference is positive real;
the high connection has no radial dependence. Use the exact
roots of \(Q\) on the true incoming ends. The angle of each
root is unchanged, but the translation of its cylindrical
coordinate is unbounded. Indeed put
\[
  s_i^Q=\frac{1}{2\pi}\log|Q^{1/m_i}|,\qquad
  s_i^q=\frac{1}{2\pi}\log|q_L^{1/m_i}|.
\]
Then \(s_i^Q=s_i^q+\frac{n}{2\pi m_i}\log L\). Measure the
origins of external levels from fixed pants collars in
\(s_i^Q\). Even a point on a fixed unbroken pants profile can
have \(s_i^q\to+\infty\). At finite lengths the change of
external positions is a shear by a function of \(R_L\), with
diagonal entries one. It changes no orientation. The actual
compactifying coordinates use distances in \(s_i^Q\), not
reciprocals of the drifting raw positions.

The scalar presents no additional matching condition on any
of these levels. Pass to a subsequence on which the bounded
polynomials \(P\) converge to \(P_*\). On compact pants charts
and on translates along their positive ends,
\(h=P(LZ)\to P_*(0)\). A translate escaping both anchors on
the central neck has \(|\xi|\to\infty\), \(L|\xi|\to0\);
by \eqref{eq:roots}, \(T=O(|\xi|^{-1})\) there. Thus the
same limit holds on this translate. Convergence on fixed
subcharts holds with derivatives by holomorphicity. The
constant need not be one, but it belongs to the single
filled disk and is not an independent unknown on any level.

On the compact collar between the transmission cut and the
stationary circle, interpolate the identification with the
unary domain using \(x\) at the seam and \(\xi\) at the
stationary edge, with a fixed smooth cutoff. This identification
and its inverse are \(O(L)\) from the identity in each fixed
smooth norm. Pull the differential operators, densities and
bundle frames back to the fixed collar. Their coefficients,
also on smooth reference fields, differ by \(O(L)\);
their linearizations differ as operators
\(W^{1,p}\to L^p\) by \(O(L)\).
The scalar disk remains in its own unchanged coordinate.
This reasoning is an estimate of differential operators on
fixed domains. Composition by a small translation would not
give a norm-small change of the identity on \(W^{1,p}\).

\subsection{Which pair of pants?}
Use the map \(\arg Q/(2\pi)\) on the \(Z\)-sphere. At
\(\infty,0,1\), respectively, choose the exact roots of \(Q\)
of orders \(n,m,\ell\) with leading terms
\[
                    1/Z,\qquad
                    e^{-\pi\ii\ell/m}/Z,\qquad 1/(Z-1).
\]
A positive real value of the root gives the marker. The
increment of the lifted argument of \(Q\) along the arc from
the output to the second input on \(Z>1\) is zero. For the
first input pass above \(1\), so the continuous argument of
\(Z-1\) approaches \(\pi\). Near \(0\) take a decreasing-radius
spiral ending on the actual first root ray, with limiting
lifted argument of \(Z\) equal to \(-\pi\ell/m\). The terminal
argument of \(Q\) is
\[
                      -m(-\pi\ell/m)-\ell\pi=0 .
\]
This is already the increment on any sufficiently far finite
marker collar since the argument is constant on the terminal
ray. The spiral permits the required number of turns without
self-intersection. Choose the arcs otherwise disjoint, separating
them near the common initial point. In the coordinate \(1/Z\)
the first arc is on the lower side of the second.

Here is why the computation fixes the product, not just the
orbits up to deck transformations. In the slit model of
\cite[Sec.~3.2, (3.15)--(3.20)]{Kr} the two paths from the outgoing
\(t=0\) marker to the lower and upper sides of the slit have
the same zero lifted increments. On the lower side the edge
\(t=-m\) is identified with \(0^-\) across the slit, without a
jump of the continuous lift. Match the oriented marked collars
and these arcs, extending across the disks obtained by cutting
along the arcs. The quotient of the two circle-valued maps now
has equal degree zero on all boundary circles. They generate
first homology, so the quotient admits a real logarithm.
Normalize it to vanish on the output collar. The two zero
increments make it vanish on both input collars as well.
Interpolate by the logarithm relative to the ends, deforming
the domain structure relative to its cylindrical collars.
Pulling the mapping torus and the closed slope form back along
this homotopy gives the ordinary continuation cobordism:
\eqref{eq:energy} bounds the energy and \eqref{eq:radial}
excludes an exterior maximum. It preserves the designated
orientation lines. Only the slit surface of that reference
is used. In a convention \((t,u)\sim(t+1,\varphi u)\)
one would write \(\varphi=\phi^{-1}\) for the geometric
holonomy convention here. The physical monodromy has not
been inverted. No triviality assertion about the action of
a deck transformation is needed.

\subsection{The boundary charts}
\begin{prop}\label{prop:collision}
The facets at \(L=0\) are the products
\[
                          \CC_x\times\Pants_{x;yz},
\]
over the order \(n\) orbits \(x\), with common faces at further
breaks on the intermediate cylinder. Evaluation on each product
is the order \(n\) unary evaluation on its first factor.
\end{prop}
\begin{proof}
By Proposition~\ref{prop:binaryenergy}, the ambient piece
converges smoothly on its compact charts. The filled holomorphic
disk has the same property by its polynomial bound, and the
seam lies in a fixed regular collar. The compact pants charts
converge vertically. On the remaining stationary cylinder
nondegeneracy and bounded energy give just the intervening
ordinary trajectory levels, with the fixed asymptotes at
each break. Thus the proposed limit lies in the displayed
products with breaks. Conversely the independently specified
pieces share only a vertical orbit. The reference equation on
the pants is independent of \(h\) on the \emph{entire} high disk.

For the gluing assertion we give the coupled estimate, as
the scalar and ambient operators separately need not be
surjective. Let \(D_C\) be the full unary operator with its
center constraint, filled disk, transmission relation and
vertical end, including transverse active coefficient equations.
Let \(D_P\) be the vertical pants operator. Augment both by
finite-dimensional rows \(\rho_C,\rho_P\) supported on compact
pieces, identifying their kernels with Euclidean spaces as
in Appendix~\ref{sec:glue}. Denote the two-sided inverses
by \(G_C,G_P\). Keep \(h\) unchanged in the approximate
solution. Use the new \(q_L\)-frame to match the seam exactly,
extending the resulting \(O(L)\) change over an ambient
collar. For the linearized identification, if \(M_L\) is the
transmission coordinate change from ambient to paired fields
in identified frames, take \(M_L^{-1}M_0\) at the seam.
Extend its difference from the identity by a cutoff over
that regular collar. This is \(O(L)\) from the identity in
fixed smooth norms. No splitting of the saturated row at
the mark is varied in this construction. Join only the
vertical ends in exponential charts about the matching orbit.
The residual is
\(O(L+e^{-c R_L})\) in \(L^p\), since the only nonstationary
changes are on fixed collars and the two tails have exponential
decay. Any fixed polynomial in \(R_L\) multiplying the latter
error is absorbed by decreasing \(c>0\).

Take smooth functions \(\alpha,\gamma\) on the neck with
\(\alpha^2+\gamma^2=1\), equal respectively to \(1,0\)
toward the cap and \(0,1\) toward the pants, changing on
the middle third with derivative \(O(1/R_L)\).
On the whole ambient piece and scalar disk they are \(1,0\).
In the fixed coordinates a candidate inverse on a right
side \(b\) and augmented values \(k_C,k_P\) is
\[
             \alpha G_C(\alpha b,k_C)
                   +\gamma G_P(\gamma b,k_P).
\]
Extend by zero only across regions where the relevant cutoff
vanishes identically. This field obeys the full linearized
matching condition: the seam lies entirely on the first piece.
In particular no scalar holomorphic field has been multiplied
by a neck cutoff. The middle coefficients differ from the
common limiting operator by \(O(e^{-cR_L})\). The commutator,
collar and tail estimates give a right inverse error bounded by
\[
                    C(R_L^{-1}+L+e^{-cR_L}).
\]
For a domain field \(a'\), apply the two fixed inverse estimates
to \(\alpha a'\) and \(\gamma a'\). With \(D_\#\) the joined
operator the result is
\[
\begin{split}
 \norm{a'}_{1,p}\le {}&
 C\big(\norm{D_\#a'}_p+|\rho_Ca'|+|\rho_Pa'|\big)\\
 &+C(R_L^{-1}+L+e^{-cR_L})\norm{a'}_{1,p}.
\end{split}
\]
Absorption and the Neumann series give a uniform two-sided
inverse. The possibly large derivative of \(q_L\) near a pole
does not enter this operator, since the vertical equation is
in the flat reference frame. These estimates also apply with
any subset of transverse coefficient rows.

The nonlinear estimates, uniqueness and exhaustion of these
charts, including corners with ordinary breaks, are proved in
Appendix~\ref{sec:glue}. With several intermediate levels the
independent lengths \(R_j\) add to \eqref{eq:length} up to the
fixed choices of compact origins. Equivalently
\(L=\mathrm{const}\cdot\prod_j e^{-2\pi R_j}\) for fixed
origins. An infinite length is a cut at the corresponding orbit;
a configuration with two cuts lies on both indicated closed
facets, not in two separate copies of the parameterized space.
There is no multiplicity attached to the number of possible
cuts.

For the determinant, include the two closing operators in the
same gluing as the intermediate neck
(Section~\ref{sec:simultaneous-determinants}). Closing the
positive ends of the pants first gives a plane of the closing
class at \(x\). Write \(D_C^\circ\) for the cap operator
before imposing any coefficient walls. Gluing this plane
to the cap uses the order
\[
  \det D_C^\circ\ot\det D_P\ot o_z\ot o_y
     \ \simeq\ \det D_C^\circ\ot o_x
\]
before adding the family parameter.
The scalar disk remains on the cap in both gluings. Thus the
fixed-domain orientation is the product orientation of the
two factors. The parameter sign is computed in
Section~\ref{sec:product}. Finally Cauchy evaluation at \(x=0\)
extends continuously and ignores the whole vertical piece.
\end{proof}

\section{When the poles separate}\label{sec:split}

At the other end of the family the two centers approach the
singular fiber. We use the smooth ambient space rather than
solving a matching equation in that fiber. There are two separate
questions: which sections occur at the boundary, and which jet
map on them realizes \(\star_{\rm rel}\)?

\subsection{A holomorphic matching equation}
Use the common radius \(r\) chosen after
Proposition~\ref{prop:binaryenergy} for both unary disks
and the central region. For sufficiently large \(L\) the set
\[
           D_L=\{T:|t_1|\le r,\ |t_2|\le r\}
\]
is an annulus containing the marked point. There
\(Y=\widehat\pi u\) is an ordinary holomorphic map with values in
a small ball in \(\C^N\), with \(Y(\infty)=0\).
The coordinates on the two exterior pieces are \(t_i\), with
\(|t_i|\ge r\) and a pole at infinity in that coordinate.
Write \(\mathcal H_r\) for the traces on \(|t|=r\) of
\(W^{1,p}\) holomorphic vector functions on \(|t|<r\) with
zero value at zero, using the trace norm \(W^{1-1/p,p}\).
Equivalently these are traces with strictly positive Fourier modes.
The projection to those modes is bounded. One way to see this
is to extend a trace by the bounded \(W^{1,p}\) extension operator
to the disk and apply the Cauchy--Green formula there. The
boundary Cauchy integral equals this extension minus the
Cauchy--Green operator on its \(\dbar\), which is bounded in
\(W^{1,p}\) by the plane Cauchy transform estimate on bounded
disks. Subtract the constant value. This also bounds the
holomorphic filling. The trace space is an algebra since \(p>2\).

\begin{lem}\label{lem:holgraph}
A pair of traces on the two circles is the trace of a centered
holomorphic \(\C^N\)-valued map if and only if, in the coordinates
of the circles, it has the form
\begin{equation}\label{eq:graph}
 a_i(t_i)+a_j(F_{ji,L}(t_i)),\qquad
 F_{ji,L}(t)=\frac{\epsilon_j}{b_i-b_j+\epsilon_i/t},
                         \quad j\ne i ,
\end{equation}
for \(a_1,a_2\) with traces in \(\mathcal H_r\). These functions
are unique and the map on \(D_L\) is
\[
                       a_1(t_1)+a_2(t_2).
\]
The second term in \eqref{eq:graph} has nonpositive Fourier
modes and operator norm \(O(|\epsilon_j|/L)\) on the indicated
trace spaces.
\end{lem}
\begin{proof}
The Cauchy formula for the complement of two disks expresses
\(Y\) as the sum of the two positive Laurent parts in the
inverted coordinates and the constant \(Y(\infty)\).
The trace statement follows by approximation or by the bounded
Cauchy operators just described. Substituting
\(T=b_i+\epsilon_i/t_i\) gives \eqref{eq:graph}.
Conversely that sum gives the required filling. The second
argument extends holomorphically to \(|t|\ge r\), including
\(t=\infty\), with values in \(|t_j|<r/2\) for large \(L\).
Consequently the positive part recovers \(a_i\) and proves
uniqueness. On the fixed circle the argument and its first
derivative are \(O(|\epsilon_j|/L)\). Interior Cauchy estimates
bound \(a_j'\) there by the original trace norm, and \(a_j(0)=0\).
The resulting \(C^1\) bound implies the asserted fractional
Sobolev bound. The same argument works for any fixed number
of derivatives of the argument on the circle.
\end{proof}

Thus the trace condition is a complex graph over two independent
centered holomorphic traces. It has no variable common constant.
In the notation of Section~\ref{sec:family} the graph perturbation
is \(O(\Delta_L)\) and depends smoothly in operator norm on
\(\tau=L^{-1/q_0}\) through zero. Indeed the powers in
\(\epsilon_i/L\) are integral in \(\tau\); expand each holomorphic
substitution in the convergent Taylor series on the smaller disk,
using the Cauchy bounds above.

\subsection{Surjectivity after eliminating the center}
\begin{prop}\label{prop:split}
The facet at \(L=\infty\) is the ordered product of the two
unary cap spaces \(\CC_y\times\CC_z\), with their independent
coefficient cutoffs and breaks. Its determinant comparison has
the product orientation, apart from the outward parameter sign.
\end{prop}
\begin{proof}
Start with any pair of unary caps, first with no trajectory
breaks. Their centered holomorphic restrictions \(a_i\) on
\(|t_i|\le 2r\) take values in the smaller ball chosen after
Proposition~\ref{prop:binaryenergy}. Hence \(a_1(t_1)+a_2(t_2)\)
lies in the integrable chart on \(D_L\) and on fixed collars
in the \(t_i\)-coordinates for all sufficiently large \(L\).
The same holds for nearby traces on \(D_L\) by the trace embedding
and the maximum principle. Conversely, for actual binary solutions
the estimate on \(D_L(2r)\) gives the chart on this whole region.
We can therefore eliminate the centered holomorphic equation by
Lemma~\ref{lem:holgraph}. At each \emph{finite} \(L\) this is
elimination of a complex split surjection. In fact choose an
affine chart of the sphere with its omitted point in one of the
deleted disks. Extend an \(L^p\) forcing by zero to the plane,
apply Cauchy--Green on the bounded region and subtract its value
at the mark. Extend the two traces of this solution to exterior
collars. This supplies a bounded splitting at that \(L\).
The inverse bound for this eliminated operation need not be
uniform in \(L\). The equation left on its kernel, with traces
\eqref{eq:graph}, is the one estimated uniformly.
At \(L=\infty\) the eliminated operations are the two analogous
centered disk equations. In each elimination a chosen right
inverse splits off a block mapping isomorphically to the
interior range. This block has trivial determinant; no
determinant of an infinite-dimensional space of holomorphic
traces is being taken.

The reduced unary operators on the exteriors are onto.
Given a right side there, including any active coefficient
equations, set the interior right side to zero and solve the
full unary problem by Proposition~\ref{prop:index} with the
regular choices of Section~\ref{sec:compact}. The interior field
then gives exactly a centered holomorphic trace. Conversely such
a trace has a unique filling. In particular the kernel is the
full unary kernel. This step retains the filled scalar field
near each positive pole and all the allowed coefficient
variations. It would not follow by assuming regularity of a
fixed scalar problem.

Use the bounded trace extension on the fixed exterior collars
to identify the graph \eqref{eq:graph} with the two independent
trace conditions. In these collars coordinates are ambient
linear ones, so one adds the extension of the remote term and
recovers the old trace by taking the positive part. The change
is the identity plus an operator of norm
\(O(\max_i|\epsilon_i|/L)\). On the exteriors the exact root
coordinate is
\[
        q_L^{1/m_i}
            =t_i\left(1+\frac{\epsilon_i}{(b_i-b_j)t_i}
                                         \right)^{-m_j/m_i}
\]
with the branch at one. Use the identity near the central cut
and this root on the stationary end, interpolating with a
fixed cutoff on the intervening annulus. This is a diffeomorphism
onto its image for large \(L\), since the change on the annulus
is small in \(C^1\).

Choose the compact data smoothly through \(\tau=0\) as follows.
On each fixed exterior use the unary data in the above coordinates
at zero. For positive \(\tau\) use the actual projection and its
clamp, transporting the compact perturbations in the regular
charts and using the same cutoffs. Keep the unforced equation
near the central cut and the prescribed stationary data on the
end. In a transition of compatible structures one can interpolate
the associated metrics and take the compatible structure by polar
decomposition. These operations are smooth through zero. Indeed
\(\epsilon_i/(b_i-b_j)\) is a constant times a positive integral
power of \(\tau\). On compact exterior annuli the root factor is
smooth near one, the scalar defects are expressed in the fixed
polar coordinates of Lemma~\ref{lem:windows}, and the logarithm
in the high gauge stays in its fixed branch. In the filled scalar
disks use their own coordinates and the smooth transitions on
the collars. As for \eqref{eq:roots}, pull back the differential
operators. Their coefficients and fixed derivatives vary smoothly,
as do the polar rows by \eqref{eq:fixed-circle}. This avoids any
claim of norm continuity of composition on a Sobolev space.

It follows that on these fixed spaces the reduced exterior
linearization is a small bounded perturbation of the direct sum
of the two reduced unary linearizations. Augment the latter
by compact rows identifying their kernels. The Neumann series
gives a uniformly bounded two-sided inverse after augmentation.
The nonlinear equations in these charts vary smoothly in
\(\tau\) through zero; the trace graph, polar coefficients and
regular reference frames have exactly the extensions just
described. The implicit function theorem gives a product collar.
Conversely every sequence converging to the given pair
eventually lies in this chart. The exterior traces converge,
projection to their positive parts is bounded, and the
holomorphic filling on \(D_L\) is unique.

If either exterior has trajectory breaks at \(\tau>0\), the
two retained cap exteriors, including the finite parts of
their arms, still form one coupled problem. Before any neck
cutoff, subtract the collar extensions of the remote terms,
recovered from the two positive trace parts. In the independent
trace coordinates the off-diagonal terms of the resulting
linearization are \(O(\Delta_L)\) on compact collars. They
are estimated as bounded operators, not commuted through
cutoffs on different arms. Only at \(\tau=0\) do the two
cap equations separate. Appendix~\ref{sec:glue} gives the
simultaneous estimate with the transverse coefficient rows
and the ordinary trajectory levels.

We check the orientation before imposing real coefficient
walls. Close with \(o_z,o_y\) in this order. Use the same
stabilizing columns on the closing operators throughout a
neighborhood of the limiting pair, as in
Section~\ref{sec:simultaneous-determinants}. Elimination of
the central holomorphic equation uses trace extensions on
compact collars disjoint from the closing regions. Hence it
commutes with closing. As in Proposition~\ref{prop:bridge}
one can scale the triangular off-diagonal entry to zero.
The eliminated block has the canonical orientation of an
isomorphism at each finite \(L\), and the two disk blocks
have that orientation at the limit. The orientation across
\(\tau=0\) can thus be compared entirely on the reduced
operators.

On the remaining closed problems use complex bundle
identifications which are the ambient ones along the trace
collars. The extension identifying the graph with the two
independent traces is complex linear. It gives a continuous
family of reduced domains through \(\tau=0\). For the resulting
closed operator \(D\) with domain and range complex structures
\(J_1,J_2\), deform linearly to
\[
                    \tfrac12(D-J_2 D J_1).
\]
The discarded part is of order zero on compact pieces before
the bounded graph identification, hence compact by Sobolev
embedding. Thus this is a Fredholm homotopy. The determinant
line over the rectangle of \(\tau\) and homotopy parameters
is oriented on the complex-linear edge. This orientation
continues to the whole rectangle, including the direct sum at
\(\tau=0\). In the order
\(\det D_{\CC_y}\ot\det D_{\CC_z}\ot o_z\ot o_y\)
the \(z\) pair contracts first, with no interchange of odd
lines. This proves the product orientation. At a further
break include the corresponding cut in the simultaneous
comparison, still using the independent trace coordinates
before applying any vertical cutoff. Real coefficient facets
then have their induced boundary orientations.

The parameter is one positive ray, not a punctured complex disk
with several choices of root. The maps are labeled and
parametrized, so there is neither a degree from the constant
central component nor a division by \(m,\ell\), or their product.
\end{proof}

\subsection{A relative homology prism}
The raw evaluation \eqref{eq:familieval} does not in general
converge at the separated limit. We keep the separation in
the \emph{evaluation} fixed while the separation in the
equation increases.

Fix a large \(L_0\). For \(L\ge L_0\), let \(a_i^L\) be the
functions of Lemma~\ref{lem:holgraph}. At \(L=\infty\) they
are the centered germs of the two unary solutions. Choose a
continuous function \(\sigma:[L_0,\infty]\to[0,1]\), equal
to one at \(L_0\) and zero at infinity. Put
\[
     c_i^L=j^{m_i}a_i^L+\sigma(L)\big(a_i^L-j^{m_i}a_i^L\big)
\]
and use the evaluation
\begin{equation}\label{eq:prism}
     \widetilde e_L=
          j^n_{1/T}\sum_{i=1}^2
                    c_i^L\left(\frac{\epsilon_i^{L_0}}{T-b_i^{L_0}}\right)
                        \qquad (L\ge L_0).
\end{equation}
Below \(L_0\) keep \eqref{eq:familieval}. The two formulas
agree at \(L_0\). In \eqref{eq:prism} the powers and pole
positions are fixed; the Cauchy bounds and the split charts
give continuity through \(L=\infty\), including at breaks.
There the formula is exactly \(\Psi_{L_0}\) of the two unary
jet evaluations.

\begin{lem}\label{lem:prism}
For all sufficiently large \(L_0\), the resulting continuous
evaluation on the compactified parameterized spaces sends every
coefficient wall into \(V_n\sm R_n\).
\end{lem}
\begin{proof}
For \(L\le L_0\) use Lemma~\ref{lem:windows}, including its
unary limit. For \(L\ge L_0\) we give estimates with the
two separations kept distinct. Let \(d_i^L\) be the vector of
coefficients of \(\pp_{b_i}(g-q_L)\), identified with a polynomial
in the positive powers of \(t\) through \(m_i\). Use
\(\Delta_\infty=0\) and the limiting unary defects at infinity.

On a fixed small circle in \(t=t_i\), the actual solution satisfies
\[
     g=f\big(a_i^L(t)+a_j^L(F_{ji,L}(t))\big),\qquad j\ne i .
\]
The remote summand is \(O(\Delta_L)\) by Lemma~\ref{lem:holgraph}.
Taking the strictly positive Laurent coefficients through \(m_i\)
and using the expansion of \(q_L\) in Lemma~\ref{lem:windows} gives
\begin{equation}\label{eq:true-defect}
   \big\|j^{m_i}(f\circ a_i^L)-t^{m_i}-d_i^L\big\|
                       \le C\Delta_L .
\end{equation}
The other pole's principal part has no positive modes here.
The constants are uniform on the compactified charts, including
breaks, by the Cauchy bounds on a common smaller disk. In
particular \eqref{eq:true-defect} is an estimate, not equality
of the two defect vectors at finite separation.

Now suppose the frozen evaluation \eqref{eq:prism} belongs
to \(R_n\). Write \(Y(T)=\sum_i c_i^L(t_i^{L_0})\) and
\(G=B_{L_0} f(Y)\). As in Lemma~\ref{lem:support},
\[
          G=1+\sum_i G_i(t_i^{L_0}),\qquad G_i(0)=0 ,
\]
where the functions \(G_i\) are uniformly bounded on smaller
disks. Indeed the germs \(c_i^L\) are uniformly bounded and
centered, independently of \(\sigma(L)\), so the two boundary
estimates in that proof use a common radius. On a still smaller
fixed circle \(t=t_i^{L_0}\), both remote terms in \(Y,G\) are
\(O(\Delta_{L_0})\), and
\(B_{L_0}=t^{-m_i}(1+O(\Delta_{L_0}))\). Hence
\[
       f(c_i^L(t))=t^{m_i}(1+G_i(t))+O(\Delta_{L_0}).
\]
Cauchy integration bounds
\(\|j^{m_i}(f\circ c_i^L)-t^{m_i}\|\) by \(C\Delta_{L_0}\).
The same bound holds with \(a_i^L\), since the jets agree
through \(m_i\). On a wall at least one \(i\) thus satisfies
\[
     0<\sqrt{r_i}=\|d_i^L\|
        \le C(\Delta_L+\Delta_{L_0})\le 2C\Delta_{L_0},
\]
by \eqref{eq:true-defect}. This is impossible for sufficiently
large \(L_0\), since the positive cutoffs were fixed first.
\end{proof}

The change of evaluation above therefore gives a relative chain
on the entire parameter interval. Its endpoint realizes
\(\star_{\rm rel}\) by \eqref{eq:fusion} on the chosen representatives.

\section{The product identity}\label{sec:product}

We finish the proof of Theorem~\ref{main} by taking the boundary
of the parameterized cap. A positive-dimensional factor cannot
simply be discarded from an arbitrary singular chain on a product.
We first arrange the chains to be products on the relevant faces.

\subsection{Orientations and all-dimensional faces}
Write \(f_{ay}\) for the chosen fundamental chain on the
compactified trajectory space \(\FF_{ay}\), \(p_{x;yz}\) for
the one on \(\Pants_{x;yz}\), and \(c_y\) for the unary cap
chain. In products on faces we suppress the pushforward by the
facet map. Put
\[
           \alpha_a=(-1)^{|a|+1},\qquad
                    \nu_{ay}=|a|-|y|-1=\dim\FF_{ay}.
\]
Here \(\nu_{ay}\) is a trajectory dimension, not a discrepancy.
The closing convention \eqref{eq:lines} gives, up to even
complex-oriented factors,
\[
 \det D_{\CC_x}=o_x^\vee,\qquad
 \det D_{\Pants_{x;yz}}=o_x\ot o_y^\vee\ot o_z^\vee .
\]
In the order \(\CC_x\times\Pants_{x;yz}\), the adjacent
\(o_x^\vee\ot o_x\) contract without an interchange. The result
is \(o_y^\vee\ot o_z^\vee\), the same order as for
\(\CC_y\times\CC_z\) at the separated end. This is also the
cochain convention of Section~\ref{sec:analyticinputs}.
Propositions~\ref{prop:collision} and~\ref{prop:split} compare
these contractions with the geometric orientations using the
same closing operators. The simultaneous comparison in
Section~\ref{sec:simultaneous-determinants} applies also with
the cuts on the exterior arms. We therefore obtain the ordered
exterior product of \eqref{eq:fusion} with no further sign
between the two ends.

With outward normal first and with the cylinder normalization
\(\alpha_a\) of Section~\ref{sec:floer}, the face formulas are
\begin{equation}\label{eq:signs}
\begin{aligned}
  \del f_{ay}&=\alpha_a\sum_b f_{ab}\times f_{by},\\
  \del c_y&=\sum_a c_a\times f_{ay},\\
  (-1)^{|x|}\del p_{x;yz}
      &=-\sum_a f_{xa}\times p_{a;yz}\\
      &\quad+\sum_a(-1)^{|z|\nu_{ay}}p_{x;az}\times f_{ay}
                +\sum_a(-1)^{|y|}p_{x;ya}\times f_{az}.
\end{aligned}
\end{equation}
All cap identities are relative to the coefficient walls.
The intermediate letters in each sum range over the corresponding
order.

Here is a sign check in arbitrary dimension. For two consecutive
cylinders order the translations by the negative piece and
then the positive piece. Total translation and outward
separation have negative determinant in that order: increasing
separation moves the two centers apart, whereas the generator
\(\del_s u\) moves a center toward negative \(s\). Moving the
second translation past the first unparametrized trajectory
contributes \((-1)^{\nu_{ab}}\). Removing total translation and
including the three normalizations gives
\((-1)^{\nu_{ab}+1}\alpha_a^2\alpha_b=\alpha_a\).
At a positive cap break the outward direction is minus the
translation of the trajectory. Moving it before the cap gives
\((-1)^{|a|+1}\), canceled by \(\alpha_a\).

At the first positive pants arm one first moves the parametrized
trajectory past the other input line, which gives
\((-1)^{|z|(|a|-|y|)}\). Moving the negative translation before
the pants gives \((-1)^{|x|+|a|+|z|+1}\); multiplying also by
\(\alpha_a\) gives \((-1)^{|x|+|z|\nu_{ay}}\).
At the second arm there is no first interchange, and the sign
is \((-1)^{|x|+|y|}\). At the negative output the translation
itself is outward and its normalization is \(\alpha_x\).
These are precisely \eqref{eq:signs}. The same computation
works on closed faces by taking their product orientations.
The boundaries of one-dimensional trajectory and pants spaces
in particular give the differential-square and cochain product
identities.

\subsection{The sum at the common cuts}
Use the coherent fundamental chains of Appendix~\ref{sec:thom}.
The endpoint chain at \(L=0\), oriented as a fixed-parameter
space, is
\[
                      e^0_{yz}=\sum_x c_x\times p_{x;yz}.
\]
Indeed the first contribution to its boundary is
\(\sum_{a,x} c_a\times f_{ax}\times p_{x;yz}\). Since
\(\dim\CC_x\equiv |x|\pmod2\), the negative-output term in
the last line of \eqref{eq:signs} is exactly the negative of
this sum, with the same three factors in the same order.
Thus all common walls from inserting an additional intermediate
trajectory cancel. This is a chain on the union of the closed
facets, not a choice of a preferred cut through a multilevel
configuration. The remaining boundary is
\begin{equation}\label{eq:external}
 \del e^0_{yz}=
   \sum_a(-1)^{|z|\nu_{ay}} e^0_{az}\times f_{ay}
        +\sum_a(-1)^{|y|} e^0_{ya}\times f_{az}.
\end{equation}
The chain \(e^\infty_{yz}=c_y\times c_z\) has the identical
rule: move \(f_{ay}\) past \(c_z\) in the first term and use
the product boundary sign in the second.

Orient \(\MM_{yz}\) by putting the increasing \(L\) parameter
first. The preceding identities show compatibility on all shared
corners, so a coherent fundamental chain \(b_{yz}\) on its
compactification has boundary, modulo the coefficient walls,
\begin{equation}\label{eq:familychain}
\begin{split}
 \del b_{yz}={}& e^\infty_{yz}-e^0_{yz}\\
     &-\sum_a(-1)^{|z|\nu_{ay}} b_{az}\times f_{ay}
        -\sum_a(-1)^{|y|} b_{ya}\times f_{az}.
\end{split}
\end{equation}
The last signs differ from \eqref{eq:external} because the
outward direction has crossed the parameter. At the separated
end the local coordinate \(L^{-1/q_0}\) decreases as \(L\)
increases, so the outward direction gives the displayed
positive endpoint sign.

\subsection{Evaluation and conclusion}
\begin{proof}[Proof of Theorem~\ref{main}]
Fix the two unary problems, their coefficient cutoffs and the
coherent chains in \eqref{eq:familychain}. For each generator
take the absolute lift given by its evaluated unary chain from
Section~\ref{sec:compact}. For Floer cocycles \(Y,Z\) of
degrees \(j,k\) put \(c=\widehat C_m^m(Y)\) and
\(c'=\widehat C_\ell^\ell(Z)\). Their boundaries are in the
respective jet complements. Choose \(L_0\) last, so that Lemma~\ref{lem:prism}
holds on the cap spaces and \eqref{eq:fusion} holds on this
finite list of chains. Apply \eqref{eq:prism} to
\eqref{eq:familychain}, leaving the evaluation unmodified for
\(L\le L_0\). For \(L\ge L_0\) the solution belongs to the
problem at \(L\), whereas the poles in the evaluation are those
at \(L_0\). Thus every coefficient wall goes to the relative
complement.

On an external face the trajectory factor is forgotten, including
on the part with modified evaluation. Each product cube with
a positive-dimensional trajectory factor therefore becomes
independent of at least one coordinate. It vanishes in the
normalized chains. The rigid terms remaining on the two arms
are the differential on the first argument and
\((-1)^{|y|}\) times that on the second. They cancel after summation
since \(dY=dZ=0\).

At \(L=0\) evaluation on \(\CC_x\times\Pants_{x;yz}\)
forgets the entire second factor. This uses the independent
reference equation, not just continuation equivalence of a
different pants equation for each polynomial. The same
normalization removes its positive-dimensional factors.
The rigid ones give exactly the signed count defining
\(\mu_{m,\ell}\). At \(L=\infty\), formula~\eqref{eq:prism}
gives exactly \(\Psi_{L_0}\) on the two unary evaluations.
Here the walls are controlled by Lemma~\ref{lem:prism}.
For a change of representatives in jet space we use instead
Lemma~\ref{lem:support}. Indeed, replacing \(c\) by
\(c+\del b+u\), with \(u\) supported in \(V_m\sm R_m\),
changes the product chain by
\[
  \del(b\times c')-(-1)^{\dim b}b\times\del c'+u\times c'.
\]
The last two terms have compact support missing \(R_m\times R_\ell\).
Increase \(L_0\) if necessary for this finite list and likewise
for a change in the second factor. The prisms in Section~\ref{sec:arcs}
identify the resulting classes at the different choices of \(L_0\).
We obtain
\[
  \left[C_n^n\big(\mu_{m,\ell}(Y,Z)\big)\right]
     =
  \left[(\Psi_{L_0})_\#
        \big(\widehat C_m^m(Y)\times\widehat C_\ell^\ell(Z)\big)\right]
        \quad\text{in }H_{2n-j-k}(V_n,V_n\sm R_n).
\]
Here \(m,\ell,n\) as superscripts denote jet orders. The right
side uses the indicated absolute chains, not a homomorphism
on the entire relative chain complex at \(L_0\).
Passing through \eqref{eq:AD} and using \eqref{eq:fusion} gives
\[
 C_n\bigl(\mu_{m,\ell}(Y,Z)\bigr)=C_m(Y)\star_{\rm rel}C_\ell(Z)
\]
on cohomology, independently of invertibility of the unary maps.

For clarity, associativity of these finite-slope pants operations
can also be seen on a four-punctured sphere. Choose the per-turn
slope so the sum of the three input slopes is below \(a_0\).
In either ordered joining of pants, the marked arcs from the
output to the three inputs concatenate with zero lifted
increments. Separate the common portions by parallel copies
in a thin neighborhood of the ordered tree, keeping the endpoints
fixed. This preserves the increments by homotopy and gives the
same order at the output in the two trees, since the gluings
match \(t\). Cutting along the arcs and extending across a disk
identifies the surfaces relative to the ends. The zero-increment argument
of Section~\ref{sec:collision} gives a homotopy of angular maps
relative to those ends. Use a parameter interval with the two
ordered stationary necks stretched at opposite ends, interpolating
the remaining compact data in between. The collar forms are
closed and \eqref{eq:energy} bounds the energy, with no
contribution on the stationary stretches. At each end the
index calculation of Lemma~\ref{lem:slopes} for a single neck
leaves two rigid pants and no intervening level in fixed-domain
index zero. Closing the three inputs in reverse order contracts
the intermediate line without permuting the external lines,
since the inserted pants have index zero. For an external break
at input \(j\) the sign of that lemma is
\(-(-1)^{|x|+\sum_{i<j}|y_i|}\), where \(x\) is the output and
\(y_i\) are the ordered inputs. Indeed the parametrized rigid
trajectory passes all later input lines before its translation
is removed. The output sign is unchanged. This gives the same
homotopy formula with the threefold tensor differential, proving
associativity on cohomology. Lemma~\ref{lem:slopes} identifies
the products at any two such small slopes.

It remains to put the comparisons for all pairs on the same
groups. Take the reference slopes \(\eps_k\) of
Proposition~\ref{prop:unfiltered}. For this pair choose \(\eps\)
below \(\eps_m,\eps_\ell,\eps_n\) and below the finitely many
joint thresholds for the comparison paths and the two-pole
problem. Set \(I_k=\Phi_k^{\eps,\eps_k}\) for \(k=m,\ell,n\).
Write \(C_k^{\rm ref}=C_k(\eps_k)\). For the product
\(\mu^\eps_{m,\ell}\) at the common per-turn slope set
\[
  \mu^{\rm ref}_{m,\ell}
       =I_n\mu^\eps_{m,\ell}(I_m^{-1}\ot I_\ell^{-1}).
\]
Two choices give the same map by comparison at a still smaller
common slope via Lemma~\ref{lem:slopes}. In particular the
three reference slopes need not themselves satisfy a pair-of-pants
slope inequality. By \eqref{eq:cap-continuation},
\(C_k^{\rm ref} I_k=C_k(\eps)\) for all three orders. Hence
\[
 C_n^{\rm ref}\mu^{\rm ref}_{m,\ell}
    =\star_{\rm rel}\circ(C_m^{\rm ref}\ot C_\ell^{\rm ref}).
\]
This holds also for \(m=\ell\), since the two coefficient
cutoffs give the same unary map. Each \(C_k^{\rm ref}\) was
fixed independently of every pair in which \(k\) occurs.

Now suppress the reference slopes and take classes \(Y,Z\) of degrees \(j,k\).
By \eqref{eq:fusion-sign},
\[
\begin{aligned}
 \widetilde C_n\bigl(\mu_{m,\ell}(Y,Z)\bigr)
   &=(-1)^{\binom{j+k}{2}}
           \bigl(C_m(Y)\star_{\rm rel}C_\ell(Z)\bigr)\\
   &=(-1)^{\binom j2+\binom k2}
           \bigl(C_m(Y)\star C_\ell(Z)\bigr)\\
   &=\widetilde C_m(Y)\star\widetilde C_\ell(Z).
\end{aligned}
\]
Theorem~\ref{thm:unary} makes every \(\widetilde C_m\) an isomorphism.
Invert their direct sum and send the scalar unit to the scalar unit.
This gives the isomorphism in the stated direction. No
identification of a full order-zero Floer group, or of an
operation with a rotating marker, enters the argument.
\end{proof}

\section{Applications to the Floer ring of iterates}\label{sec:applications}

We apply Theorem~\ref{main} to the ring of iterates. For each
\(m>0\) fix the reference group of
Section~\ref{sec:product} and write
\[
 \iota_m=(\widetilde C_m)^{-1}:\AH_m^*(f)\longrightarrow\SH_m^*(f),
 \qquad \iota_0(1)=1.
\]
We use the same \(\iota_m\) whenever order \(m\) occurs, whether as
input or as output. Theorem~\ref{main} gives the rule
\begin{equation}\label{eq:transport-mu}
 \mu_{m,\ell}(\iota_m a,\iota_\ell b)=\iota_{m+\ell}(a\star b).
\end{equation}
All the applications below concern the finite positive perturbation
and the markers of Sections~\ref{sec:floer} and~\ref{sec:collision}.

\subsection{Symmetry and adjacent orders}

For \(x\in\SH_m^j(f)\) and \(y\in\SH_\ell^k(f)\), applying
\(\widetilde C_{m+\ell}\) to both sides and using
\cite[Theorem~A]{Fusion} gives
\[
 \mu_{m,\ell}(x,y)=(-1)^{jk}\mu_{\ell,m}(y,x).
\]
For the corresponding result on closed Calabi--Yau or positively
monotone manifolds see \cite[Theorem~1.1]{Kr}. Here the comparison
uses the positive perturbation at the Milnor boundary.
For \(f=xy\), Example~\ref{ex:branches} and \eqref{eq:transport-mu}
give a square-zero positive-order ideal with \(m-1\) basis
elements in each of degrees \(1,2\) at order \(m>1\).

Write \(\SH^0(f)=\Q\cdot1\oplus I\), where
\(I=\bigoplus_{m>0}\SH_m^0(f)\). In this degree the family
\(f(\gamma(z))=b z^m+z^{m+1}\bmod z^{m+2}\) in
\cite[Sec.~12]{Fusion} gives maps
\[
 D_m^{\rm F}=\iota_m D_m\widetilde C_{m+1}:
       \SH_{m+1}^0(f)\longrightarrow\SH_m^0(f),\qquad m\ge1.
\]
These maps lower the iterate. The continuation maps of
Lemma~\ref{lem:slopes} vary the slope at a fixed iterate.
For \(x\in\SH_{k+1}^0(f)\), \(y\in\SH_\ell^0(f)\), \(k,\ell\ge1\),
the balancing identity of \cite[Theorem~G]{Fusion} gives
\[
 \begin{aligned}
 D^{\rm F}_{k+\ell}\mu_{k+1,\ell}(x,y)
  &=\iota_{k+\ell} D_{k+\ell}
       \big(\widetilde C_{k+1}x\star\widetilde C_\ell y\big)\\
  &=\mu_{k,\ell}(D^{\rm F}_k x,y).
 \end{aligned}
\]
Suppose \(f^{-1}(0)\) is normal with an isolated canonical
singularity. For the bound \(M\) of
\cite[Theorem~12.1]{Fusion},
\(D_m^{\rm F}\) is an isomorphism for \(m\ge M\). By
\eqref{eq:transport-mu} and \cite[Corollary~13.3]{Fusion},
\[
 \left(\bigoplus_{m\ge M}\SH_m^0(f)\right) I=0,\qquad
 \SH^0(f)\text{ is finitely generated over }\Q
        \ \Longleftrightarrow\ \SH_M^0(f)=0 .
\]
Indeed, if the stable group is nonzero, \(I/I^2\) contains the
whole summand of each order \(n>2(M-1)\) with \(n\ge M\).
In the other case only finitely many finite-dimensional summands
remain. These assertions concern the subalgebra in cochain degree zero.

\subsection{Leading fibers and degree-zero products}

Let \(g\) be the first nonzero homogeneous part of \(f\), of degree
\(e\ge2\). Put \(F=\{g=1\}\) and \(\Delta=N-e\).
In \(R_{ea}\), jets of source order at least \(a\) form a closed
subset \(F\times\C^{N(ea-a)}\). Restriction followed by integration
over the affine factor defines \(\rho_a\) as in \cite[(11.1)]{Fusion}.
For every \(a\ge1\) set
\[
 \rho_a^{\rm F}=\rho_a\widetilde C_{ea}:
 \SH_{ea}^j(f)\longrightarrow H_c^{2a\Delta+j}(F;\Q).
\]
By \eqref{eq:transport-mu} and \cite[Proposition~11.1]{Fusion}
these maps satisfy
\[
 \rho_{a+c}^{\rm F}\mu_{ea,ec}(x,y)
   =\rho_a^{\rm F}(x)\smile\rho_c^{\rm F}(y).
\]
In particular, this formula computes the leading coefficient of
the product even when the target restriction has a kernel.

Now suppose \(g\) defines a smooth projective hypersurface. By
\cite[Theorem~14.1]{Fusion}, \(I=0\) for \(\Delta\le0\).
Suppose now that \(\Delta>0\) and put \(b=d/(2\Delta)\).
If \(b\) is not integral, \(I^2=0\). For \(b\in\Z_{>0}\), only
the pair of orders \((eb,eb)\) contributes, with normalization
\[
 \rho_b^{\rm F}:\SH_{eb}^0(f)\xrightarrow{\ \sim\ }H_c^d(F;\Q),
 \qquad
 \int_F\rho_{2b}^{\rm F}(\tau^{\rm F})=1,\quad
 \tau^{\rm F}\in\ker D_{2eb-1}^{\rm F}.
\]
The two conditions determine \(\tau^{\rm F}\) uniquely by the
same theorem. For \(x,y\in\SH_{eb}^0(f)\), \eqref{eq:transport-mu}
therefore gives an equality in the full order-\(2eb\) group
\begin{equation}\label{eq:floer-leading}
 \mu_{eb,eb}(x,y)=
 \left(\int_F\rho_b^{\rm F}(x)\smile\rho_b^{\rm F}(y)\right)\tau^{\rm F}.
\end{equation}

\begin{ex}[The quadratic surface]\label{ex:quadratic-floer}
Let \(f=x_1^2+x_2^2+x_3^2\). By
\cite[Example~15.5]{Fusion} the positive-order
summands of \(\SH^0(f)\) are one-dimensional at order \(2\) and
every order \(m\ge4\), and vanish at orders \(1,3\).
Take \(v\) with \(\rho_1^{\rm F}(v)\) the compactly supported dual
of the real sphere in \(F\), and set \(u_4=\tau^{\rm F}\).
The sphere has self-intersection \(-2\), so
\[
                    \mu_{2,2}(v,v)=-2u_4 .
\]
In cochain degree zero every other pair of positive orders has
zero product. Thus \(I^2\) is one-dimensional and \(I/I^2\)
has a line in every order \(m\ge5\).
\end{ex}

\begin{ex}[An ordinary cubic in five variables]\label{ex:cubic-floer}
Let \(g\) be a cubic in five variables defining a smooth hypersurface
\(X\subset\PP^4\), and allow arbitrary higher-order terms in \(f\).
Here \(d=4\), \(\Delta=2\), \(b=1\). By
\cite[Example~15.6]{Fusion},
\(\dim H_c^4(F;\Q)=32\) and its intersection form has rank \(22\).
The full degree-zero dimensions are
\[
 \begin{array}{c|cccc}
 m&1,2&3&4,5&\ge6\\ \hline
 \dim\SH_m^0(f)&0&32&10&11 .
 \end{array}
\]
Indeed, in \cite[(14.4)]{Fusion} the open
strata contribute \(H^{4a-1}(L;\Q)\) for \(3a<m\), with \(L\)
the circle bundle over \(X\) of the tautological line.
The Gysin sequence gives \(H^3(L;\Q)\simeq H^3(X;\Q)\) of
dimension ten, since \(H^1(X)=0\) and the hyperplane class maps
\(H^2(X)\) isomorphically to \(H^4(X)\) by cup product.
Also \(H^7(L;\Q)=\Q\), and the higher groups vanish. The terminal
contributions are \(H_c^4(F)\) at \(m=3\) and \(H_c^8(F)\) at \(m=6\).
Hence at order six the transported localization sequence is
\[
 0\longrightarrow H^3(L;\Q)\longrightarrow\SH_6^0(f)
 \xrightarrow{\ \rho_2^{\rm F}\ }H_c^8(F;\Q)\longrightarrow0.
\]
By \eqref{eq:floer-leading} the entire image of \(\mu_{3,3}\)
in degree zero lies on the line \(\Q\tau^{\rm F}=\ker D_5^{\rm F}\).
Its scalar pairing has a ten-dimensional radical, and all other
positive-order products in this degree vanish.
\end{ex}

\subsection{Products beyond degree zero}

\begin{ex}[The plane cusp]\label{ex:full-cusp}
Take \(f(x,y)=y^2-x^3\), the germ of Example~\ref{ex:cusp} in
coordinates \((y,-x)\). Here \(d=1\) and \(\SH^0(f)=\Q\).
To compute the full ring, put \(F=\{Y^2-X^3=1\}\).
Choose a pair \(\alpha,\beta\in H_c^1(F;\Q)\) with
\(\int_F\alpha\smile\beta=1\) and use the orientation traces
of \cite[Example~16.1]{Fusion}.
For each arc class \(a\) in that example write
\(\hat a=\iota_m(a)\), where \(m\) is its order. This gives
the following basis of the positive-order part of \(\SH^*(f)\).
\[
\begin{array}{c|c|c|c}
\text{classes}&\text{indices}&m&j\\ \hline
 \hat\alpha_k,\hat\beta_k &k\ge1&6k&2k+1\\
 \hat\tau_k&k\ge1&6k&2k+2\\
 \hat p_{k,\varepsilon}& k\ge0,\ \varepsilon=\pm1&6k+2&2k+2\\
 \hat q_{k,\zeta}&k\ge0,\ \zeta^3=-1&6k+3&2k+2\\
 \hat r_{k,\varepsilon}& k\ge0,\ \varepsilon=\pm1&6k+4&2k+2\\
 \hat u_{k,m}&k\ge1,\ m>6k&m&2k+1\\
 \hat t_{k,m}&k\ge1,\ m>6k&m&2k+2
\end{array}
\]
The labels \(\zeta\) index three components over \(\C\).
All the classes have rational coefficients. Use juxtaposition
for the pair-of-pants product. On the odd periodic classes we get
\[
 \hat\alpha_k\hat\beta_\ell=\hat\tau_{k+\ell},\qquad
 \hat\beta_k\hat\alpha_\ell=-\hat\tau_{k+\ell}
 \qquad(k,\ell\ge1).
\]
For \(k,\ell\ge0\), put \(K=k+\ell+1\). The other products are
\begin{equation}\label{eq:cusp-floer-table}
 \begin{aligned}
 \hat p_{k,\varepsilon}\hat r_{\ell,\eta}
       &=\delta_{\varepsilon,\eta}\hat\tau_K,&
 \hat q_{k,\zeta}\hat q_{\ell,\xi}
       &=\delta_{\zeta,\xi}\hat\tau_K,\\
 \hat q_{k,\zeta}\hat r_{\ell,\varepsilon}
       &=\hat t_{K,6K+1},&
 \hat r_{k,\varepsilon}\hat r_{\ell,\varepsilon}
       &=\hat p_{K,\varepsilon},\\
 \hat r_{k,\varepsilon}\hat r_{\ell,-\varepsilon}
       &=3\hat t_{K,6K+2}.
 \end{aligned}
\end{equation}
These identities and graded commutativity give all nonzero
products of positive-order basis elements. In particular every \(\hat\tau_k,\hat u_{k,m}\)
and \(\hat t_{k,m}\) annihilates the positive-order ideal.

For the coefficients \(1\) and \(3\) one can see the effect
of the normalization directly. In the two-pole calculation of
\cite[Sec.~16.3]{Fusion}, with separation \(L>0\), the numerator
coefficients \(C,D\) for a \(q,r\) pair satisfy \(C^3=D^2=L^{-1}\).
The input labels select a unique pair of roots. For an \(r,r\) pair
of opposite signs the equations in \cite[(16.8)]{Fusion} reduce
to \(D=-2\varepsilon/L\) and \(C^3=4/L^2\).
All three roots are simple and contribute with the complex
orientation. Applying \eqref{eq:transport-mu} sends the two
trace classes to \(\hat t_{K,6K+1}\) and \(\hat t_{K,6K+2}\)
with exactly these multiplicities. At order \(8\), for instance,
\[
 \hat r_{0,+1}^2=\hat p_{1,+1},\qquad
 \hat r_{0,-1}^2=\hat p_{1,-1},\qquad
 \hat r_{0,+1}\hat r_{0,-1}=3\hat t_{1,8}.
\]
All three outputs have the same bidegree \((8,4)\). The single
map \(\iota_8\) selects their three lines and their scales
simultaneously. The numbers in \eqref{eq:cusp-floer-table}
are structure constants in this transported cohomology basis.
An interpretation in terms of particular fixed-point generators
would additionally require identifying their images under the caps.
\end{ex}

\begin{rem}
The unrestricted cusp example in \cite[Example~16.2]{Fusion}
uses invariants of source monodromy and the rotation of the
leading coefficient. Relating that construction to Floer theory
would require an equivariant comparison and an operation with
moving markers. The distinction between cyclic symmetry of an
iterate and a circle action on twisted loops is explained in
\cite[Remark~4.3]{SeidelII}.
\end{rem}

\appendix
\section{Charts at nondegenerate Floer breaks}\label{sec:glue}

We give the analytic details behind the use of closed product
faces. In these charts every long Floer cylinder is vertical
with a fixed nondegenerate orbit. At the collision all scalar
variables on a common disk stay with the cap. At the separated
end the changing central annulus has already been eliminated
by \eqref{eq:graph}. No linear estimate at a degenerate
asymptote or a singular target is involved.

\subsection{The full-cylinder estimate}
In a unitary frame along an orbit \(x\), the limiting operator
is \(\del_s+A_x\) where \(A_x=J_0\del_t+B_t\) is the negative
action Hessian, self-adjoint on \(L^2(S^1)\) with domain
\(W^{1,2}(S^1)\). Its resolvent is compact by the circle
elliptic estimate and compact embedding. Nondegeneracy says
\(0\notin\operatorname{Spec}(A_x)\). Write \(\gamma>0\) for
the distance from zero to this spectrum. For \(2<p<\infty\)
one has a bounded inverse
\[
 (\del_s+A_x)^{-1}:L^p(\R\times S^1)\longrightarrow
                              W^{1,p}(\R\times S^1).
\]
Indeed in \(L^2\) expand in orthonormal eigenvectors and solve
each scalar equation \((\del_s+\lambda)v=b\) by integration
from \(-\infty\) for \(\lambda>0\), from \(+\infty\) for
\(\lambda<0\), using the decaying exponential kernel.
The norm of \(v\) is bounded by \(\gamma^{-1}\norm b_2\);
the time derivative and \(A_x\) norms are bounded by the data
norm by the Fourier transform in \(s\). The circle estimate
also controls \(\del_t\).

For general \(p>2\), split a right side into the restrictions
\(b_j\) on unit slabs. For each piece \(\norm{b_j}_2\le\norm{b_j}_p\).
The two spectral semigroups give on slab \(k\) the \(L^2\)
solution bound \(C e^{-c|j-k|}\norm{b_j}_p\) for \(0<c<\gamma\).
For neighboring slabs use simply the global \(L^2\) estimate.
Apply a local \(W^{1,2}\) elliptic estimate on slightly enlarged
slabs, then the two-dimensional embedding into \(L^p\), then
the \(W^{1,p}\) elliptic estimate. The same bound follows in
\(W^{1,p}\) with a different constant. Discrete convolution
proves the claim. Projecting a kernel element onto any eigenvector
gives a scalar homogeneous solution in \(L^p(\R)\), necessarily
zero. This proves injectivity. None of the constants is needed
uniformly as the slope or the physical radius tends to zero.

For example, the exponential convergence used in the construction
can be deduced from the same spectral gap. After smooth convergence
to \(x\) on translated slabs as in Section~\ref{sec:analyticinputs},
write \(u=\exp_x\xi\). In a small neighborhood, invertibility
of \(A_x\) on a circle and Taylor expansion give
\[
  \norm{\xi(s,\cdot)}_{W^{1,2}(S^1)}
       \le C\norm{u_s(s,\cdot)}_{L^2(S^1)},\qquad
  |\AAc(u(s,\cdot))-\AAc(x)|
       \le C\norm{\xi(s,\cdot)}_{W^{1,2}(S^1)}^2.
\]
The error in the first linearization is bounded by
\(C\sup|\xi|\norm{\xi}_{W^{1,2}}\) and is absorbed.
By \eqref{eq:action}, \(E(s)=\AAc(x)-\AAc(u(s,\cdot))\)
on a positive tail satisfies \(E(s)\le-C E'(s)\).
Thus the tail energy decays exponentially. The negative tail
works with the opposite integration interval. Local elliptic
estimates on translates give decay of all derivatives.
Equivalently one can iterate the cutoff estimate in
Section~\ref{sec:analyticinputs}.

\subsection{Origins and compact test coordinates}
We use the compactification by convergence on compact pieces,
allowing translations of nonconstant trajectory levels and no
extra rotation of a marker. For each such level choose a smooth
function \(\chi_0\ge0\) of integral one supported in a small
interval, and the function
\[
    \AAc_{\chi_0}(u,\tau)
       =\int\chi_0(\sigma-\tau)\AAc(u(\sigma,\cdot))\,\dd\sigma .
\]
At a fixed shift this is a smooth functional in \(W^{1,p}\)
on a compact slab: the first angular derivative is integrated
over the slab, not traced on a single circle. On solutions
\[
     \del_\tau\AAc_{\chi_0}(u,\tau)
        =\int\chi_0(\sigma-\tau)|u_\sigma|^2\,\dd\sigma\,\dd t>0
\]
by the action identity and unique continuation, since a
stationary open slab would make the whole level stationary.
Choose the origin so this action value is strictly between the
limiting actions and is not any of the finitely many orbit
actions. Two successive stationary levels have disjoint open
action intervals. On a nearby solution the selected value
therefore determines a unique shift on that stationary arm.
We do not seek the slice through a nonstationary transition.
On a group consisting only of trajectories remove one common
translation by fixing one of its origins.

Take the parametrized linearization of each constituent before
slicing. For a regular constituent \(v\) with operator \(D_v\)
choose a finite collection of compactly supported rows
\(L_v\) identifying \(\ker D_v\) with a Euclidean space.
Use pairings with smooth compactly supported test sections
and linear functionals on any finite-dimensional parameter
summands. Together these separate the kernel by distributional
duality. Choose a basis of its dual from their restrictions,
retaining any prescribed independent rows. For section pairings
in the split chart the two fixed exteriors suffice, since a
variation vanishing there has zero holomorphic filling.
Include the action row on a nonconstant trajectory. At a
transverse coefficient cutoff include the active values as
coordinates, or their equations in \(D_v\) and then choose the
other rows. Do not count the same row twice. At a regular
parameterized core include its finite parameters in the domain;
we do not assume that projection to the parameter is a
submersion. At a degenerating end the joining lengths are held
fixed in the operator estimate. Then
\[
                         (D_v,L_v)
\]
is bijective with bounded inverse: solve \(D_v\) first, then
adjust in its kernel. The corresponding nonlinear test
functions, in local exponential charts, give coordinates on
each constituent's nearby solutions. All are on compact pieces
or compactly supported parts of a cylinder, including the
Cauchy observables in the filled disks.

\subsection{Several lengths}
For a fixed broken solution let \(T_e\) be the large lengths
between consecutive origins, using fixed origins on a
distinguished surface and the slices above on translated
levels. Adjust by fixed additive constants for the collars.
An ordinary external break supplies one such length. For a
stationary neck joining two distinguished components with
intervening cylinders use the independent intervals on either
side of every cylinder. Their total length is prescribed by
the parameter of the original family; conversely that parameter
is recovered from the sum. In the collision problem it is
\eqref{eq:length}. At a continuation stretch one component
is the continuation surface with its fixed, possibly
nonstationary, transition and its position prescribed by the
stretch. Only stationary nonconstant levels get translation
slices.

For instance if the central neck at collision carries \(k\)
nonconstant levels with origins \(0<\sigma_1<\cdots<\sigma_k<R_L\)
measured from the cap, take \(\sigma_0=0\), \(\sigma_{k+1}=R_L\) for
this calculation and set \(T_j=\sigma_{j+1}-\sigma_j\). Then
\[
    R_L=\sum_{j=0}^k T_j,\qquad
    L=\frac{c_1}{c_0}\exp\left(-2\pi\sum_{j=0}^k T_j\right).
\]
There are \(k+1\) central cuts, even for \(k=0\).
At finite lengths the Jacobian of
\((T_0,\ldots,T_k)\mapsto(L,\sigma_1,\ldots,\sigma_k)\) is
\((-1)^{k+1}2\pi L\), by the partial-sum formula. The external
origins in \(s_i^Q\) of Section~\ref{sec:collision} are
independent of this sum and of one another. No ratio of
central and external lengths is prescribed.

For nearby prescribed component coordinates take the corresponding
regular solutions and join the decaying tails by smooth cutoffs
in exponential charts about the intervening orbits, leaving
the test slabs unchanged. Use fixed charts on the compact
pieces; in the two-pole problems make the compact coordinate
changes of Sections~\ref{sec:collision} and~\ref{sec:split}
before joining the cylinders. In the collision case these
changes also make the transmission constraint exact.
Write \(b_0\) for the size of the compact changes:
zero in an ordinary fixed problem, \(O(L)\) at collision, and
\(o(1)\) as \(\tau\to0\) at separation. In the last case
include both the \(O(\Delta_L)\) trace and coefficient changes
and the convergence error of the other compact data. The
equation and prescribed test values have total error at most
\[
                            C\big(b_0+\sum_e e^{-c T_e}\big).
\]
Indeed the compact changes occur on fixed pieces, while every
intervening end in the identified coordinates has the
\emph{exact} stationary equation. On the joining strips use
exponential convergence of the two tails, uniformly on the
chosen small neighborhoods by the full-cylinder gap and a
common initial strip. The error on untouched slabs is zero.
An error merely of size \(O(b_0)\) per unit length on an entire
neck would cost \(O(b_0 T_e^{1/p})\) and would not suffice.
At separation the estimate is in the reduced coordinates,
not a norm on the central annulus.

Here is the simultaneous inverse estimate. Write
\(A_v=(D_v,L_v)\), \(G_v=A_v^{-1}\) and \(A_{\mathbf T}\)
for the augmented derivative on the joined problem.
Choose a partition \(\sum_v\chi_v^2=1\) on the overlapping
ends, using sine and cosine on the middle third of each neck
with derivatives \(O(T_e^{-1})\). Denote restriction to a
constituent with its cutoff by \(S_v\) on the domain and
\(R_v\) on the range. Let \(S_v^+,R_v^+\) denote the reverse
insertions with the same cutoff in the inverse frames.
Extend by zero only across open regions where the cutoff
vanishes. Each compact test and finite parameter is assigned
to its own piece. Keep the whole scalar disk and its range
on the cap at collision, cutting only the independent
vertical block. At separation first use the independent
trace coordinates of Proposition~\ref{prop:split}.
Thus on the identified spaces
\[
             \sum_v S_v^+S_v=1,\qquad \sum_v R_v^+R_v=1 .
\]
Put \(\delta_{\mathbf T}=b_0+\sum_e(T_e^{-1}+e^{-c T_e})\).
In the domain and range norms above,
\[
   \|A_{\mathbf T}S_v^+-R_v^+A_v\|
       +\|R_v A_{\mathbf T}-A_v S_v\|\le C\delta_{\mathbf T}.
\]
Indeed the first-order commutator costs \(O(T_e^{-1})\),
and the operator coefficients on the overlaps differ from
the common asymptotic ones by \(O(e^{-cT_e})\). The compact
changes cost \(O(b_0)\), including the cross terms of the
trace graph by its bounded collar extension. There is no
cutoff derivative on a test or a transmission seam. These
are \(W^{1,p}\to L^p\) estimates with the indicated finite
rows; they never differentiate a translated \(L^p\) right side.

For \(B_{\mathbf T}=\sum_v S_v^+G_vR_v\) the two errors are
\[
\begin{aligned}
 A_{\mathbf T}B_{\mathbf T}-1
    &=\sum_v (A_{\mathbf T}S_v^+-R_v^+A_v)G_vR_v,\\
 B_{\mathbf T}A_{\mathbf T}-1
    &=\sum_v S_v^+G_v(R_v A_{\mathbf T}-A_v S_v).
\end{aligned}
\]
Both have norm at most \(C\delta_{\mathbf T}\).
The Neumann series gives a bounded two-sided inverse for
small \(b_0\) and large lengths, independent of all their
ratios. The same calculation holds on every group left by
a partial break, summing only over its finite lengths.

For the nonlinear step the Sobolev bound into \(C^0\) is
uniform by translated unit patches and the fixed compact
pieces. In matched charts the nonlinear Taylor remainder
satisfies, on a small ball,
\[
 \norm{N(a)-N(b)}_p
       \le C\big(\norm a_{1,p}+\norm b_{1,p}\big)\norm{a-b}_{1,p}.
\]
For the first-order terms use a supremum bound for one factor
and the \(L^p\) bound for the other. Derivatives of the
background field enter only through uniform local supremum
bounds, never through the growing \(L^p\) norm of an orbit
derivative over a long cylinder. Compact rows satisfy the
same estimate in finite-dimensional norm. The inverse and
contraction argument now give a unique small correction for
all sufficiently large lengths and small coordinates. In
particular the correction is bounded by a fixed multiple of
the preceding equation error. At finite lengths the usual
implicit function theorem on fixed identified domains gives
smooth dependence locally. The augmentation identifies kernels with the corresponding
ordered test coordinates. We explain how the orientation in
these coordinates sees the length directions.

On an unsliced trajectory choose the complementary test
differentials to annihilate \(\del_s u\), by subtracting multiples
of the action row. The action row on \(\del_s u\) is strictly
positive. For a finite long neck let \(b\) be the location of the
trajectory origin in a fixed stationary coordinate. The tests
are applied to the translated field \(u(s+b,t)\). Increasing
\(b\) while keeping the test values fixed therefore gives
\emph{minus} the rows of \(\del_s u\) on that piece and zero on
the other fixed pieces, in the kernel coordinates before slicing.
This follows by differentiating the tests on their compact
slabs; the fields are smooth there. Their derivatives converge
to the derivatives on the limiting slabs, so the indicated
sign is unchanged for long finite necks. Thus replacing position
coordinates by differences of neighboring positions, and removing
one common translation when appropriate, gives the signs used
in Section~\ref{sec:product}. For a family put the parameter
direction first in the determinant of the parameterized operator.
This convention does not require the fixed-parameter operator
to be onto: stabilize the latter by a finite-dimensional
supplement to its image. Its stabilized kernel then extends
by the parameter line, and removing the common supplement
gives the claimed determinant order. These checks at the
interiors of facets determine their boundary orientations;
no derivative at infinite length is involved.

\subsection{Real determinants and simultaneous closing}
\label{sec:simultaneous-determinants}

We prove the orientation comparison used in \eqref{eq:lines}.
The issue is to compare two procedures. One can glue along
a breaking orbit and then close the remaining ends, or first
close the positive ends of the outer piece and use the resulting
operator to close the inner piece. We use a single set of
coordinates on stabilized kernels for both procedures. The
argument concerns orientation lines, so comparisons of real
determinants are understood up to positive factors.

\smallskip
\noindent\emph{Stabilization.}
For each constituent, including a closing plane, write
\(D_v:X_v\to Y_v\) for the operator before slicing. Choose a
finite-dimensional oriented real space \(E_v\) and a map
\(J_v^{\rm st}:E_v\to Y_v\) such that
\[
    D_v^{\rm st}(\xi,e)=D_v\xi+J_v^{\rm st}e
\]
is onto. Smooth compactly supported range vectors, together
with the finite target coordinates if present, suffice by
density and finite codimension. Take \(E_v\) even-dimensional
by adjoining a zero column if necessary. Write \(K_v=\ker
D_v^{\rm st}\). The sequence
\[
 0\longrightarrow\ker D_v\longrightarrow K_v
 \longrightarrow E_v\longrightarrow\operatorname{coker}D_v
 \longrightarrow0
\]
gives the convention
\(\det D_v\ot\det E_v\simeq\det K_v\).
Take compact rows \(L_v\) giving coordinates on \(K_v\),
allowing linear tests on \(E_v\) itself. These rows are added
\emph{after} making the operator onto.

\smallskip
\noindent\emph{Comparison on the joined kernel.}
Keep the lengths fixed and use all the columns, each on its
own piece. The two-sided estimate above applies to
\((D_v^{\rm st},L_v)\). Indeed the new columns and rows are
supported where the corresponding cutoff is one and their
finite variables are kept on that piece. Closing planes have
the prescribed limiting operator on their ends. At collision
we keep the entire filled scalar problem on the cap. At
separation we work on the reduced domains after the bounded
graph change of \eqref{eq:graph}. Thus the same error bound
\(C\delta_{\mathbf T}\) applies. It tends to zero also for
the derivative at the corrected solution by the nonlinear
estimate above. For long necks the joined stabilized operator
is onto, and the combined rows identify its kernel with the
ordered sum of the \(K_v\) in their row coordinates. Taking
top exterior powers and canceling the even determinants
\(\det E_v\) gives
\[
                \det D_{\mathbf T}\simeq
                         \bigotimes_v\det D_v
\]
in the chosen order of the pieces. Interchanging two pieces
gives the sign \((-1)^{\ind D_v\,\ind D_w}\).

Here are the independence checks. With row values fixed, cut
off a tuple of vectors in the \(K_v\) and insert them on
the joined surface. The equation error tends to zero by the
commutator estimate, and the row values are unchanged. The
augmented inverse corrects this error by a vector tending to
zero. Apply this to a basis of the direct sum of the \(K_v\).
In the limit a second list of rows on the corrected basis
therefore gives the change-of-basis matrix on the constituents. Its sign is
the same on both sides.

For two choices of columns use the abstract direct sum
\(E\oplus E'\) with both maps into the target, even if their
images overlap. Projection to the last summand gives
\[
 0\longrightarrow K_E\longrightarrow K_{E\oplus E'}
   \longrightarrow E'\longrightarrow0
\]
by surjectivity with the first choice alone. This is true on
the constituents and on the joined problem. Taking these
projection coordinates among the rows recovers the first
comparison by cancellation. Reversing the two even blocks
recovers the second with the same sign. The construction is
continuous in families since a surjective stabilization and
its kernel coordinates work on a neighborhood. This also
gives local trivializations for the determinant when the
original cokernel jumps.

\smallskip
\noindent\emph{Several cuts.}
Use disjoint joining collars on all edges, including the
capping edges. For any group of constituents joined first,
the rows inherited from its members identify its stabilized
kernel with the same ordered coordinates, by the estimate
on that group. At the second gluing use these very rows on
the group. Composition gives exactly the simultaneous row
identification on the final kernel. One may form the joined
linear operator using the same cutoffs in both orders. Changes
from this model to the actual derivative are small bounded
perturbations in the augmented estimate, so interpolation
preserves the comparison. The same holds for small changes
of the joining data. Increasing any subset of the long
lengths keeps the estimate, with no restriction on ratios.
Thus the comparison on a partial break is the product of
the comparisons on the groups it leaves. Reordering the
factors uses just their index parities.

\smallskip
\noindent\emph{The closing class.}
Gluing negative closing planes to the positive ends of an
ordinary cylinder or pants leaves a plane with a negative
end. The relative first Chern numbers add because the same
residue frames are used on both sides of each cut. The
resulting plane has relative first Chern number zero, so
it can be used as the closing plane of the remaining orbit.
Indeed the determinant winding classifies the clutching loop
in \(U(d)\), and \(\pi_2(U(d))=0\) gives uniqueness of a
bundle identification up to homotopy relative to the end.
Both facts follow by induction from
\(U(j-1)\to U(j)\to S^{2j-1}\), starting with \(U(1)\).
Identify the ends by the prescribed markers and use the same
unitary frame at both occurrences of a matching orbit. We
may cut a decaying coefficient difference to zero far out on
the end by a small operator homotopy. With symbol and
end fixed the lower-order terms form an affine space. One
can vary the domain complex structure through compatible
structures fixed on the collar. These homotopies transport
the orientation line to the chosen \(o_x\). Equivalently,
for independence of the identification of the plane, glue
a common auxiliary plane to its remaining end. On the closed
surface the complex orientation described below is natural
under the pulled-back bundle and domain identifications.
Canceling the common auxiliary line gives the same transport.
This argument uses the simultaneous comparison above with
one more cut.

For the fully closed operator \(D\), including the matched
problems of Remark~\ref{rem:orientation}, let \(J_1,J_2\)
denote the complex structures on domain and range of the
operator. Deform \(D\) linearly to
\[
                        D^{\C}=\tfrac12(D-J_2 D J_1).
\]
Its symbol is unchanged. The difference is compact by the
compact inclusion of \(W^{1,p}\) into \(L^p\) on the closed
pieces. Complex transmission and point constraints are
preserved, and composing the compact difference with a
bounded complex change of trace coordinates keeps it compact.
Transport the complex orientation of \(\det D^{\C}\) back
along this path. This is continuous also when kernel dimensions
vary, by stabilization. We make this deformation only after
full closure. In particular a closing operator of odd index
keeps its real orientation line. In a family, real parameter
directions are placed first as above and wall orientations
are induced by outward normals. The compatibility for several
cuts then applies with these same real factors in both
orders.

\subsection{Partial breaks, uniqueness and topology}\label{sec:broken-topology}
We specify the topology before using gluing to give it corner
charts. Fix the end data in each comparison. In particular there
are only finitely many orbit labels and orbit actions on each
stationary arm.

\medskip\noindent\emph{The spaces and their convergence.}
Keep the parametrized pieces, including their markers. We call
these the anchored pieces. Each continuation transition has its
own fixed origin, even for a solution stationary on that piece.
Along a stationary arm allow a finite ordered string of
nonconstant trajectories modulo translation, with matching
orbits. Include also the case of the trajectory space itself,
with no anchor. Trivial cylinders give no additional entries.
At a stretched end take the distinguished pieces on both sides
with a string between them, possibly empty. In particular at
collision there is a cut even for the empty string. All arms
remain labeled, including the two inputs when \(m=\ell\).

Broken convergence means convergence of the compactified family
parameter and smooth convergence on compact subsets in the
indicated coordinates, on the anchors and after shifts on the
trajectory levels. Successive pieces in the limit have origins
separating to infinite distance, counting the distance across
an existing cut as infinite. The list includes every nonconstant
limit on translates escaping the indicated origins. No rotation
is allowed. Every sequence has a subsequence converging in this
sense, by the compactness estimates for the corresponding
problem and extraction on the stationary arms. Indeed each
additional nonconstant level strictly increases the action
among the finite set of orbit actions. For sequences already
broken, first fix the types of their finitely many cuts and
labels on a subsequence, then apply extraction on each component.
The coefficient inequalities are closed under these limits.

Here are explicit countably many coordinates for this convergence.
Record the compactified parameter itself. Cover its interval
by parameter charts, using fixed domains on the finite part.
Near collision use the cap with its entire filled scalar disk,
the \(Z\)-pants and the stationary interval of length \(R_L\)
from \eqref{eq:length}. Measure the external collars in
\(s_i^Q\). Near separation use the two fixed exteriors and
their filled scalar disks. Record the actual fields in the
identified compact charts; the positive parts of their traces
determine the eliminated filling by Lemma~\ref{lem:holgraph}.
At fixed finite separation the filling depends continuously
on these restrictions by the Cauchy formula. At the limit one
recovers the two centered fillings in their respective charts.
Use the analogous fixed charts on the two sides of a
continuation stretch. Choose the end charts with the finite
stationary intervals there longer than six. With no varying
parameter use just the given fixed charts.

\begin{enumerate}
\item Record the restrictions on a compact exhaustion of each
anchored piece, using the \(C^j\) metrics for all integers
\(j\ge0\), separately on the matched charts. Include the
attached stationary strips of every positive integral length
\(r\) for which they are defined, starting from either end of
an interval joining two anchors.
\item Fix one mollifier as above with support in \((-1,1)\).
On each labeled stationary arm use each rational value \(a\)
outside its orbit-action list. Center the field where
\(\AAc_{\chi_0}=a\). For each integer \(r\ge2\) record the
translated field on \([-r,r]\times S^1\) if this slab is
available on the stationary piece. Record with it the two
distances from its center to the ends of that piece, in
\([0,\infty]\), using infinity toward a break or puncture.
The center is unique when it exists. Indeed the action is
strictly increasing on a nonstationary piece, and the open
ranges on consecutive pieces are disjoint. A stationary
piece has an excluded value.
\item Weight a strip observation by
\(\max(0,\min(1,b-r))\), where \(b\) is the available length
from the anchor or the smaller of the two distances in the
centered test. An absent observation has weight zero. Give
the other restrictions weight one, and multiply all weights
in a parameter chart by a continuous cutoff supported there,
using finitely many charts with positive regions covering the
interval. For a bounded metric \(d_0\le1\) on the data of
one test, use the metric
\[
       |w-w'|+\min(w,w')d_0(v,v')
\]
on the weighted observations \((w,v)\), identifying all data
of weight zero. The triangle inequality follows from that of
\(d_0\) and its bound by one.
\end{enumerate}

These coordinates separate configurations. The anchored
restrictions recover the full anchored fields, since at finite
length the strips from the two sides overlap. Each detached
level contains a rational value as above in its open action
interval. The increasing slabs there recover it up to translation.
The action intervals order the levels and the fields determine
their actual limiting orbits, even if different orbits have equal
action. Each coordinate takes values in a separable metric
space, by separability of \(C^j\) on compact domains in local
frames. Thus the product induces a second countable metric
topology on the configurations.

Broken convergence gives convergence in this topology. At a
positive-weight limiting test the center converges by strict
increase across the chosen value and compact convergence.
If a centered observation missing or of weight zero in the
limit persisted with weight bounded below, pass to a subsequence
of its centers. A center at bounded distance from an anchor or
a listed level gives the corresponding limiting test by compact
convergence, including the indicated distances. A center escaping
all these pieces would give a stationary limit by completeness
of the list, impossible at \(a\). The weights give continuity
also when a slab reaches the edge of a collar.

Conversely, for a sequence converging in the metric, every
subsequence has a further broken limit by extraction. That limit
has the prescribed coordinates, hence is the given configuration.
Explicitly, choose one of the rational centers on each of its
detached levels. On every fixed slab the corresponding translates
converge, since the limiting test has positive weight there.
Their distances from the anchors and from one another tend to
infinity; bounded separation on one arm would identify two limiting
profiles up to translation. Any omitted
nonconstant limit would persist on a further extracted subsequence.
This proves the claimed equivalence. In particular the spaces
are compact Hausdorff and metrizable, independently of the
construction of the corner charts.

\medskip\noindent\emph{The local model.}
Allow any subset of the joining lengths \(T_e\) to be infinite.
At such a tuple solve the augmented problem on each group
separated by the infinite edges. Use the limiting compact data
when the relevant total length is infinite. For a group of
trajectories alone remove one common translation. The simultaneous
estimates above apply on each remaining group. Take open boxes
in the component coordinates and half-intervals at zero in
\(1/T_e\), using zero for infinite length. At separation include
also the half-coordinate \(\tau\). An active transverse inequality
gives a further half-coordinate by using the difference between
its cutoff and its test value as one of the compact rows.
At an ordinary parameter endpoint the regularity of the
endpoint problem, with all active rows, allows one to include
the inward parameter itself among the coordinates. Indeed
its derivative can be prescribed by solving the remaining
linearized equations with the onto endpoint operator. No such
submersion is needed in the interior.
Shrink the boxes and increase the lower length bounds so that
all corrections have norm at most \(\rho/2\) in a common
uniqueness ball of radius \(\rho\). This is possible for all
groupings, of which there are only finitely many.

For collision, finite central intervals determine \(L\) by their
sum when there is no central cut. With any central cut, \(L=0\).
The cap group keeps the scalar disk and the coefficient wall,
and the pants group keeps the finite initial portions of both
external arms. At the opposite end the exteriors remain coupled
for \(\tau>0\), separating at \(\tau=0\) with their own coefficient
walls. For \(k\) intermediate trajectories and \(p_1,p_2\)
external ones, the collision stratum thus has codimension
\(k+1+p_1+p_2\) before walls. At separation the codimension is
\(1+p_1+p_2\). The same interval description holds on a single
continuation stretch. For the simultaneous stretch in
Lemma~\ref{lem:slopes} only the low-dimensional end described
there is used. It has one common stretch parameter.

\medskip\noindent\emph{Continuity, inverse and exhaustion.}
For a sequence of gluing parameters tending to a partially
infinite tuple, take a broken limit of the solutions. The middle
of a diverging neck stays in an isolating neighborhood of its
orbit, by the uniform supremum bound on the correction, with
\(\rho\) chosen small. An additional level there would have this
orbit at both ends, contradicting strict increase of action.
On each finite group the limit solves its actual equations,
including the prescribed test values. Compact exhaustion gives
the same bound \(\rho/2\) on its correction to the group
pregluing. At separation use the reduced exterior norm here;
the trace change and its fixed collar extension converge in
that norm. Uniqueness identifies the groupwise solutions. Thus
the map is continuous for every way of sending lengths to
infinity.

The prescribed action slices recover the trajectory origins.
Their differences and distances to the fixed anchors recover
the lengths, with an infinite length at a cut. The remaining
tests recover the component coordinates. This proves injectivity.
For exhaustion take a sequence of solutions converging to a
configuration in the chart. The same origins and tests are
defined for the nearby solutions and give convergent coordinates
by compact convergence and strict increase at the slices.
A cut between neighboring pieces is read as infinite distance;
if the pieces are joined, their distances converge to the
specified finite value or diverge at the limiting cut. No extra
cut can occur after passing to a sufficiently small neighborhood,
since any additional nonconstant trajectory survives extraction
by the strict action gap. A cut with no intervening trajectory
between two anchors is detected by the family parameter.

To apply uniqueness we need convergence in the inverse-function
norm on any residual long interval. After removing sufficiently
long fixed tails of its adjacent limiting pieces, the middle is
uniformly close to the matching orbit. Otherwise a translated
subsequence at a point of departure from an isolating neighborhood
would give a further level. Use disjoint neighborhoods of the
finitely many orbits for this first-exit argument. Write \(w\)
for the difference field in the orbit chart and use a cutoff
\(\beta\) equal to one except on two end strips of width one,
vanishing outside the interval. The full-cylinder estimate gives
\[
   \norm{\beta w}_{1,p}
       \le C\sup|w|\,\norm{\beta w}_{1,p}
             +C\norm{w}_{W^{1,p}(\text{two strips})}.
\]
Indeed the equation has remainder bounded by
\(C|w|(|w|+|\dd w|)\). Substitute
\(\beta\,\dd w=\dd(\beta w)-w\,\dd\beta\) and absorb the first
term of the estimate. The second is arbitrarily small by first
putting the strips far down the limiting tails and then using
compact convergence. On a true half-end use a second cutoff
arbitrarily far out and let it escape for each solution. The
preglued tails satisfy the same smallness by exponential decay.

Include the intervals of finite limiting length in the compact
exhaustion first. On those groups the limiting correction is
already bounded by \(\rho/2\). The estimates on the remaining
tails therefore put the nearby solutions strictly inside the
uniqueness ball at the recovered coordinates. They coincide
with the glued solutions. Since the spaces are metric, this
sequence argument proves local exhaustion and continuity of
the inverse, also at partial breaks. In particular transition
maps are homeomorphisms on the overlaps. No derivative at
infinite length enters this argument.

For a prescribed cut the face map concatenates the labeled
strings. It is continuous by broken convergence and injective
since the cut orbit cannot recur along the same stationary
arm. Compactness makes it an embedding. The same description
applies to several cuts and to the specified products at the
parameter ends. Their intersections are obtained by retaining
all the indicated cuts, with no choice of their order. A
transverse coefficient wall in the middle needs only the
local half-coordinate above. The product descriptions concern
the cutting faces and the prescribed parameter faces.

\section{Coherent chains and intersection with a jet stratum}\label{sec:thom}

The preceding compactifications have topological collars and
smooth interiors. We explain why this suffices for the two
uses of fundamental chains: taking the product boundary and
passing to a Thom isomorphism on the unary quotient. Only
the second use involves intersection.

\subsection{The chain convention}\label{sec:chain-convention}
Start with singular cubical chains over \(\Q\), with boundary
\(\sum_i(-1)^{i-1}(\del_{i,1}-\del_{i,0})\), normalized by
discarding cubes independent of any variable. Take the further
quotient in which precomposing by a permutation or reversal
of coordinates multiplies a cube by the orientation sign.
Ordered exterior products are now strictly associative, and
swapping factors gives the Koszul sign. The homology is the
ordinary homology of normalized cubical chains. Indeed the
average \(A\) over signed cube symmetries with the orientation
character preserves degeneracies, commutes with the boundary
by its face formula, and identifies its image with this quotient.
The projection \(A\) is naturally homotopic to the identity
before taking the further quotient.

For detail, construct the homotopy \(H\) by induction, zero
on vertices. For the identity cube \(I^a\) in positive degree
the chain
\[
                    (1-A-H\del)[I^a]
\]
is a cycle by induction. Fill it by the straight cone in the
model cube about its center, with cone coordinate first. A
coordinate deletion sends the cycle to zero in normalized
chains: it sends the identity cube to a degeneracy and commutes
with the natural operations already defined. It commutes with
the cone because it sends center to center, and the cone on a
degenerate cube is degenerate. Thus the filling pushed forward
by each singular cube defines a natural homotopy on normalized
chains. The same proof applies to equal-grid subdivision, which
commutes with the boundary by cancellation of internal faces.
The homotopies stay within the image of the original cube.
Projecting the subdivision homotopy after the averaging
section gives the corresponding homotopy on the quotient.
These assertions therefore hold for pairs and for subcomplexes
of cubes small for an open cover. The inclusion of small
chains is a quasi-isomorphism by subdivision of finite chains.
An equal grid in each variable commutes strictly with exterior
products.

For cap products use the symmetric diagonal on an interval,
\[
 \Delta I=\tfrac12\big(([0]+[1])\ot I+I\ot([0]+[1])\big),
                      \qquad \Delta[v]=[v]\ot[v].
\]
Take its signed tensor power and place all first factors before
all second ones. It is a chain map, since
\(\del\Delta I=[1]\ot[1]-[0]\ot[0]\), and descends under
symmetries and degeneracies. A deleted variable degenerates at
least one factor in every term. Before the orientation quotient
this diagonal is homotopic to the usual interval diagonal
\([0]\ot I+I\ot[1]\) and its tensor powers: the difference
on \(I\) is \(\del(I\ot I/2)\), with the homotopy zero on
vertices. Tensor the homotopy one coordinate at a time.
It still preserves degeneracies and the same support.
Since the quotient induces an isomorphism on homology, the
result computes the ordinary cup and cap products. We require
no strict coassociativity.

Use a cocycle in the first slot of the diagonal. For a normalized
cochain \(\theta\) of even degree one has
\begin{equation}\label{eq:capcross}
   (\pr_1^*\theta)\frown(a\times b)
                        =(\theta\frown a)\times b .
\end{equation}
Any free coordinate from \(b\) in the first slot vanishes
there by normalization after projection. The surviving averaged
vertices of \(b\) have total coefficient one and their degree
is zero. This proves \eqref{eq:capcross} on the stated chains.

\subsection{Fundamental chains with fixed product boundaries}
We explain why interior point tests on the facets suffice,
including when some facets will be discarded. Let \(X\) be one
of the compactifications of Appendix~\ref{sec:glue}, of dimension
\(a>0\), and \(W\) its union of coefficient walls, possibly empty.
By Section~\ref{sec:broken-topology}
the closed nonwall face maps are product embeddings. Recall
that the arms remain labeled even for equal orders, and the
two sides of a prescribed continuation piece are distinct.

For \(1\le k\le a+1\) set
\[
  B_k=W\cup
  \{x\in X:x\text{ lies on at least }k
                   \text{ facets other than coefficient walls}\}.
\]
Thus \(B_1=\del X\) and \(B_{a+1}=W\). In corner coordinates
these closed sets are locally finite unions of coordinate
faces. They are compact metrizable absolute neighborhood
retracts, by the local polyhedral charts and
\cite[Theorem~3.2]{Hanner}. For \(1\le k\le a\), the inclusion
\(B_{k+1}\subset B_k\) is a cofibration. Indeed take a neighborhood retraction onto
\(B_{k+1}\). On a smaller neighborhood it is homotopic to
the inclusion as a map to \(B_k\), fixing \(B_{k+1}\): extend
the two end maps and the constant homotopy on \(B_{k+1}\) by
the neighborhood extension property, and shrink using compactness
of the interval. Multiply the homotopy time by a cutoff supported
in this smaller neighborhood and equal to one near \(B_{k+1}\).
This gives a deformation on \(B_k\) fixing \(B_{k+1}\) and
sending a neighborhood into it at time one, the neighborhood
deformation criterion for a closed cofibration in a metric space.

The closed \(k\)-fold intersections \(F\) of the indicated
nonwall facets are disjoint off their boundaries, and
\(F\cap B_{k+1}=\del F\). Collapsing \(B_{k+1}\) in \(B_k\)
therefore gives the finite pointed wedge of \(F/\del F\):
the natural bijection is a homeomorphism by compactness.
For an empty collapsed set use a disjoint base point.
The same cofibration argument applies to \(\del F\subset F\).
Consequently
\[
  H_j(B_k,B_{k+1})=\bigoplus_F H_j(F,\del F)=0
                                       \qquad (j>a-k).
\]
Here each \(F\) is a compact manifold with corners of dimension
\(a-k\). The exact sequences of the triples with \(W\) give
\(H_a(\del X,W)=0\) and an injection
\[
       H_{a-1}(\del X,W)\hookrightarrow
       \bigoplus_{F\ \mathrm{nonwall\ facet}} H_{a-1}(F,\del F).
\]

Now choose chains by induction on dimension, beginning with
oriented points. In dimension \(a\) take the signed sum of the
already chosen products on the closed facets other than walls.
This is a cycle on the boundary relative to \(W\).
Indeed every codimension-two face not in \(W\) occurs twice
in opposite orientations; the products agree as chains by
associativity and the signed permutation relations.
Equations~\eqref{eq:signs}--\eqref{eq:familychain} verify the
signs for independent arms as well as for consecutive breaks.
The injection just proved shows that this sum represents the
boundary fundamental class: test at one interior point of each
oriented nonwall facet component.

Take any representative of the fundamental class relative
to the boundary. Its boundary differs from the desired one
by a boundary on the boundary, modulo walls. Subtract the
corresponding chain supported on the boundary. This gives the
prescribed boundary literally in the chains relative to walls.
Equivalently this is the boundary map of the triple consisting
of the space, its boundary and the wall union. One may include
the walls throughout the induction instead. At the collision,
the union of facets is taken with the common walls canceled,
as in \eqref{eq:external}. All chains are finite since the
spaces and their faces are compact and there are finitely
many of them for the fixed data.

We record independence for the unary chains, since the same
order may have different representatives in different product
comparisons. Let \(f,c\) and \(f',c'\) be two coherent choices.
There are chains of one higher dimension satisfying
\begin{align*}
 \del h_{ay}
   &=f'_{ay}-f_{ay}
       -\alpha_a\sum_b\big(h_{ab}\times f_{by}
                     +(-1)^{\nu_{ab}} f'_{ab}\times h_{by}\big),\\
 \del h_y
   &=c'_y-c_y
         -\sum_a\big(h_a\times f_{ay}
                       +(-1)^{|a|} c'_a\times h_{ay}\big).
\end{align*}
The second equation is relative to walls. Construct the
trajectory chains first, then the cap chains, inductively in
dimension in each case. The right sides are cycles by
\eqref{eq:signs} and the product boundary identity; in the
first equation use
\(\alpha_a=(-1)^{\nu_{ab}+1}\alpha_b\).
Their top relative classes modulo the entire boundary are zero
because the two choices have the same fundamental class and
the extra terms are on the boundary. They thus bound absolutely,
respectively modulo the walls: the top homology of the boundary
in the dimension of the whole space, also relative to its wall
union, is zero. Under evaluation all \(h_{ay}\) factors have
positive dimension and disappear. The second formula gives
the required chain homotopy. This includes independence of the
common grid and of the choices on lower faces.

\subsection{A neighborhood observation}
We will need an elementary fact about a pair \(N'\subset M'\)
of compact metrizable topological manifolds with corners, such
that \(N'\) is closed, \(\del N'=N'\cap\del M'\), and the
inclusion is smooth between the interiors. We assume an
embedded submanifold inclusion on the interiors. For every
neighborhood \(W\) of \(N'\) in \(M'\) there is a smaller open
one \(W'\) with a retraction of pairs
\[
      r:(W',W'\cap\del M')\longrightarrow (N',\del N')
\]
such that the inclusion of \(W'\) in \(W\) is homotopic in
\(W\) to the retraction followed by inclusion. The homotopy
itself need not respect the boundaries. One can prescribe
normal-coordinate projection near finitely many chosen
interior points of \(N'\), with no other inverse images of
those points outside the chosen boxes in \(W'\).

To see this, use the elementary absolute neighborhood retract
property for metrizable manifolds, their boundaries and open
subsets. It follows from their local Euclidean or orthant
charts and the local criterion for metrizable absolute
neighborhood retracts \cite[Theorem~3.2]{Hanner}. Retract a relative neighborhood of
\(\del N'\) in \(\del M'\) onto \(\del N'\), and restrict to
a smaller closed neighborhood there. Glue this map to the
identity on \(N'\) and to normal projection on small disjoint
closed product boxes about the chosen points, all in the
interior. The maps agree on the intersections. Since \(N'\)
is an absolute neighborhood retract the resulting map on
the closed union extends to a neighborhood. Shrink about
\(N'\) so that the boundary portion is in the prescribed
closed boundary neighborhood. Remove the unwanted inverse
images of each chosen point off the interior of its box;
these are relatively closed and disjoint from \(N'\).
Finally specify the constant homotopy on \(N'\times[0,1]\)
and the inclusion and the included retraction at the two
ends of the current neighborhood times \([0,1]\).
By the same extension property for \(W\), extend from this
closed union to a neighborhood, and shrink the original
source once more using compactness of the interval. This proves
the observation. For empty boundary or an empty inverse image
the corresponding neighborhood conditions are omitted.

\subsection{Local tests for the Thom class}\label{sec:thom-map}
Fix a weight and abbreviate \(U=U_{v_i}\), \(S=S_i\),
\(q=2c_i\). Take a tubular neighborhood \(B\) of the closed
smooth submanifold \(S\subset U\), of variable radius if needed,
with projection \(P:B\to S\). Fix a relative cubical cocycle
\(\theta\) for its complex Thom class in \(H^q(U,U\sm S)\).
On chains small for \(\{B,U\sm S\}\) the map
\[
                            c\longmapsto P_\#(\theta\frown c)
\]
computes the Thom isomorphism. Indeed terms missing \(S\)
are zero and the others lie in \(B\); this is excision and
the ordinary cap formula with the positive normal orientation.
Denote this map by \(\mathcal T\). Its domain is the relative
small-chain complex \(C_{\rm sm}\subset C=C_*(U,U\sm S)\).

To obtain a map on \(C\), take a chain retraction
\(\mathcal R:C\to C_{\rm sm}\). Indeed the quotient is acyclic
by the subdivision argument of Section~\ref{sec:chain-convention}.
Over \(\Q\) choose a basis of the boundaries in each degree
of the quotient and a primitive of each basis element. Together
these form a basis, since cycles are boundaries. Lift the
primitives to \(C\) and use their actual boundaries as lifts
of the boundary basis. This gives a chain section with
contractible image. Projection along it gives \(\mathcal R\),
and \(\mathcal T\mathcal R\) extends the stated map.
Two such extensions are homotopic, since their difference
factors through the contractible quotient. For the computations
below we need a common subdivision only on a finite family.

Use now \(M_y=e_y^{-1}(S)\subset\CC_y\) as in
Section~\ref{sec:diagonal}. Its dimension is
\(p_y=2m-|y|-q\), with negative dimension interpreted as empty.
Its boundary is exactly its intersection with \(\del\CC_y\).
In the interior, Proposition~\ref{prop:bridge} gives the
complex normal orientation. Write \(b'_y\) for the fundamental
chains on \(M_y\), with the same trajectory chains as for \(c_y\).
On each equal-weight face the two evaluation maps ignore the
trajectory. Lower-weight faces and wall faces miss \(S\).
We must compare two maps on combinations of generators, not
just the relative class of an individual cap.

Take neighborhoods \(W'_y\subset W_y\subset e_y^{-1}(B)\) and
retractions \(r_y\) as in the observation, choosing one interior
test point of every component of \(M_y\). Choose them in
descending order of \(p_y\), requiring on each equal-weight
face of \(\CC_y\)
\[
                           W_a\times\FF_{ay}\subset W'_y .
\]
This is possible since \(p_a<p_y\) for a nonempty face,
the trajectory factor is compact, the list of faces is finite,
and \(M_a\times\FF_{ay}\subset M_y\). Take neighborhoods empty
when the inverse image is empty. After the choices, take a
single sufficiently fine grid subdivision \(D\) and set
\[
   A_y=(e_y^*\theta)\frown D c_y,\qquad
          B_y=D b'_y,\qquad g_{ay}=D f_{ay}.
\]
Every contributing cube of \(D c_y\) meets \(M_y\); thus it
can be required to lie in \(W'_y\) by the Lebesgue number
lemma on the finitely many domain cubes. On the boundary,
evenness of \(q\), \eqref{eq:capcross} and \eqref{eq:signs}
give
\begin{equation}\label{eq:thomboundary}
 \del A_y=\sum_a A_a\times g_{ay},\qquad
 \del B_y=\sum_a B_a\times g_{ay}
\end{equation}
over equal-weight faces. The signs agree because the normal
dimension is even.

We check that \((r_y)_\# A_y\) represents the fundamental class
in \(H_{p_y}(M_y,\del M_y)\), as does \((r_y)_\# B_y\).
At a chosen point \(p'\) take a local orientation cocycle
\(\alpha\) of degree \(p_y\) on \((M_y,M_y\sm\{p'\})\).
Abbreviate \(X=\CC_y\), \(M=M_y\), \(W'=W'_y\) and
\(Z=r_y^{-1}(p')\). In \(W'\) the two supports \(M,Z\)
meet just at \(p'\). This alone would not ensure that a single
cube missing \(p'\) misses one of the two supports.

Write \(C\) for the cubical chain complex and use
\[
 \begin{split}
  \mathcal D   &= C(W')+C(X\sm M),\\
  \mathcal D_0 &= C(W'\sm M)+C(W'\sm Z)+C(X\sm M).
 \end{split}
\]
These are small-chain complexes for open covers of \(X\) and
\(X\sm\{p'\}\), respectively. Subdivision and the exact sequences
of the two pairs identify \(H_*(\mathcal D/\mathcal D_0)\) with
local homology at \(p'\). The cochain
\[
                      e_y^*\theta\smile r_y^*\alpha
\]
on \(W'\) extends by zero to \(\mathcal D\), since it vanishes
on \(C(W'\sm M)\); it also vanishes on \(C(W'\sm Z)\).
It thus defines a relative cocycle on this quotient. Use the
common grid above fine enough that \(D c_y\) lies in
\(\mathcal D\) and its boundary lies in \(\mathcal D_0\) for
every test. Such a grid exists since the chains are finite
and their boundaries lie in \(\del X\), away from \(p'\).

By the cup--cap formula the pairing of the relative cocycle
with this local fundamental cycle is exactly the pairing of
\(\alpha\) with \((r_y)_\# A_y\). Indeed every contributing
cube lies in \(W'\), and \(r_y\) sends its boundary portion in
\(\del X\) into \(\del M\). In the product box at \(p'\) the
Thom class is the positive normal generator by transversality
and \(r_y\) is projection to the tangential factor. Excision
therefore gives \(+1\). Testing each component proves the assertion.
No derivative at a broken cap has been used.

\subsection{A coherent homotopy}
In ascending order of \(p_y\) construct \(K_y\in C_{p_y+1}(W_y)\)
such that
\begin{equation}\label{eq:thomh}
              \del K_y=A_y-B_y-\sum_a K_a\times g_{ay}.
\end{equation}
In negative dimensions take zero. For a nonempty inverse image
the proposed right side is an absolute cycle in \(W'_y\).
Indeed the terms with \(A_a-B_a\) cancel by
\eqref{eq:thomboundary}, and the double breaks cancel since
\(\dim K_a\equiv |a|+1\pmod2\) and
\(\del g_{ay}=\alpha_a\sum_b g_{ab}\times g_{by}\).
Its image under \(r_y\) is zero in
\(H_{p_y}(M_y,\del M_y)\) by the orientation tests and since
the lower homotopies on faces land on the boundary. The
absolute image is also zero since
\(H_{p_y}(\del M_y)=0\), including when \(p_y=0\).
The neighborhood homotopy then gives zero in \(H_{p_y}(W_y)\).
This supplies the required filling. When \(M_y\) is empty the
contributing lower inverse images are empty as well, and
one takes the zero chains.

Push \eqref{eq:thomh} to \(S\) by \(P e_y\). Positive-dimensional
trajectory factors vanish on normalized product cubes. The
subdivision fixes zero-dimensional factors, giving precisely
the signed Floer differential. Thus \((P e_y)_\# K_y\) gives
a chain homotopy between the maps with values
\[
  \mathcal T\mathcal R D (e_y)_\# c_y,
  \qquad D(e_y|_{M_y})_\# b'_y .
\]
Indeed \(\mathcal R\) fixes the subdivided chains, the cap
product is natural and \(q\) is even. The subdivision homotopy
on \(C\), followed by \(\mathcal T\mathcal R\), removes \(D\)
in the first map. The subdivision homotopy on \(S\) removes it
in the second. Composing with \(S_i\to T_i\) proves the chain
homotopy used in Section~\ref{sec:diagonal}.

\end{document}